\documentclass[12pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={YUANYANG HU},pdftitle={Interaction and delay of two spreading fronts in a fractional Lotka-Volterra system}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\R}{\mathbb R}
\newcommand{\B}{\mathrm{BUC}}
\newcommand{\Lop}{\mathcal L}
\newcommand{\E}{\mathcal E}
\newcommand{\PV}{\operatorname{PV}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\mathbox}[1]{\mathord{\displaystyle #1}}
\newcommand{\norm}[1]{\left\|#1\right\|_\infty}

\newcommand{\br}[1]{\langle #1\rangle}
\newcommand{\dd}{\,d}
\title{Interaction and delay of two spreading fronts\\in a fractional Lotka-Volterra system}
\author{YUANYANG HU\\[3pt]
{\small SCHOOL OF MATHEMATICS AND STATISTICS, HENAN UNIVERSITY}\\[-1pt]
{\small 475004 KAIFENG, CHINA}}
\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We study two fronts moving apart on the line in a strongly competitive Lotka-Volterra system with fractional diffusion of order $2s$. The initial densities of the invader and the resident tend to $0$ and $1$, respectively, at both ends of the line. Assuming local uniform convergence to the invading state, we determine both front positions up to $o(1)$ for every $0<s<1$. The delay involves powers $t^{1-2js}$ for positive integers $j$ with $2js<1$ and a logarithm when $2js=1$. At $s=1/6$ we compute the coefficients of $t^{2/3}$, $t^{1/3}$ and $\log t$. After subtraction of these terms the delay converges with error $O(t^{-1/3}\log t)$. For each fixed $s$, all growing terms have positive coefficients when the species have equal diffusion and growth rates and the invader has a sufficiently small competitive advantage. We also determine the profile corrections and prove exponential convergence to a common even solution up to translations in space and time.
\end{abstract}


\section{Introduction and main results}
When a population spreads in both directions on the line, how far does each front lag behind an isolated travelling wave? With fractional diffusion, a single jump can carry an individual from one front past the other. The rate of such jumps decreases as the fronts separate, yet its time integral may diverge. Which terms in the delay depend only on the equation, and does the delay converge to a constant once those terms are subtracted?

Fix $0<s<1$, $d,r>0$ and $a,b>1$. Put $\nu=2s$, $c_{1,s}=4^s\Gamma(1/2+s)/(\sqrt{\pi}\,|\Gamma(-s)|)$ and $b_s=c_{1,s}/\nu$, where $\Gamma$ is the gamma function. For a bounded twice continuously differentiable function $f$ with bounded derivatives we set
\begin{equation}\label{op}
 Lf(x)=c_{1,s}\PV\int_{\R}\frac{f(x)-f(y)}{|x-y|^{1+\nu}}\dd y
 \quad\text{for }x\in\R .
\end{equation}
Here $\PV$ denotes the Cauchy principal value. The Fourier symbol of $L$ is $|\xi|^\nu$. The densities $u$ and $v$ satisfy
\begin{equation}\label{lv}
 \begin{cases}
 u_t+dLu=ru(1-u-av),\\
 v_t+Lv=v(1-v-bu)
 \end{cases}
 \quad\text{for }t>0,\ x\in\R .
\end{equation}
Set $z=(u,1-v)$, $\beta=(1,1)$ and $D=\diag(d,1)$. For $w=(w_1,w_2)\in\R^2$ put
\begin{equation}\label{F}
 F(w)=\big(rw_1(1-a-w_1+aw_2),\ (1-w_2)(bw_1-w_2)\big).
\end{equation}
Thus $z_t+DLz=F(z)$, with $L$ acting on each component. We order vectors componentwise and write $w\gg v$, or $v\ll w$, if $w_i>v_i$ for $i=1,2$. For functions, these inequalities hold pointwise. We use $|w|=\max_i|w_i|$ with the induced operator norm for matrices, and the supremum norm $\|\cdot\|_\infty$ for functions. Let $X=\B(\R;\R^2)$ be the space of bounded uniformly continuous maps from $\R$ to $\R^2$. For each integer $k\ge1$, let $X^k$ consist of the $f\in X$ with $f^{(j)}\in X$ for $1\le j\le k$, and set $\|f\|_k=\sum_{j=0}^k\|f^{(j)}\|_\infty$. Let $X_0$ be the subspace of functions in $X$ vanishing at both infinities.

Denote by $P(t)$ the diagonal convolution semigroup with multipliers $e^{-dt|\xi|^\nu}$ and $e^{-t|\xi|^\nu}$. For $z_0\in X$ with $0\le z_0\le\beta$, a mild solution with $z(0,\cdot)=z_0$ is a function $z\in C([0,\infty);X)$ satisfying
\begin{equation}\label{mild}
 z(t,\cdot)=P(t)z_0+\int_0^tP(t-q) F(z(q,\cdot))\dd q
 \quad\text{for }t\ge0 .
\end{equation}
Our assumptions on the initial values and on invasion are
\begin{align}
 &z_0=(u_0,1-v_0)\in X_0,\quad 0\le z_0\le\beta,\label{data}\\
 &\lim_{t\to\infty}\sup_{|x|\le A}|z(t,x)-\beta|=0
       \quad\text{for every }A>0.\label{inv}
\end{align}
By \eqref{data}, $(u_0(x),v_0(x))\to(0,1)$ as $|x|\to\infty$. For example, \eqref{data} holds if $v_0\equiv1$ and $0\le u_0\le1$ is continuous and compactly supported. We call \eqref{inv} invasion, that is, $(u(t,\cdot),v(t,\cdot))\to(1,0)$ locally uniformly as $t\to\infty$.

A monotone travelling wave is a solution $Z(x-ct)$ of \eqref{mild} with $c\in\R$, both components of $Z$ nonincreasing, and end states $\beta$ and $0$. Its profile satisfies
\begin{equation}\label{wave}
 DLZ-cZ'=F(Z)\quad\text{on }\R,\qquad Z(-\infty)=\beta,\quad Z(+\infty)=0 .
\end{equation}
We use the normalisation $Z_1(0)=1/2$.

\begin{proposition}\label{prop:wave}
There is a unique normalised monotone wave $(c,Z)$. Its components are smooth and $-Z'\gg0$ on $\R$. Conditions \eqref{data} and \eqref{inv} imply $c>0$. If $c>0$, some compactly supported $z_0$ satisfies \eqref{data} and \eqref{inv}. In particular, if $d=r=1$ and $b>a$, then $c>0$ and one may take $v_0\equiv1$ and $u_0$ continuous with compact support.
\end{proposition}

\subsection{The motion of the two fronts}
Set $J(w)=DF(w)$, $G=-Z'$ and
\begin{equation}\label{lin}
 \Lop f=-DLf+cf'+J(Z)f\quad\text{for }f\in X^2 .
\end{equation}
We identify a vector with the corresponding constant function.

\begin{proposition}\label{prop:projection}
There is a unique bounded linear functional $\ell$ on $X$ such that
\begin{equation}\label{normal}
 \ell(G)=1,\qquad \ell(\Lop f)=0\quad\text{for every }f\in X^2 .
\end{equation}
It satisfies $\ell(f)>0$ for every $f\ge0$ in $X$ with $f\not\equiv0$.
\end{proposition}

For the normalised wave $(c,Z)$ and the functional $\ell$ in \eqref{normal}, put $\mu=b_s\ell(D\beta)$. For $c>0$ set
\begin{equation}\label{coeff}
 K=\mu(2c)^{-\nu},\qquad
 V(R)=c-\mu(2R)^{-\nu}\quad\text{for }R>0 .
\end{equation}
Thus $\mu>0$. For $q\ge2$ let
\begin{equation}\label{error}
 \E(q)=\begin{cases}
 q^{-2\nu}&\text{if }0<\nu<1,\\
 q^{-2}\log q&\text{if }\nu=1,\\
 q^{-1-\nu}&\text{if }1<\nu<2 .
 \end{cases}
\end{equation}
For $i\in\{1,2\}$, $0<\theta<1$ and $t>0$, let
\[
 E_{i,\theta}(t)=\{x\in\R:z_i(t,x)\ge\theta\},\qquad
 Z_i(\xi_{i,\theta})=\theta .
\]
Whenever $E_{i,\theta}(t)$ is nonempty and bounded, write $X^-_{i,\theta}(t)=\inf E_{i,\theta}(t)$ and $X^+_{i,\theta}(t)=\sup E_{i,\theta}(t)$. Define
\begin{equation}\label{physical}
 m_{i,\theta}(t)=\tfrac12(X^+_{i,\theta}(t)+X^-_{i,\theta}(t)),\qquad
 R(t)=\tfrac12(X^+_{1,1/2}(t)-X^-_{1,1/2}(t))
\end{equation}
whenever the endpoints on the right exist. Thus $2R(t)$ is the length of the smallest interval containing $E_{1,1/2}(t)$. A subscript $I$ on an error bound permits dependence on a compact interval $I\subset(0,1)$ and denotes uniformity for $\theta\in I$ and $i=1,2$.

\begin{theorem}\label{th:motion}
Assume \eqref{data} and \eqref{inv}. There exist $x_*\in\R$ and $\gamma>0$ with the following properties. For each compact interval $I\subset(0,1)$ and all sufficiently large $t$, each level $z_i(t,x)=\theta$, $\theta\in I$, consists of exactly two points. They are simple, depend smoothly on $t$, and bound the interval $E_{i,\theta}(t)$. As $t\to\infty$,
\begin{align}
 m_{i,\theta}(t)&=x_*+O_I(e^{-\gamma t}),\label{middle}\\
 X^\pm_{i,\theta}(t)&=x_*\pm\big(R(t)+\xi_{i,\theta}\big)+O_I(t^{-\nu}),\label{roughlevels}\\
 \pm (X^\pm_{i,\theta})'(t)&=V(R(t))+O_I(\E(t)).\label{velocity}
\end{align}
In particular $R'(t)=V(R(t))+O(\E(t))$. The following expansions hold as $t\to\infty$, with a constant $h_*\in\R$ when $\nu>1/2$.
\begin{equation}\label{radius}
 R(t)-ct=
 \begin{cases}
 -\dfrac{K}{1-\nu}t^{1-\nu}+O(t^{1-2\nu}) &\text{if }0<\nu<1/2,\\[4pt]
 -2K\sqrt t+O(\log t)&\text{if }\nu=1/2,\\[3pt]
 -\dfrac{K}{1-\nu}t^{1-\nu}+h_*+O(t^{1-2\nu}) &\text{if }1/2<\nu<1,\\[4pt]
 -K\log t+h_*+O(t^{-1}\log t)&\text{if }\nu=1,\\[3pt]
 h_*+\dfrac{K}{\nu-1}t^{1-\nu}+O(t^{-\nu})&\text{if }1<\nu<2 .
 \end{cases}
\end{equation}
\end{theorem}

For $s=1/2$ the two points where $u=1/2$ are separated by $2ct-2K\log t+2h_*+o(1)$. For $s>1/2$, $R(t)-ct$ approaches $h_*$ from above. In every case the leading change in the outward speed is $-\mu(2R(t))^{-\nu}<0$.

Whenever the two endpoints in \eqref{physical} exist for $S$, let $R_S(t)$ denote half the distance between the extreme points of $\{x\in\R:S_1(t,x)\ge1/2\}$.

\begin{theorem}\label{th:sync}
Suppose $c>0$. There exists an even solution $S$ of \eqref{mild} satisfying \eqref{data} and \eqref{inv} such that, for every $z$ satisfying \eqref{data} and \eqref{inv}, there is a unique pair $(\tau_*,x_*)\in\R^2$ for which
\begin{equation}\label{sync}
 \|z(t,\cdot)-S(t+\tau_*,\cdot-x_*)\|_2
 +\norm{z_t(t,\cdot)-S_t(t+\tau_*,\cdot-x_*)}
 =O(e^{-\gamma t})
\end{equation}
as $t\to\infty$, for some $\gamma>0$. Here $x_*$ is the centre in \eqref{middle}. Moreover,
\begin{equation}\label{age}
 R(t)=R_S(t+\tau_*)+O(e^{-\gamma t}),\qquad
 R(t)-R_S(t)\to c\tau_*\quad\text{as }t\to\infty .
\end{equation}
\end{theorem}

For two invading solutions with radii $R_1,R_2$ and time shifts $\tau_1,\tau_2$ relative to the same $S$, \eqref{age} gives $R_1(t)-R_2(t)\to c(\tau_1-\tau_2)$ as $t\to\infty$. A reflection inequality for the initial values also locates the limiting centre $x_*$ relative to the point of reflection.

\begin{corollary}\label{cor:centre}
Under \eqref{data} and \eqref{inv}, suppose that $\lambda\in\R$ satisfies $z_0(\lambda+x)\ge z_0(\lambda-x)$ for every $x>0$, with strict inequality in at least one component at some point. Then $x_*>\lambda$. If the inequality is reversed, with the same strictness condition, then $x_*<\lambda$. In particular, for $v_0\equiv1$ and compactly supported $u_0$,
\[
 \inf\supp u_0<x_*<\sup\supp u_0 .
\]
\end{corollary}

\subsection{Profile and level spacing}
Define $B_-=-b_sJ(\beta)^{-1}D\beta$ and $B_+=-b_sJ(0)^{-1}D\beta$. Both vectors are strictly positive. Let $\Psi$ denote the solution in $X^2$ of
\begin{equation}\label{psi}
 \Lop\Psi=b_sD\beta-\mu G\quad\text{on }\R,\qquad \Psi_1(0)=0 .
\end{equation}
The solvability condition for \eqref{psi} is $\ell(b_sD\beta-\mu G)=0$, which follows from \eqref{normal} and the choice of $\mu$. Put
\[
 d_{i,\theta}=\frac{\Psi_i(\xi_{i,\theta})}{G_i(\xi_{i,\theta})}
 \quad\text{for }i=1,2,\quad 0<\theta<1 .
\]
To measure the accuracy of fitting a copy of $Z$ on each side, set
\begin{equation}\label{fit}
 \mathcal D(f)=\inf_{h,\rho\in\R}\norm{f-Z(|\,\cdot-h|-\rho)}
 \quad\text{for }f\in X .
\end{equation}

\begin{theorem}\label{th:shape}
Under \eqref{data} and \eqref{inv}, for either sign and any $A>0$,
\begin{equation}\label{shape}
 z\big(t,x_*\pm(R(t)+y)\big)
 =Z(y)+(2R(t))^{-\nu}\Psi(y)+O_A(\E(t))
 \quad\text{for }|y|\le A
\end{equation}
as $t\to\infty$, with the same estimate for the first two derivatives in $y$. For every compact interval $I\subset(0,1)$,
\begin{equation}\label{finelevels}
 X^\pm_{i,\theta}(t)=x_*\pm\big(R(t)+\xi_{i,\theta}
 +(2R(t))^{-\nu}d_{i,\theta}\big)+O_I(\E(t))
 \quad\text{as }t\to\infty .
\end{equation}
Moreover,
\begin{equation}\label{optimal}
 \lim_{t\to\infty}\mathbox{(2ct)^\nu\mathcal D(z(t,\cdot))}
 =\max\left\{2^\nu|B_-|,\ \min_{k\in\R}\norm{\Psi-kG}\right\}.
\end{equation}
\end{theorem}

The two entries in the maximum in \eqref{optimal} come from different parts of the solution. At $x=x_*$ the scaled error contributes $2^\nu|B_-|$. Near a front, changing the fitted radius in \eqref{fit} by $k(2R(t))^{-\nu}$ replaces the first correction $\Psi$ by $\Psi-kG$. Minimising over $k$ gives the second entry.

\subsection{A second term for small diffusion orders}
For $v,w\in\R^2$ put $\mathfrak b(v,w)=\tfrac12 D^2F[v,w]$ and $N(w)=\mathfrak b(w,w)$. Here $D^2F$ is the constant second differential of $F$, so $F(v+w)=F(v)+J(v)w+N(w)$. For $0<\nu\le1/2$ we now determine the second term of the delay $ct-R(t)$ in \eqref{radius}. Define
\[
 H_\nu(y)=
 \begin{cases}
 -B_-|y|^{-\nu}&\text{for }y<0,\\
 B_+ y^{-\nu}&\text{for }y>0 ,
 \end{cases}
 \qquad
 M_\pm=c_{1,s}\int_{\R}
 \frac{H_\nu(\pm1)-H_\nu(y)}{|\pm1-y|^{1+\nu}}\dd y .
\]
We take $H_\nu(0)=0$. The integrals converge absolutely since $\nu<1$. Put
\begin{align}
 I_\nu&=c_{1,s}\left(
 \int_0^\infty\frac{1-(1+y)^{-\nu}}{y^{1+\nu}}\dd y
 -\frac{1}{2\nu}\right),\label{Iv}\\
 A_\nu&=\ell\big(D[M_-+I_\nu(B_- -B_+)]+\mu\Psi'-N(\Psi)\big),\notag\\
 K_2&=(2c)^{-2\nu}\left(A_\nu+\frac{\nu\mu^2}{c(1-\nu)}\right)
 \quad\text{for }c>0 .\label{K2}
\end{align}
Here $K_2$ is a signed coefficient. For $t\ge2$ and $c>0$ set
\[
 P_\nu(t)=
 \begin{cases}
 \dfrac{K}{1-\nu}t^{1-\nu}+\dfrac{K_2}{1-2\nu}t^{1-2\nu}
       &\text{if }0<\nu<1/2,\\[4pt]
 2K\sqrt t+K_2\log t&\text{if }\nu=1/2 .
 \end{cases}
\]

\begin{theorem}\label{th:second}
Assume \eqref{data}, \eqref{inv} and $0<\nu\le1/2$. As $t\to\infty$,
\begin{equation}\label{secondorder}
 R(t)-ct+P_\nu(t)=
 \begin{cases}
 O(t^{1-3\nu})&\text{if }0<\nu<1/3,\\
 O(\log t)&\text{if }\nu=1/3,\\
 h_*+O(t^{1-3\nu})&\text{if }1/3<\nu<1/2,\\
 h_*+O(t^{-1/2}\log t)&\text{if }\nu=1/2 ,
 \end{cases}
\end{equation}
where the constant $h_*\in\R$ depends on the solution when $1/3<\nu\le1/2$.
\end{theorem}

At $s=1/4$, $R(t)-ct+2K\sqrt t+K_2\log t$ therefore has a finite limit. The term $A_\nu$ in \eqref{K2} comes from the interaction at a prescribed separation. The term $\nu\mu^2/(c(1-\nu))$ arises when the first approximation to the delay is substituted back into $(2R(t))^{-\nu}$.

At $\nu=1/2$ the constants simplify to $I_{1/2}=c_{1,s}$ and $M_-=-2c_{1,s}(B_-+B_+)$. Indeed integration by parts in \eqref{Iv} gives $\int_0^\infty y^{-1/2}(1+y)^{-3/2}\dd y=2$ for its first integral. In $M_-$, the part over the negative half-line is zero since the substitution $r\mapsto1/r$ on $(1,\infty)$ cancels the two parts of $\int_0^\infty(r^{-1/2}-1)|1-r|^{-3/2}\dd r$. On $y>0$ the two integrals of $(1+y)^{-3/2}$ and $y^{-1/2}(1+y)^{-3/2}$ both equal $2$, giving $M_-=-2c_{1,s}(B_-+B_+)$. Thus the vector in square brackets in the definition of $A_\nu$ is $-c_{1,s}(B_-+3B_+)$.

To determine the sign of $K_2$ as $b\downarrow a$, fix $a>1$ and $d=r=1$. We indicate dependence on $b$ by a superscript $(b)$ on the reaction, its Jacobian, the wave, its linearisation and the constants. Write $Z^{(a)}$ for the normalised profile at $b=a$, and set
\[
 \mathcal B(w)=(0,w_1(1-w_2))\quad\text{for }w\in\R^2 .
\]
In view of \eqref{F}, $\partial_b F^{(b)}(w)=\mathcal B(w)$ for every $w\in\R^2$.

\begin{corollary}\label{cor:sign}
If $d=r=1$, $a>1$ and $0<\nu\le1/2$, then
\begin{equation}\label{small}
 \lim_{b\downarrow a}\frac{c^{(b)}}{b-a}
    =\ell^{(a)}\big(\mathcal B(Z^{(a)})\big)>0,\qquad
 \lim_{b\downarrow a}\frac{c^{(b)}K_2^{(b)}}{(K^{(b)})^2}
    =\frac{\nu}{1-\nu}.
\end{equation}
In particular, $K_2^{(b)}>0$ for all $b>a$ sufficiently close to $a$.
\end{corollary}

\subsection{The limiting phase at small diffusion orders}
At $s=1/6$, \eqref{secondorder} gives $R(t)-ct+P_{1/3}(t)=O(\log t)$ as $t\to\infty$. Is there a coefficient $K_3$, common to all invading solutions, such that adding $K_3\log t$ to $R(t)-ct+P_{1/3}(t)$ gives a finite limit? More generally, how many terms in the position are needed to obtain a limiting phase at a prescribed $s$?

Fix $0<\nu\le1/3$. With $\lfloor x\rfloor$ denoting the greatest integer at most $x$, put
\begin{equation}\label{orders}
 m=\lfloor1/\nu\rfloor,\qquad
 \lambda_m(q)=1+\mathbf{1}_{\{m\nu=1\}}\log q,\qquad
 \delta_m(q)=q^{-(m+1)\nu}\lambda_m(q)\quad\text{for }q\ge2 .
\end{equation}
Here $\mathbf{1}$ denotes an indicator. The functions
\begin{equation}\label{powers}
 \pi_j(t)=
 \begin{cases}
 t^{1-j\nu}/(1-j\nu)&\text{if }j\nu<1,\\
 \log t&\text{if }j\nu=1
 \end{cases}
 \quad\text{for }1\le j\le m,\ t\ge2
\end{equation}
satisfy $\pi_j'(t)=t^{-j\nu}$. For a function analytic near $w=0$ let $[w^j]$ denote its Taylor coefficient of degree $j$. When $c>0$, take $\eta_1=\mu$, $\eta_2=A_\nu$. For any real $\eta_3,\ldots,\eta_m$ define successively
\begin{equation}\label{Krec}
 K_j=[w^j]\sum_{i=1}^j\eta_i(2c)^{-i\nu}w^i
 \left(1-\sum_{k=1}^{j-1}\frac{K_k w^k}{c(1-k\nu)}\right)^{-i\nu}
 \quad\text{for }1\le j\le m .
\end{equation}
The empty sum is zero. In particular $K_1=K$, and $K_2$ agrees with \eqref{K2}. At separation $2q$ the term of index $i$ in the formal expansion of the outward speed is $-\eta_i(2q)^{-i\nu}$. Formula \eqref{Krec} converts these terms into the time-dependent corrections $K_j\pi_j(t)$ to the delay. In all error estimates $s$ is fixed.

\begin{theorem}\label{th:all}
Suppose $c>0$ and $0<\nu\le1/3$. There are unique numbers $\eta_3,\ldots,\eta_m$ depending only on $s,d,r,a,b$ such that for every solution satisfying \eqref{data} and \eqref{inv} there is $h_*\in\R$ with
\begin{equation}\label{allpos}
 \mathbox{R(t)=ct-\sum_{j=1}^mK_j\pi_j(t)+h_*+O(t\delta_m(t))}
        \quad\text{as }t\to\infty .
\end{equation}
There are smooth bounded profiles $U_1,\ldots,U_m$, common to these solutions, with $U_1=\Psi$ and $(U_j)_1(0)=0$ for $1\le j\le m$. For either sign and every $A>0$, uniformly for $|y|\le A$ as $t\to\infty$,
\begin{equation}\label{allshape}
 z\big(t,x_*\pm(R(t)+y)\big)
 =Z(y)+\sum_{j=1}^m(2R(t))^{-j\nu}U_j(y)+O_A(\delta_m(t)).
\end{equation}
For every compact interval $I\subset(0,1)$ and every $1<p<(m+1)\nu$, the outward speeds satisfy
\begin{equation}\label{allspeed}
 \pm (X^\pm_{i,\theta})'(t)
 =c-\sum_{j=1}^m K_j t^{-j\nu}+O_{I,p}(t^{-p})
 \quad\text{for }i=1,2,\ \theta\in I
\end{equation}
as $t\to\infty$.
\end{theorem}

The error in \eqref{allpos} tends to zero. Indeed, by \eqref{orders}, $t\delta_m(t)=t^{1-(m+1)\nu}\lambda_m(t)\to0$ as $t\to\infty$, since $(m+1)\nu>1$ and $\lambda_m(t)\le1+\log t$. In particular, at $s=1/6$ the expansion as $t\to\infty$ is
\begin{align}
 R(t)&=ct-\tfrac32 Kt^{2/3}-3K_2t^{1/3}-K_3\log t+h_*
                    +O(t^{-1/3}\log t),\label{thirdpos}\\
 K_3&=\frac{\mu^3}{2c^3}+\frac{\mu A_{1/3}}{c^2}+\frac{\eta_3}{2c}.
 \label{thirdK}
\end{align}
Once $Z$ and $\ell$ are known, the computation of $\eta_3$ requires the two linear equations for $U_1=\Psi$ and $U_2$. For $1/8<s<1/6$, the third term in the delay is $K_3 t^{1-6s}/(1-6s)$. At $s=1/8$ a fourth term $K_4\log t$ enters the expansion.

To study the signs of $K_1,\ldots,K_m$ in \eqref{allpos} as $b\downarrow a$ with $d=r=1$, define $\kappa_1=1$ and
\begin{equation}\label{kapparec}
 \kappa_j=[w^{j-1}]\left(1-\sum_{k=1}^{j-1}
           \frac{\kappa_k w^k}{1-k\nu}\right)^{-\nu}
            \quad\text{for }2\le j\le m .
\end{equation}

\begin{corollary}\label{cor:allsign}
For $d=r=1$, fixed $a>1$ and fixed $0<\nu\le1/3$,
\begin{equation}\label{allsign}
 \lim_{b\downarrow a}
 \frac{(c^{(b)})^{j-1}K_j^{(b)}}{(K^{(b)})^j}=\kappa_j>0
              \quad\text{for }1\le j\le m .
\end{equation}
If $m\nu=1$, then $\kappa_m=1$. Thus every $K_j^{(b)}$ is positive for sufficiently small $b-a>0$.
\end{corollary}

Fix an integer $m\ge3$ and take $s=1/(2m)$. By Corollary~\ref{cor:allsign}, for $d=r=1$ and fixed $a>1$ the coefficient $K_m$ of $\log t$ in the delay $ct-R(t)$ is strictly positive for all sufficiently small $b-a>0$. In particular, at $s=1/6$ the logarithmic term in \eqref{thirdpos} is $-K_3\log t$, with $(c^{(b)})^2K_3^{(b)}/(K^{(b)})^3\to1$ as $b\downarrow a$.

\subsection{Background and method}
Fife and McLeod \cite{FM} proved convergence to travelling fronts for scalar diffusion equations on the line. Chen \cite{Chen} established exponential stability of bistable waves for a class of nonlocal evolution equations. For competition systems with local diffusion, Peng, Wu and Zhou \cite{PWZ} obtained sharp spreading estimates for the invasion of a resident species and for two species introduced in bounded regions. Bao and Guo \cite{BG} studied spreading speeds in several space dimensions for two classes of initial values. In one class both populations have bounded support. In the other they occupy complementary regions.

Hanert \cite{Hanert} studied the spread of two competing species driven by L\'evy flights. Zhang, Ma and Li \cite{ZML} analysed wave tails and uniqueness of the speed in a Lotka-Volterra system with convolution dispersal. Fang and Zhao \cite[Theorem 3.4]{FZ} gave conditions for the existence of bistable waves in order-preserving semiflows. We verify these conditions for \eqref{lv} in the variables $z$.

For scalar equations with fractional diffusion, Achleitner and Kuehn \cite{AK} studied stability of bistable waves with Riesz-Feller diffusion, and Gui and Zhao \cite{GZ} established existence and qualitative properties of fractional Allen-Cahn waves. Ma, Niu and Wang \cite{MNW} identified the spreading speed with the planar wave speed for spreading from compactly supported data. Faye and Zhao \cite{FaZ} obtained quantitative estimates for the threshold between extinction and propagation. For local diffusion with an algebraically decaying perturbation of the reaction, Li and Zou \cite{LZ} derived algebraic and logarithmic corrections to the position of a bistable front.

For the fractional Lotka-Volterra system with $v_0\equiv1$ and compactly supported $u_0$, Hu \cite[Theorems 1.5-1.7]{Hu} considered the wave and the invasion problem in arbitrary dimension. For invasion on the line, the delay estimates in \cite{Hu} have order $t^{1-\nu}$ if $\nu<1$ and $\log t$ if $\nu=1$. For $\nu>1$ the fronts converge to fixed translates. To determine the coefficients and the limiting phase under \eqref{data} and \eqref{inv}, we start from the mass of the jump kernel beyond the opposite front at separation $2R$,
\[
 c_{1,s}\int_{2R}^{\infty} y^{-1-\nu}\dd y=b_s(2R)^{-\nu}
 \quad\text{for }R>0 .
\]
For the functional $\ell$ in \eqref{normal}, the vector $b_sD\beta$ has projection $\ell(b_sD\beta)=\mu$. Thus the mass beyond the opposite front gives the speed correction $-\mu(2R)^{-\nu}$ in \eqref{coeff}.

For related calculations of interactions between pulses and between dislocation layers, see \cite{Ei} and \cite{DFV,CDP}, respectively. In \eqref{lv}, the profile correction $\Psi$ solves \eqref{psi}. For fronts at $\pm R$, the distance from $x\ge0$ to the left front is $R+x$. We use a cutoff to combine the corrections near $R$ and $-R$ while retaining this dependence on $x$.

For $0<\nu\le1/2$, $\int_2^\infty\E(t)\dd t=\infty$. To control the accumulated error we compare $z$ with translates $S(t+\tau,x-h)$ of an exact even solution. For fixed $\tau,h$, the limiting outward displacements relative to the right and left fronts of $S(t,\cdot)$ are $c\tau+h$ and $c\tau-h$, respectively. Since $c>0$, the two displacements determine $\tau$ and $h$ uniquely. The comparison and the decay estimate for the remaining difference yield \eqref{sync}.

For $0<\nu\le1/3$, the integral of $t^{-3\nu}$ diverges at infinity. We therefore carry the expansion through index $m$ in \eqref{orders}. With the fronts at $\pm q$, we use the signed distance $y=x-q$ from the right front and the ratio $\xi=y/(2q)$. At each order we solve a linear equation with operator $\Lop$ in $y$. In the variable $\xi$ the matrix is $J(\beta)$ for $-1<\xi<0$ and $J(0)$ outside $[-1,0]$. For the coefficients in Theorem~\ref{th:all}, let $q$ solve $q'=c-\sum_{j=1}^m\eta_j(2q)^{-j\nu}$ with sufficiently large initial value. The residual is then $O(\delta_m(q))$ uniformly in space. Since $q(t)\sim ct$ and $(m+1)\nu>1$, the error is integrable in time. This gives the limiting shift $h_*$ in \eqref{allpos}.

\section{The travelling wave and its linearisation}\label{sec:wave}
We use $C_j$ for positive constants. We indicate any dependence on a derivative order, a time interval or a parameter that varies in the argument.

\subsection{The Cauchy problem}
For $t>0$ let $p_t$ be the kernel with Fourier transform $e^{-t|\xi|^\nu}$. We use that $p_t$ is even, positive and strictly decreasing on $(0,\infty)$, and that
\begin{equation}\label{heat}
 \int_{\R}p_t(x)\dd x=1,\quad
 p_t(x)=t^{-1/\nu}p_1(t^{-1/\nu}x),\quad
 \|\partial_x^k p_t\|_{L^1(\R)}\le C_1(k)t^{-k/\nu}
 \quad\text{for }k\ge1 .
\end{equation}
For completeness, the identity
\[
 \lambda^s=\frac{s}{\Gamma(1-s)}
 \int_0^\infty (1-e^{-q\lambda})q^{-1-s}\dd q
 \quad\text{for }\lambda\ge0
\]
gives a probability measure $\sigma_t$ on $[0,\infty)$ with Laplace transform $e^{-t\lambda^s}$. Let $a_j(\lambda)$ be the right hand side with the integral restricted to $[1/j,j]$. Expanding the exponential shows that $e^{-t a_j(\lambda)}$ is the Laplace transform of a compound Poisson law $\sigma_{t,j}$. Since $a_j(1/A)\le A^{-s}$ for $A>0$, we obtain $(1-e^{-1})\sigma_{t,j}([A,\infty))\le1-e^{-tA^{-s}}$. The laws are therefore tight. Every weak limit has Laplace transform $e^{-t\lambda^s}$, so uniqueness of the transform gives $\sigma_{t,j}\to\sigma_t$ weakly as $j\to\infty$. Since the transform tends to zero at infinity, $\sigma_t(\{0\})=0$. Consequently
\[
 p_t(x)=\int_0^\infty (4\pi q)^{-1/2}e^{-x^2/(4q)}\dd\sigma_t(q)
 \quad\text{for }t>0,\ x\in\R .
\]
The integral of $q^{-\alpha}$ against $\sigma_t$ equals
$\Gamma(\alpha)^{-1}\int_0^\infty\lambda^{\alpha-1}e^{-t\lambda^s}\dd\lambda$ for $\alpha>0$. The Gaussian derivative bounds and Fourier scaling now give \eqref{heat}. The convolution identity follows by multiplication of the transforms.

For the normalisation in \eqref{op}, write $g_q(y)=(4\pi q)^{-1/2}\exp(-y^2/(4q))$ for $q>0$. Integration in $q$ gives
\[
 \frac{s}{\Gamma(1-s)}\int_0^\infty g_q(y)\frac{\dd q}{q^{1+s}}
 =\frac{c_{1,s}}{|y|^{1+2s}}\quad\text{for }y\ne0 .
\]
For $f\in X^2$, the Gaussian integral of the absolute second difference of $f$ is bounded by a constant times $\|f\|_2\min\{q,1\}$. Hence by symmetry and Fubini's theorem, $Lf$ is the integral of $f-g_q*f$ against $s q^{-1-s}\dd q/\Gamma(1-s)$. Taking $\lambda=|\xi|^2$ in the integral representation of $\lambda^s$ gives the multiplier $|\xi|^\nu$.

We shall use the following estimates also in coordinates moving at a fixed speed. In that case $P(t)f(x)$ is replaced by $P(t)f(x+ct)$.
\begin{lemma}\label{lem:flow}
For $0\le z_0\le\beta$ in $X$, \eqref{mild} has a unique global solution with values in $[0,\beta]$. The solution maps preserve order and $X_0$. For each $t_0>0$, all spatial and time derivatives are uniformly bounded for $t\ge t_0$, independently of $z_0$. For any sequence of such solutions $z_j$ and any $t_j\to\infty$, $x_j\in\R$, the functions $(t,x)\mapsto z_j(t+t_j,x+x_j)$ have a subsequence converging uniformly on compact subsets of $\R^2$, together with all derivatives in $t$ and $x$, to an entire solution of $z_t+DLz=F(z)$.

Let $k\ge1$ be an integer. Suppose $w_t+DLw=A(t,x)w+g(t,x)$ on a time interval $[t_0,t_0+1]$, where $A$ and $g$ are continuous in time with values in $X^k$, entrywise for the matrix $A$. Then
\begin{equation}\label{smoothing}
 \|w(t_0+1,\cdot)\|_k
 \le C_2\sup_{t_0\le t\le t_0+1}
 \big(\norm{w(t,\cdot)}+\|g(t,\cdot)\|_k\big)
\end{equation}
for mild solutions with initial value in $X$. The constant $C_2$ depends only on $d,s,k$ and an upper bound for $\sup_{t_0\le t\le t_0+1}\|A(t,\cdot)\|_k$.
\end{lemma}
\begin{proof}
The off-diagonal entries of $J(w)$ are $ra w_1$ and $b(1-w_2)$. Choose $M>0$ so that $F(w)+Mw$ is order preserving on $[0,\beta]$. In the integral equation with kernel $e^{-Mt}P(t)$ and reaction $F+M\,\mathrm{Id}$, iteration preserves order and the interval between the constant solutions $0,\beta$. On the closed subset of $C([0,T];X)$ with values in $[0,\beta]$, the integral map is a contraction whenever $T\sup_{0\le w\le\beta}\|J(w)+M\,\mathrm{Id}\|<1$. The same $T$ works for every initial value in the square, so iteration gives global existence, uniqueness and order preservation. Since $F(0)=0$, each iterate preserves $X_0$.

To estimate derivatives for $0<\nu<2$, first take smooth initial data with bounded derivatives of every order. Differentiation of the integral equation gives local solutions in each $X^k$. On a finite time interval each successive derivative satisfies a linear equation with bounded coefficients and lower order terms, so Gronwall's inequality continues these solutions. If $k\ge1$, the interpolation inequalities for bounded functions give
\[
 \|\partial_x^j f\|_\infty\le C_3(k)\|f\|_\infty^{1-j/k}
 \|\partial_x^k f\|_\infty^{j/k}
 \quad\text{for }0<j<k .
\]
They follow by Taylor expansion at $k$ equally spaced points and optimisation of the spacing. Applying the interpolation inequalities to the factors in each derivative of the quadratic terms in \eqref{F} gives $\|F(f)\|_k\le C_4(k)(1+\|f\|_k)$ for $0\le f\le\beta$.

On $[q,q+\delta]$, $0<\delta\le1$, put $B_k=\sup_{0<h\le\delta}h^{k/\nu}\|w(q+h,\cdot)\|_k$. For the linear equation set $M_k=\sup(\|w(t,\cdot)\|_\infty+\|g(t,\cdot)\|_k)$ on this interval. In the integral formula at $q+h$ place the derivatives on the kernel up to time $q+h/2$ and on the source thereafter. By \eqref{heat} and the product rule,
\[
 B_k\le C_5 M_k+C_6\,2^{k/\nu}\delta B_k .
\]
For the nonlinear equation the same bound holds with $w=z$ and $M_k=1$. Choose $0<\delta\le1$ with $C_6\,2^{k/\nu}\delta\le1/2$. Then $\|w(q+\delta,\cdot)\|_k\le2C_5\delta^{-k/\nu}M_k$. Taking $q=t_0+1-\delta$ gives \eqref{smoothing}. For $z$ and $t\ge t_0>0$, take $\delta\le t_0$ and $q=t-\delta$. The same proof works on any shorter fixed interval with a constant depending on its length. For the nonlinear problem approximate the initial function uniformly by smooth functions in the square. Continuous dependence in $X$ and interpolation with the uniform bound of order $k+1$ give convergence in $X^k$ away from time zero. For the linear problem start with data in $X^k$ and differentiate the integral equation only through order $k$. For general data in $X$, keep $A,g$ fixed and approximate the initial function in $X$. The differences solve the linear problem with zero source. Gronwall controls their supremum norm and the estimate just proved makes them Cauchy in $X^k$ at positive times. These arguments also give continuity into $X^k$ away from the initial time.

For $f\in X^2$, the symmetric second difference in \eqref{op} gives $\|Lf\|_\infty\le C_7\|f\|_2$. The identity $P(t)f-f=-\int_0^t P(h)DLf\dd h$ follows first by Fourier transformation for smooth compactly supported functions, then by cutoff and mollification. Indeed the approximants are uniformly bounded in $X^2$ and converge with two derivatives locally, so the second differences and the integrable tail in \eqref{op} permit passage to the limit. By this identity the difference quotients of \eqref{mild} from both sides at $t>0$ converge in $X$ to $F(z(t,\cdot))-DLz(t,\cdot)$. The same argument applies to every spatial derivative, since the solution is continuous into each $X^k$ at positive times. Repeated differentiation gives the remaining bounds. Arzel\`a-Ascoli on compact rectangles and a diagonal extraction give the compactness assertion. For the limit in $L$ we use the same second difference estimate on $|x-y|\le1$ and bound the integral over $|x-y|\ge A$ by $C_8 A^{-\nu}$.
\end{proof}

The integral equation also defines a semiflow on $C(\R;[0,\beta])$ in the topology of locally uniform convergence. Indeed the preceding iteration works for bounded continuous data, with continuity at $t=0$ on compact sets. For $0\le t\le T$ the kernels have uniformly small mass outside large intervals by \eqref{heat}. Convolution therefore preserves locally uniform convergence of uniformly bounded sequences, uniformly on bounded time intervals. Applying the convolution estimate to each iterate and passing to the limit shows that $z_j(t_j,\cdot)\to z(t,\cdot)$ locally uniformly whenever $t_j\to t\ge0$ and $z_j(0,\cdot)\to z(0,\cdot)$ locally uniformly. For continuous data one can first extend the restriction to $[-j,j]$ by constants on the two complementary half-lines. These extensions belong to $X$. By Lemma~\ref{lem:flow} their solutions have uniform derivative bounds at positive times. Local convergence and the Arzel\`a-Ascoli theorem pass the bounds to the limit and give compactness of each positive-time map.

We shall also compare solutions with varying coefficients. Let $A_j,\widetilde A_j$ be uniformly bounded in $C([0,T];\B(\R;\R^{2\times2}))$, with $A_j-\widetilde A_j\to0$ locally uniformly. Let $w_j,\widetilde w_j$ solve $w_t+DLw=Aw$ with $A=A_j,\widetilde A_j$, respectively, and common initial value $f_j\in X$ with $\|f_j\|_\infty\le1$. Then
\[
 \sup_{0\le t\le T,\ |x|\le B}|w_j(t,x)-\widetilde w_j(t,x)|\to0
 \quad\text{as }j\to\infty\text{ for each }B>0 .
\]
Indeed, $w_j-\widetilde w_j$ has zero initial value, coefficient $A_j$ and source $(A_j-\widetilde A_j)\widetilde w_j$. Gronwall's inequality bounds $\widetilde w_j$ uniformly, so the source tends to zero locally uniformly. Each successive convolution preserves this convergence. The bound $C_9(C_{10}T)^m/m!$ on the term of order $m$ permits passage to the limit in the series. Translation gives the same conclusion for a common constant drift.

\subsection{Existence and comparison of waves}
Write $J_-=J(\beta)$ and $J_+=J(0)$. By \eqref{F},
\begin{equation}\label{ends}
 J_-=\begin{pmatrix}-r&ra\\0&1-b\end{pmatrix},
 \qquad J_+=\begin{pmatrix}r(1-a)&0\\b&-1\end{pmatrix}.
\end{equation}
Set $p_-=(a+1,1)$ and $p_+=(1,b+1)$. Fix $\lambda_0>0$ so small that $J_\pm p_\pm\le-6\lambda_0p_\pm$.

\begin{lemma}\label{lem:exist}
A monotone wave exists. Every monotone wave belongs to $X^k$ for every $k\ge1$ and satisfies $0\ll Z\ll\beta$ and $G\gg0$ on $\R$.
\end{lemma}
\begin{proof}
We apply Fang and Zhao \cite[Theorem 3.4]{FZ} to the jointly continuous semiflow $Q_t$ of \eqref{mild} on $C(\R;[0,\beta])$ with the compact-open topology. The ordered space of values is $\R^2$. Spatial translations commute with $Q_t$ by \eqref{mild} and uniqueness. For $t>0$, Lemma~\ref{lem:flow} gives order preservation, and the positive-time derivative bounds give compactness in the compact-open topology by Arzel\`a-Ascoli. It remains to verify the bistability condition (A5) for each $Q_t$ and the counterpropagation condition (A6) for $Q_1$.

For every $t>0$ the spatially constant fixed points of $Q_t$ are the equilibria. In the original variables the planar vector field multiplied by $1/(uv)$ has divergence $-r/v-1/u<0$ in the open positive quadrant. Green's theorem excludes a periodic orbit there, and the equations on the axes are logistic. In addition to $0$ and $\beta$, the equilibria in the $z$ variables are
\[
 \alpha_{\rm b}=(0,1),\qquad \alpha_*=(p,1-q),\qquad
 p=\frac{a-1}{ab-1},\quad q=\frac{b-1}{ab-1}.
\]
The two intermediate equilibria are unordered. Put $e_0=p_+/|p_+|$ and $e_\beta=p_-/|p_-|$. By \eqref{ends}, $F(\eta e_0)\ll0$ and $F(\beta-\eta e_\beta)\gg0$ for all sufficiently small $\eta>0$. The homogeneous solutions from these two points therefore satisfy
\[
 Q_t(\eta e_0)\ll\eta e_0,\qquad
 Q_t(\beta-\eta e_\beta)\gg\beta-\eta e_\beta
 \quad\text{for }t>0.
\]
Indeed the signs give the inequalities for small positive times. Order preservation and subdivision of $t$ into equal short intervals give them for every $t>0$. This verifies (A5).

For each $\alpha\in\{\alpha_{\rm b},\alpha_*\}$ we need positive total spreading speed for the two order intervals $[0,\alpha]$ and $[\alpha,\beta]$. On $[\alpha,\beta]$ set $w(t,x)=z(t,x)-\alpha$. On $[0,\alpha]$ set $w(t,x)=\alpha-z(t,-x)$. The profiles in \cite[(2.4)-(2.8)]{FZ} then have a strictly positive constant value on a right half-line in each varying component. Indeed the end values before these changes are the componentwise maximum of $\alpha$ and $\beta-\eta p_-$, and the minimum of $\alpha$ and $\eta p_+$, for sufficiently small positive $\eta$ (with independent choices at the two ends). At $\alpha_{\rm b}$ the upper interval has the single varying component $w_1$ with reaction $rw_1(1-w_1)$. On the lower interval only $w_2$ varies, with reaction $w_2(1-w_2)$. At $\alpha_*$ both reactions have derivative
\[
 J(\alpha_*)=\begin{pmatrix}-rp&rap\\ bq&-q\end{pmatrix}
\]
at $w=0$. Its determinant is $rpq(1-ab)<0$ and its larger eigenvalue has a strictly positive eigenvector.

On the upper interval put $H(w)=F(\alpha+w)$ and $B=\beta-\alpha$. On the lower interval put $H(w)=-F(\alpha-w)$ and $B=\alpha$. In each case retain only the components with $B_i>0$, setting the others equal to zero in the formula for $H$. Denote the restriction of $D$ to the retained components by $D_0$. The only zeros in $[0,B]$ are $0,B$. Put $A=DH(0)$ and choose $e\gg0$, $\zeta>0$ with $Ae=\zeta e$. Choose a nondecreasing continuous $\vartheta$ equal to zero on $(-\infty,0]$ and one on $[1,\infty)$. If $U$ solves $U_t+D_0LU=AU$ with data $e\vartheta$, then
\begin{equation}\label{growth}
 U(T,x)\ge\tfrac14 e^{\zeta T}e\quad\text{for }x\ge-1
\end{equation}
for every sufficiently large integer $T$. To see this, choose $M$ so that $A+M\,\mathrm{Id}$ has nonnegative entries. In the iterated integral formula with the factor $e^{-MT}$, every term is a nonnegative combination of convolutions of $\vartheta$ with $p_\sigma$, where $T\min_i(D_0)_{ii}\le\sigma\le T\max_i(D_0)_{ii}$. By scaling and evenness, $\int_2^\infty p_\sigma(y)\dd y\ge1/4$ uniformly for these $\sigma$ at large $T$. Replacing $\vartheta$ by one in the same expansion gives $e^{TA}e$, proving \eqref{growth}.

Fix such a $T$ with $e^{\zeta T}>8$, and let $w^\varepsilon$ denote the nonlinear solution from $\varepsilon e\vartheta$. By Taylor's formula and Gronwall's inequality, $\sup_{0\le t\le T}\|w^\varepsilon(t,\cdot)-\varepsilon U(t,\cdot)\|_\infty=O_T(\varepsilon^2)$. By \eqref{growth} on $x\ge-1$ and positivity elsewhere, $w^\varepsilon(T,x)\ge\varepsilon e\vartheta(x+1)$ for small $\varepsilon>0$. Given one of the prescribed data $w_0$, decrease $\varepsilon$ so that $H(\varepsilon e)\gg0$ and $\varepsilon e$ lies below the constant value of $w_0$ on the right. We may then choose $h_0$ such that $w_0(x)\ge\varepsilon e\vartheta(x-h_0)$ in all varying components. Comparison and translation invariance imply
\begin{equation}\label{halfline}
 w(jT,x)\ge\varepsilon e\vartheta(x+j-h_0)
 \quad\text{for }x\in\R,\ j=0,1,\ldots .
\end{equation}

The homogeneous solution from $\varepsilon e$ increases to $B$ by comparison and the description of the zeros of $H$. Given $\epsilon>0$, choose $T_1$ so that it is within $\epsilon$ of $B$ for all times at least $T_1$. Write $t=jT+\sigma$ with $T_1\le\sigma<T_1+T$. For $x\ge-t/(2T)$ we have $x+j-h_0\ge t/(2T)-(T_1+T)/T-h_0$. Thus $y\mapsto\varepsilon e\vartheta(y+x+j-h_0)$ converges to $\varepsilon e$ on each compact interval, uniformly in these $x$. By joint continuity for $\sigma\in[T_1,T_1+T]$, the lower solution furnished by \eqref{halfline} at $(t,x)$ is within $2\epsilon$ of $B$ for all large $t$. Since $w\le B$, convergence to $B$ follows on $x\ge-t/(2T)$. In the two original orientations this gives a lower bound $1/(2T)$ for each corresponding speed in (A6), with $T$ chosen for its interval.

Fang and Zhao \cite[Theorem 3.4]{FZ} now give a nondecreasing wave $\Phi(x+ct)$ joining $0$ to $\beta$. Reflection in $x$ gives \eqref{wave} with $Z(y)=\Phi(-y)$. The profile is continuous and has finite limits, hence it is uniformly continuous. Applying Lemma~\ref{lem:flow} to the travelling solution gives all derivative bounds. A component touching $0$ or $1$ would have a strict sign of $LZ_i$ at that extremum, incompatible with \eqref{wave} and the inward signs of $F$ on the square. Differentiation gives $\Lop G=0$. Each $G_i\ge0$ has integral one, so at any zero of $G_i$ we would have $G_i'=0$, $LG_i<0$ and $(J(Z)G)_i\ge0$, a contradiction. Uniform continuity and integrability give $G_i(\pm\infty)=0$.
\end{proof}

Choose a smooth vector function $p_0$ taking values $\gg0$, equal to $p_-$ on $(-\infty,-1]$ and to $p_+$ on $[1,\infty)$. We may interpolate along the segment joining the vectors. Since $Lp_0(y)\to0$ at both ends by \eqref{op}, we have
\begin{equation}\label{weight}
 \Lop p_0\le-4\lambda_0 p_0\quad\text{for }|y|\ge A_0,\qquad
 \Lop p_0\le-2\lambda_0p_0+C_{11}G\quad\text{on }\R
\end{equation}
for some $A_0>1$ and $C_{11}>0$. A matrix with nonnegative off-diagonal entries will be called cooperative.

\begin{lemma}\label{lem:unique}
The speed and the normalised monotone profile are unique. For fixed $a,d,r,s$ the speed is strictly increasing in $b$.
\end{lemma}
\begin{proof}
Write $F^{(j)}$ for the reactions with $b=b_j$, $b_1\le b_2$, and let $(c_j,Z^{(j)})$ be corresponding waves. Suppose $c_1\ge c_2$. With $U=Z^{(1)}$, $W=Z^{(2)}(\cdot-h)$, we have
\[
 DL U-c_2 U'-F^{(2)}(U)
 =(c_1-c_2)U'+F^{(1)}(U)-F^{(2)}(U)\le0
 \quad\text{on }\R .
\]
For large $h$ we show that $U\le W$. Let $\mathsf B(y)$ be the average of $DF^{(2)}$ along the segment between the two profiles, and put $\mathcal L_{\mathsf B}=-DL+c_2\partial_y+\mathsf B$. The preceding inequality gives $\mathcal L_{\mathsf B}(U-W)\ge0$. Use $p_0$ for the second reaction. At large $|y|$ where both profiles are close to the corresponding end state, \eqref{weight} gives $\mathcal L_{\mathsf B} p_0\ll0$. If the maximum of the components of $(U-W)/p_0$ were positive and attained there, denote it by $m_0$. Put $V_0=U-W-m_0p_0$. Then $V_0\le0$ on $\R$ and $V_{0,i}(y_0)=0$ at some maximising pair $(i,y_0)$. Since $V_{0,i}^\prime(y_0)=0$, $LV_{0,i}(y_0)\ge0$ and $\mathsf B$ is cooperative, we obtain $(\mathcal L_{\mathsf B}V_0)_i(y_0)\le0$. On the other hand, $\mathcal L_{\mathsf B}(U-W)\ge0$ and $\mathcal L_{\mathsf B}p_0(y_0)\ll0$ give $(\mathcal L_{\mathsf B}V_0)_i(y_0)>0$.

To locate possible positive maxima, choose $A$ large so that $U$ is close to $\beta$ on $y<-A$ and $W$ is close to $0$ on $y>h+A$. For $h>0$ both profiles are then close to the respective endpoints on these two regions. On $[-A,h/2]$ we have $U\le U(-A)\ll\beta$ and $W\ge Z^{(2)}(-h/2)$. On $[h/2,h+A]$ we have $W\ge Z^{(2)}(A)\gg0$ and $U\le U(h/2)$. Thus $U\le W$ on the middle interval for large $h$, proving the ordering.

Let $h_{\min}=\inf\{h:U\le Z^{(2)}(\cdot-h)\}$. Since the two profiles are normalised at zero, evaluation there gives $h_{\min}\ge0$, and continuity gives the order at $h_{\min}$. For $h_j\uparrow h_{\min}$ with $h_j<h_{\min}$, the positive maxima of $(U-Z^{(2)}(\cdot-h_j))/p_0$ lie in one compact interval by the exterior inequality. Passing to a subsequence of maximising points and fixing the component gives contact at $h_{\min}$. At the contact, the fractional Laplacian of the nonnegative difference forces that component to vanish on the whole line. The off-diagonal entries are strictly positive in the interior, so the other component vanishes as well. The displayed inequality is therefore an equality in both entries. Since $U'\ll0$ and $U_1(1-U_2)>0$, we obtain $c_1=c_2$ and $b_1=b_2$. Taking the faster wave first for identical parameters proves uniqueness.
\end{proof}

\subsection{Stability of a single wave}
Let $\mathcal T(t)$ denote the solution operator in $X$ for $f_t=\Lop f$, defined by the integral equation with drift $c$ and bounded matrix $J(Z)$. It is a strongly continuous semigroup. We establish its decay on a subspace of codimension one.

\begin{lemma}\label{lem:gap}
There are $C_{12},\omega>0$ and a bounded linear functional $\ell$ satisfying \eqref{normal} such that
\begin{equation}\label{gap}
 \norm{\mathcal T(t)f-\ell(f)G}\le C_{12}e^{-\omega t}\norm f
 \quad\text{for }t\ge0,\ f\in X .
\end{equation}
\end{lemma}
\begin{proof}
By adding a constant to the diagonal in the integral equation, we see that $\mathcal T(t)$ preserves order. If $f\ge0$ and $f\not\equiv0$, then $\mathcal T(t)f\gg0$ at every point for $t>0$. Indeed the positive kernel makes one component positive everywhere, and the strictly positive off-diagonal entries give the other component by one further integration. Since $\Lop G=0$, $\mathcal T(t)G=G$. By \eqref{weight} and comparison,
\begin{equation}\label{pbound}
 \mathcal T(t)p_0\le e^{-2\lambda_0t}p_0+
 \frac{C_{11}}{2\lambda_0}(1-e^{-2\lambda_0t})G
 \quad\text{for }t\ge0 .
\end{equation}
In particular $\mathcal T(t)$ is uniformly bounded in the equivalent norm
$\|f\|_p=\sup_{y,i}|f_i(y)|/p_{0,i}(y)$.

Take a weak star cluster point in $X^*$, as $N\to\infty$, of the bounded functionals
\[
 f\longmapsto\frac{1}{N G_1(0)}\int_0^N (\mathcal T(t)f)_1(0)\dd t .
\]
Such a point exists by weak star compactness of bounded closed balls, using a subnet if necessary. The resulting positive functional $\ell$ has $\ell(G)=1$. Shifting the interval of integration gives $\ell \mathcal T(t)=\ell$ for every $t\ge0$, whence \eqref{normal} by differentiating at zero. Since $G$ vanishes at infinity, some compactly supported continuous $g$ with $0\le g\le G$ has $\ell(g)>0$. For $0\le f\not\equiv0$, both components of $\mathcal T(1)f$ have a positive minimum on $\supp g$. Hence $\mathcal T(1)f\ge\epsilon g$ on $\R$ for some $\epsilon>0$. Thus $\ell(f)>0$.

Put $T_1=\mathcal T(1)$. Since $G$ vanishes at both ends and $p_0$ is bounded below componentwise, choose $M$ so that $C_{11}G\le\lambda_0p_0$ for $|y|\ge M$. By \eqref{pbound}, $T_1p_0\le(1+e^{-2\lambda_0})p_0/2$ there. For a smooth compactly supported $0\le\chi_0\le1$ equal to one on $[-M,M]$, positivity now gives
\[
 T_1=K_0+B_0,\qquad K_0=\chi_0 T_1,\qquad
 \|B_0\|_{p\to p}\le\tfrac12(1+e^{-2\lambda_0})<1 .
\]
By \eqref{smoothing}, $K_0$ sends bounded sets into uniformly bounded equicontinuous families supported in $\supp\chi_0$. Thus $K_0$ is compact in $X$. For bounded $f_j$ and integers $n_j\to\infty$, the sequence $T_1^{n_j}f_j$ has a convergent subsequence in $X$. Indeed, for $n\ge m$,
\[
 T_1^n=\sum_{k=0}^{m-1} B_0^k K_0 T_1^{n-1-k}+B_0^mT_1^{n-m}.
\]
For fixed $m$, each sequence $B_0^k K_0 T_1^{n_j-1-k}f_j$ with $k<m$ is relatively compact by the compactness of $K_0$ and the uniform bound on the powers of $T_1$. The last term applied to $f_j$ has $p$-norm at most $\|B_0\|_{p\to p}^m\sup_{n,j}\|T_1^nf_j\|_p$ for $n_j\ge m$. A diagonal subsequence on which the finite sums converge for every $m$ is therefore Cauchy in $X$.

Let $\Omega$ be the set of limits in $X$ of $T_1^{n_j}f_j$ with $n_j\to\infty$, $\|f_j\|_p\le1$ and $\ell(f_j)=0$. For $g_j\in\Omega$, choose such $f_j$ and $n_j\ge j$ with $\|g_j-T_1^{n_j}f_j\|_p<1/j$. The subsequence argument just given proves compactness of $\Omega$. Continuity gives $T_1\Omega\subset\Omega$. Conversely, if $T_1^{n_j}f_j\to g$, a subsequence of $T_1^{n_j-1}f_j$ converges to some $v\in\Omega$ with $T_1v=g$. Every nonzero $f\in\ker\ell$ has nonzero positive and negative parts. Since $\mathcal T(1)$ maps each of these parts to a strictly positive vector at every point, we have
\[
 \ell(|T_1 f|)<\ell(T_1|f|)=\ell(|f|),
\]
where the absolute values inside $\ell$ are componentwise. A positive maximum of $f\mapsto\ell(|f|)$ on $\Omega$ would contradict this inequality at a preimage of a maximiser. Hence $\Omega=\{0\}$. The subsequence property now implies $\|T_1^n|_{\ker\ell}\|_{p\to p}\to0$. Submultiplicativity and boundedness for $0\le t\le1$ give exponential decay. Since $f-\ell(f)G\in\ker\ell$ and $\mathcal T(t)G=G$, the decay on $\ker\ell$ gives \eqref{gap}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:projection}]
For any functional satisfying \eqref{normal}, $t\mapsto\ell(\mathcal T(t)f)$ is constant for $t>0$ by smoothing, and continuous at zero. Letting $t\to\infty$ in \eqref{gap} proves uniqueness. Strict positivity was proved in Lemma~\ref{lem:gap}.
\end{proof}

We record a consequence used when the second front moves out of every fixed interval. If $\sup_j\|f_j\|_\infty<\infty$ and $f_j\to f\in X$ locally uniformly, then
\begin{equation}\label{tight}
 \ell(f_j)\to\ell(f).
\end{equation}
Indeed, for fixed $t>0$ the integral equation gives $(\mathcal T(t)f_j)(0)\to (\mathcal T(t)f)(0)$ by the kernel argument following Lemma~\ref{lem:flow}. In particular, applying \eqref{gap} to $f_j-f$ gives
\[
 G_1(0)\limsup_{j\to\infty}|\ell(f_j)-\ell(f)|
 \le C_{12}e^{-\omega t}\sup_j\norm{f_j-f}\quad\text{for }t>0 .
\]
Letting $t\to\infty$ proves \eqref{tight} since $G_1(0)>0$.

\begin{lemma}\label{lem:psi}
Equation \eqref{psi} has a unique solution $\Psi\in X^2$. It belongs to $X^k$ for all $k\ge1$, and
\begin{equation}\label{psiends}
 \Psi(-\infty)=-B_-,\qquad \Psi(+\infty)=-B_+ .
\end{equation}
\end{lemma}
\begin{proof}
Set $f_0=b_sD\beta-\mu G$. By the definition of $\mu$ and \eqref{normal}, $\ell(f_0)=0$. It follows from \eqref{gap} that $\Psi_0=-\int_0^\infty \mathcal T(t)f_0\dd t$ converges in $X$. Since $\mathcal T(h)\Psi_0-\Psi_0=\int_0^h \mathcal T(t)f_0\dd t$, $\Psi_0$ is a stationary mild solution of $w_t=\Lop w-f_0$. By \eqref{smoothing} it has all bounded derivatives and $\Lop\Psi_0=f_0$. Subtracting $\Psi_{0,1}(0)G/G_1(0)$ gives $\Psi$. By \eqref{gap} the kernel of $\Lop$ in $X^2$ consists precisely of multiples of $G$, proving uniqueness.

For fixed $t$, $(\mathcal T(t)f_0)(y)\to e^{tJ_\pm}b_sD\beta$ as $y\to\pm\infty$. This follows by translating the equation, using $G(\pm\infty)=0$ and convergence of the coefficients on compact sets. Since $\ell(f_0)=0$, \eqref{gap} bounds the integrand defining $\Psi_0$ by $C_{12}e^{-\omega t}\|f_0\|_\infty$, uniformly in $y$. Dominated convergence therefore gives the end values of $\Psi_0$, and the multiple of $G$ subtracted from $\Psi_0$ tends to zero at both ends. Since both matrices in \eqref{ends} are stable, the two limits are $J_\pm^{-1}b_sD\beta=-B_\pm$.
\end{proof}

\subsection{The two ends of the wave}
For $y\in\R$ put $\br y=(1+y^2)^{1/2}$.
\begin{lemma}\label{lem:tails}
For each integer $k\ge1$ there is $C_{13}(k)>0$ such that
\begin{equation}\label{dertail}
 |Z^{(k)}(y)|\le C_{13}(k)\br y^{-1-\nu}
 \quad\text{for }y\in\R .
\end{equation}
At the two ends, as $q\to\infty$,
\begin{equation}\label{tails}
 Z(-q)=\beta-B_-q^{-\nu}+O(\E(q)),\qquad
 Z(q)=B_+q^{-\nu}+O(\E(q)).
\end{equation}
The first and second derivatives of the remainders are also $O(\E(q))$.
\end{lemma}
\begin{proof}
Let $w(y)=p_0(y)\br y^{-1-\nu}$. For $|y|\ge2$ use the second difference in \eqref{op} for increments $|h|\le |y|/2$. Since $|w''|\le C_{14}|y|^{-3-\nu}$ on that interval about $y$, the contribution is $O(|y|^{-1-2\nu})$. For the other increments use the integrability of $w$ and the bound $|h|^{-1-\nu}\le 2^{1+\nu}|y|^{-1-\nu}$ on the term involving $w(y+h)$. Thus
\[
 |Lw(y)|+|w'(y)|\le C_{15}\br y^{-1-\nu}
 \quad\text{for }y\in\R .
\]
For $A$ sufficiently large, $w_A(y)=w(y/A)$ and $p_A(y)=p_0(y/A)$ satisfy
\[
 \Lop w_A\le-2\lambda_0 w_A,\qquad
 \Lop p_A\le-2\lambda_0p_A\quad\text{for }|y|\ge A
\]
by scaling and \eqref{ends}. Since $\Lop G=0$, choose $C_{16}$ with $G\le C_{16}w_A$ on $[-A,A]$. A positive maximum of a component of $(G-C_{16}w_A)/p_A$ would be attained outside this interval since $G$ vanishes at infinity. At such a maximum the argument of Lemma~\ref{lem:unique} gives a contradiction, since $\Lop(G-C_{16}w_A)\ge2\lambda_0C_{16}w_A$ and $\Lop p_A\le-2\lambda_0p_A$ outside $[-A,A]$. This proves \eqref{dertail} for $k=1$. All higher derivatives vanish at infinity by interpolation on translated intervals and the uniform derivative bounds. On differentiating \eqref{wave} $k$ times, $\Lop Z^{(k)}$ is a sum of products of lower positive-order derivatives for $k\ge2$. By induction its absolute value is bounded componentwise by a multiple of $w_A$. Applying the same comparison to both signs, with a larger multiple absorbing this source, proves \eqref{dertail}.

Integration gives $|Z(y)-\beta{\bf1}_{\{y<0\}}|\le C_{17}\br y^{-\nu}$. We estimate $LZ$ at $y=\pm q$, $q\ge4$. The second difference for $|h|\le1$ and the first derivative bound for $1<|h|\le q/2$ give a contribution bounded by
\[
 C_{18} q^{-1-\nu}\left(1+\int_1^q h^{-\nu}\dd h\right).
\]
For $|h|>q/2$ replace $Z$ by the step $\beta{\bf1}_{\{y<0\}}$. For the error at $y+h$, split the integration into $|y+h|\le2q$ and its complement. Together with the error at $y$ this gives the bound
\[
 C_{19}\left(q^{-2\nu}+q^{-1-\nu}
             \int_0^{2q}(1+h)^{-\nu}\dd h\right).
\]
The integral of $h^{-\nu}$ from $1$ to $q$ is $O(q^{1-\nu})$ for $\nu<1$, $\log q$ for $\nu=1$ and $O(1)$ for $\nu>1$. Thus both contributions are $O(\E(q))$ by \eqref{error}. The fractional Laplacian of the step is $b_s\beta q^{-\nu}$ at $-q$ and $-b_s\beta q^{-\nu}$ at $q$. Using \eqref{wave}, $Z'(\pm q)=O(q^{-1-\nu})$ and Taylor expansion at the two endpoints now gives \eqref{tails} by inversion of $J_-$ and $J_+$. The derivative assertion follows from \eqref{dertail} and $q^{-1-\nu}=O(\E(q))$.
\end{proof}

\section{An even solution with two separating fronts}\label{sec:pair}
Assume $c>0$ throughout this section. For a large half-width $\rho$, we first approximate the solution by two copies of $Z$ centred at $\pm\rho$ and a correction near each front. When the radius evolves with speed $V(\rho)$, the residual in the evolution equation is $O(\E(\rho))$ in $X^2$. We then construct an even solution and choose its radius so that the difference from the approximation has the same bound in $X^2$ at large times.

\subsection{The first correction}
For each $\rho\ge2$ put $l=2\rho$, $y_+=x-\rho$, $y_-=-x-\rho$ and
\[
 M_\rho(x)=Z(y_+)+Z(y_-)-\beta\quad\text{for }x\in\R .
\]
Choose a smooth nonnegative density of integral one, symmetric about $-1/2$ and supported in $(-2/3,-1/3)$. Let $\chi(\xi)$ be its integral from $-\infty$ to $\xi$. Thus $\chi(\xi)=0$ for $\xi\le-2/3$, $\chi(\xi)=1$ for $\xi\ge-1/3$ and $\chi(\xi)+\chi(-1-\xi)=1$ for all $\xi\in\R$. For $l>0$ define
\[
 a_l(y)=\begin{cases}
 0&\text{if }y\le-2l/3,\\
 (l+y)^{-\nu}\chi(y/l)&\text{if }y>-2l/3 .
 \end{cases}
\]
The vector $Q=\Psi+B_-$ has $Q(-\infty)=0$. By \eqref{psi} and $J_- B_-=-b_sD\beta$,
\begin{equation}\label{corr}
 \Lop Q=f-\mu G,\qquad f(y)=(J(Z(y))-J_-)B_-
 \quad\text{for }y\in\R .
\end{equation}
Put
\begin{equation}\label{Y}
 Y_\rho(x)=M_\rho(x)+a_l(y_+)Q(y_+)+a_l(y_-)Q(y_-)
 \quad\text{for }x\in\R .
\end{equation}
The derivative $\partial_\rho Y_\rho$ will always be taken at fixed $x$. Define
\[
 \mathcal R_\rho=V(\rho)\partial_\rho Y_\rho+DLY_\rho-F(Y_\rho).
\]
\begin{lemma}\label{lem:res}
As $\rho\to\infty$,
\begin{align}
 \|\mathcal R_\rho\|_2&=O(\E(\rho)),\label{res}\\
 \|\partial_\rho Y_\rho-G(y_+)-G(y_-)\|_2&=O(\rho^{-\nu}).\label{yder}
\end{align}
For each $A>0$, uniformly for $|y|\le A$,
\begin{align}
 Y_\rho(\rho+y)&=Z(y)+(2\rho)^{-\nu}\Psi(y)+O_A(\E(\rho)),\label{localY}\\
 (\partial_\rho Y_\rho+\partial_xY_\rho)(\rho+y)&=O_A(\E(\rho)).\label{total}
\end{align}
The estimate in \eqref{localY} holds also for the first two derivatives in $y$.
\end{lemma}

\begin{proof}
All estimates in the computation of \eqref{res} include the first two spatial derivatives. The derivatives $\partial_l^j\partial_y^k a_l$ are bounded by $C_{20}(j,k)l^{-\nu-j-k}$ by scaling. This proves \eqref{yder}, and on bounded $y$ we have $a_l(y)=(2\rho)^{-\nu}+O_A(\rho^{-1-\nu})$ and $a_l(-l-y)=0$. Substitution of \eqref{tails} in \eqref{Y} proves \eqref{localY}. Differentiating \eqref{Y} along $x=\rho+y$ and using \eqref{dertail} proves \eqref{total}.

For a scalar multiplier $a_l$ we write $[L,a_l]Q=L(a_lQ)-a_l LQ$. The product identity from \eqref{op} gives
\[
 [L,a_l]Q(y)=Q(y)La_l(y)-
 c_{1,s}\int_\R\frac{(a_l(y+h)-a_l(y))(Q(y+h)-Q(y))}
 {|h|^{1+\nu}}\dd h .
\]
The first term is $O(l^{-2\nu})$ by scaling. For the integral the numerator is bounded by $C_{21}l^{-\nu}\min\{|h|/l,1\}\min\{|h|,1\}$. Splitting at $|h|=1,l$ gives
\begin{equation}\label{comm}
 \|[L,a_l]Q\|_2\le C_{22}\E(l)\quad\text{for }l\ge4 .
\end{equation}
Indeed, for $k=1,2$ we have $\partial_y^k[L,a_l]Q=\sum_{i=0}^k\binom{k}{i}[L,\partial_y^i a_l]Q^{(k-i)}$. The derivative bounds for $a_l$ and the bounded derivatives of $Q$ give the same integral bound for each summand.

The quadratic reaction gives the exact identity
\begin{equation}\label{interaction}
 F(Z(y_+))+F(Z(y_-))-F(M_\rho)
   =(J(Z(y_+))-J_-)(\beta-Z(y_-)).
\end{equation}
On $y_+\ge-l/3$ we have $y_-=-l-y_+\le-2l/3$. By \eqref{tails} the right hand side in \eqref{interaction} equals $a_l(y_+)f(y_+)+O(\E(l))$ there. For $y_-\ge-l/3$, reflection gives $a_l(y_-)f(y_-)+O(\E(l))$ for the interaction. In the remaining region $y_+<-l/3$ and $y_-<-l/3$, so the product in \eqref{interaction} and each $a_l(y_\pm)f(y_\pm)$ are $O(l^{-2\nu})$. Thus on the whole line the interaction equals
\[
 \sum_{\sigma\in\{+,-\}}a_l(y_\sigma)f(y_\sigma)+O(\E(l)).
\]
On the support of $a_l(y_\sigma)$, the other argument is at most $-l/3$. Hence $J(M_\rho)-J(Z(y_\sigma))=O(l^{-\nu})$ there, including the stated derivatives.

For one correction, writing $y=y_\sigma$ and $V=V(\rho)$ in the following calculation, we obtain
\[
\begin{aligned}
 &(V\partial_\rho+DL-J(Z(y)))\big(a_l(y)Q(y)\big)\\
 &\quad=-a_l(y)\Lop Q(y)+D[L,a_l]Q(y)\\
 &\qquad\quad+V(2\partial_l a_l-\partial_y a_l)(y)Q(y)
            +(c-V)a_l(y)Q'(y).
\end{aligned}
\]
The last three terms are $O(\E(l))$ by \eqref{comm} and \eqref{coeff}. The quadratic remainder from the corrections is $O(l^{-2\nu})$. Since the speed term for $M_\rho$ is $(V-c)\sum_\sigma G(y_\sigma)$, \eqref{corr} leaves precisely
\[
 \mathcal R_\rho
 =\mu\sum_{\sigma\in\{+,-\}}\big(a_l(y_\sigma)-l^{-\nu}\big)G(y_\sigma)
     +O(\E(l)).
\]
Now $|a_l(y)-l^{-\nu}|\le C_{23}l^{-\nu}\min\{|y|/l,1\}$. By \eqref{dertail}, $|y|\,|G^{(k)}(y)|$ is bounded for $0\le k\le2$. Together with the derivative bounds on $a_l$, this gives $\|(a_l-l^{-\nu})G\|_2=O(l^{-1-\nu})$. Since $l^{-1-\nu}=O(\E(l))$, we obtain \eqref{res}.
\end{proof}

\subsection{A uniform estimate over a fixed time interval}
For $h\in\R$, $\rho>0$ and $\sigma\in\{1,-1\}$ define the bounded linear functionals
\begin{equation}\label{projs}
 \Pi^\sigma_{\rho,h} e=\ell\big(y\mapsto e(h+\sigma(\rho+y))\big)
 \quad\text{for }e\in X .
\end{equation}
If $e(h+x)=e(h-x)$ for all $x$, then $\Pi^+_{\rho,h}e=\Pi^-_{\rho,h}e$. In estimating the linear evolution we use uniform bounds on the coefficient matrices and their limits near and away from the two fronts. This allows us to use $J(Y_\rho)$ even at points where $Y_\rho$ lies outside $[0,\beta]$.

For $T>0$ and $\mathsf A_j\in C([0,T];\B(\R;\R^{2\times2}))$, let $\mathcal U_j(t,h)$ denote the evolution operator for $w_t+DLw=\mathsf A_jw$ from $h$ to $t$, where $0\le h\le t\le T$.

\begin{lemma}\label{lem:block}
For each $\epsilon>0$ there is $T>1$ with the following property. Suppose $\rho_j\to\infty$ and the matrices $\mathsf A_j$ are uniformly bounded and satisfy
\begin{equation}\label{limitA}
 \sup_{0\le t\le T,\ x\in\R}
 |\mathsf A_j(t,x)-J(Z(|x|-\rho_j-ct))|\to0 .
\end{equation}
Then for all sufficiently large $j$,
\begin{equation}\label{block}
 \|\mathcal U_j(T,0)e\|_\infty\le\epsilon\norm e
 \quad\text{if }\Pi^+_{\rho_j,0}e=\Pi^-_{\rho_j,0}e=0 .
\end{equation}
\end{lemma}
\begin{proof}
Choose $T$ so that $C_{12}e^{-\omega T}<\epsilon/3$. Enlarge it so that the two evolution operators at time $T$ for the constant matrices $J_\pm$ have norm below $\epsilon/3$. This is possible by comparison with the spatial constants $e^{-6\lambda_0t}p_\pm$ and their negatives, after scaling to dominate unit data.

If \eqref{block} fails along a subsequence, choose unit functions $e_j$ satisfying the two constraints and points $x_j$ where the final value has norm greater than $\epsilon$. Pass to a subsequence for which $|x_j|-\rho_j-cT$ converges in the extended real line. If $|x_j|-\rho_j-cT\to+\infty$, then $\mathsf A_j(t,x_j+y)\to J_+$ locally uniformly for $(t,y)\in[0,T]\times\R$ by \eqref{limitA}. For a limit of $-\infty$ the matrix tends to $J_-$. In either case compare with the equation having this constant matrix and initial value $e_j(x_j+\cdot)$. By the linear convergence argument following Lemma~\ref{lem:flow}, the value at $(T,0)$ in the translated coordinates has norm at most $\epsilon/3+o(1)$, a contradiction.

If the limit is finite, pass to a subsequence on which $x_j$ has fixed sign $\sigma$. In the variable $x=\sigma(\rho_j+ct+y)$ the coefficients converge locally uniformly to $J(Z(y))$, and the drift is $c\partial_y$. Put $g_j(y)=e_j(\sigma(\rho_j+y))$. By \eqref{projs}, $\ell(g_j)=0$. The linear convergence argument after Lemma~\ref{lem:flow} with drift $c$ gives $\mathcal T(T)g_j+o(1)$ on bounded $y$ at time $T$. Since $|x_j|-\rho_j-cT$ remains bounded and $\|\mathcal T(T)g_j\|_\infty\le C_{12}e^{-\omega T}$ by \eqref{gap}, the norm at $x_j$ is again at most $\epsilon/3+o(1)$.
\end{proof}

We shall also use the estimate for $w_t+DLw=\mathsf A_j w+g$ with $g\in C([0,T];X)$. If $M$ bounds the induced matrix norms of $\mathsf A_j$, the mild equation and Gronwall's inequality give $\|\mathcal U_j(t,h)\|\le e^{M(t-h)}$. For $\Pi^\pm_{\rho_j,0}w(0)=0$, the variation of constants formula and \eqref{block} yield
\begin{equation}\label{blocksource}
 \norm{w(T)}\le\epsilon\norm{w(0)}
 +\int_0^T e^{M(T-h)}\norm{g(h)}\dd h .
\end{equation}
Here the contraction acts only on $w(0)$. Translation gives the same bound for a common centre $b_0$ in \eqref{projs} and \eqref{limitA}, with $|x|$ replaced by $|x-b_0|$ in \eqref{limitA}.

\subsection{Construction of the even solution}
\begin{lemma}\label{lem:even}
There is an even solution $S$ satisfying \eqref{data} and \eqref{inv}, and a continuously differentiable $\rho(t)$ for all sufficiently large $t$, such that $\rho(t)/t\to c$ and
\begin{align}
 \|S(t,\cdot)-Y_{\rho(t)}\|_2&=O(\E(\rho(t))),\label{Seven}\\
 \rho'(t)&=V(\rho(t))+O(\E(\rho(t))),\label{rho}\\
 \norm{S_t(t,\cdot)-V(\rho(t))\partial_\rho Y_{\rho(t)}}&=O(\E(\rho(t)))
 \quad\text{as }t\to\infty .\label{St}
\end{align}
\end{lemma}
\begin{proof}
We first describe how to choose a radius for a nearby even function $U$. For a trial radius $q$ put
\[
 H_U(q)=\ell\big(y\mapsto U(q+y)-Y_q(q+y)\big).
\]
Suppose $U$ has uniformly bounded $X^2$ norm, $q_0$ is large and $\delta=\|U-Y_{q_0}\|_\infty$ is small. Differentiation gives
\begin{equation}\label{Hprime}
 H_U'(q)=\ell\big((U'-\partial_xY_q)(q+\cdot)
                 -(\partial_qY_q)(q+\cdot)\big).
\end{equation}
The first term inside the functional has norm at most $C_{24}\sqrt{\delta+|q-q_0|}$ by interpolation and \eqref{yder}. By \eqref{yder} and \eqref{tight}, $\ell((\partial_qY_q)(q+\cdot))\to1$ since $G(-2q-\cdot)$ tends to zero locally. Thus $H_U'\le-1/2$ on a fixed neighbourhood of $q_0$ for small $\delta$ and large $q_0$. As $|H_U(q_0)|\le\|\ell\|\delta$, the unique nearby zero $q_1$ satisfies
\begin{equation}\label{reproj}
 |q_1-q_0|+\|U-Y_{q_1}\|_\infty\le C_{25}\delta .
\end{equation}
The constant depends only on $\ell$ and the uniform bound for $\partial_qY_q$. The required smallness of $\delta$ may also depend on the derivative bound for $U$.

For a large number $q_*$ take
\begin{equation}\label{startS}
 S_i(0,x)=Z_i(x-q_*)Z_i(-x-q_*)\quad\text{for }x\in\R,\ i=1,2 .
\end{equation}
The function $S(0,\cdot)$ in \eqref{startS} is even, belongs to $X_0$ and takes values in $[0,\beta]$. The product differs from $M_{q_*,i}$ by $(1-Z_i(x-q_*))(1-Z_i(-x-q_*))$. At least one factor is $O(q_*^{-\nu})$ by \eqref{tails}. Consequently $\|S(0,\cdot)-Y_{q_*}\|_\infty=O(q_*^{-\nu})$. Lemma~\ref{lem:flow} and the initial derivative bounds give a uniform $X^2$ bound for all $t\ge0$, independent of $q_*$. By \eqref{reproj} and evenness we can choose $\rho_0$ so that $\Pi^\sigma_{\rho_0,0}(S(0,\cdot)-Y_{\rho_0})=0$ for both signs.

Take $\epsilon>0$ such that $C_{25}\epsilon<1/4$, and fix $T$ from Lemma~\ref{lem:block}. At $t_j=jT$ let $\rho_j$ be the selected radius, put $e_j=S(t_j,\cdot)-Y_{\rho_j}$ and $a_j=\|e_j\|_\infty$. Assume $\Pi^\sigma_{\rho_j,0}e_j=0$ for both signs. On $0\le h\le T$ solve $q'(h)=V(q(h))$, $q(0)=\rho_j$. As long as $\rho_j$ is sufficiently large,
\begin{equation}\label{free}
 c/2\le q'(h)\le c,\qquad q(h)=\rho_j+ch+O_T(\rho_j^{-\nu}).
\end{equation}
Let $w(h,\cdot)=S(t_j+h,\cdot)-Y_{q(h)}$. Then
\begin{equation}\label{wblock}
 w_h+DLw=J(Y_{q(h)})w+N(w)-\mathcal R_{q(h)}\quad\text{for }0<h\le T .
\end{equation}
Since $F$ is quadratic, the remainder $N(w)$ is independent of the point of expansion. All values lie in a fixed bounded set. The Lipschitz bound for $F$, \eqref{res} and Gronwall's inequality give
\begin{equation}\label{step}
 \sup_{0\le h\le T}\|w(h,\cdot)\|_\infty
 \le C_{26}(T)(a_j+\E(\rho_j)).
\end{equation}
For $x\ge0$, $Y_q(x)-Z(x-q)=O(q^{-\nu})$ uniformly by \eqref{tails} and \eqref{Y}. Reflection and \eqref{free} therefore verify \eqref{limitA} as the initial radius tends to infinity. Applying \eqref{blocksource} to \eqref{wblock} and using \eqref{step} to bound the quadratic term yields
\[
 \|w(T,\cdot)\|_\infty\le\epsilon a_j+
 C_{27}(T)\big(a_j^2+\E(\rho_j)\big).
\]
Apply \eqref{reproj} at $q(T)$ to choose $\rho_{j+1}$. For small $a_j$ and large $\rho_j$ this gives
\begin{equation}\label{iteration}
 a_{j+1}\le\tfrac12 a_j+C_{28}(T)\E(\rho_j),\qquad
 |\rho_{j+1}-q(T)|\le C_{29}(T)(a_j+\E(\rho_j)).
\end{equation}
Fix $a^\circ>0$ so small that $a_j\le a^\circ$ permits \eqref{reproj} throughout \eqref{step} and gives \eqref{iteration} for all sufficiently large $\rho_j$. Require also $C_{29}(T)a^\circ<cT/8$. Now take $q_*$ so large that $a_0\le a^\circ$ and, for all $\rho\ge\rho_0$, $C_{28}(T)\E(\rho)\le a^\circ/2$ and $C_{29}(T)\E(\rho)<cT/8$. Thus $a_{j+1}\le a^\circ$ and $|\rho_{j+1}-q(T)|<cT/4$ whenever $a_j\le a^\circ$ and $\rho_j\ge\rho_0$. By \eqref{free} and \eqref{iteration}, induction gives
\[
 cT/4\le\rho_{j+1}-\rho_j\le2cT\quad\text{for }j\ge0 .
\]
In particular $\rho_j$ grows linearly in $j$. Iteration of \eqref{iteration} shows $a_j=O(\E(\rho_j))$ as $j\to\infty$. Indeed the initial error contributes $2^{-j}a_0$, the terms from indices below $j/2$ are exponentially small, and $\E(\rho_k)\le C_{30}\E(\rho_j)$ for $j/2\le k\le j$.

For each intermediate time $t=t_j+h$, take the zero of $H_{S(t,\cdot)}$ near $q(h)$. By \eqref{step} and \eqref{reproj} this defines $\rho(t)$ with
\begin{equation}\label{e0}
 \|e(t,\cdot)\|_\infty=O(\E(\rho(t))),\qquad
 e(t,x)=S(t,x)-Y_{\rho(t)}(x) .
\end{equation}
At $t=t_{j+1}$ the two choices of radius coincide with $\rho_{j+1}$ by local uniqueness of the zero of $H_{S(t,\cdot)}$. Since $H_{S(t,\cdot)}^\prime(\rho(t))\le-1/2$ by \eqref{Hprime} for large $t$, the implicit function theorem gives a $C^1$ function $\rho$ across each such endpoint. By \eqref{free} and \eqref{iteration} we have $\rho(t)/t\to c$. Since $Y_\rho$ tends to $\beta$ locally as $\rho\to\infty$, \eqref{e0} proves \eqref{inv} for $S$.

We now recover the velocity at each time. In the next calculation write $\rho=\rho(t)$, $V=V(\rho)$ and $\widetilde e(y)=e(t,\rho+y)$. Differentiating $\ell(\widetilde e)=0$ and using \eqref{normal} gives
\begin{align}\label{phase-eq}
 &(\rho'-V)\ell\big((\partial_\rho Y_\rho)(\rho+\cdot)-\widetilde e'\big)
 \notag\\
 &\quad=(V-c)\ell(\widetilde e')
 +\ell\big((J(Y_\rho(\rho+\cdot))-J(Z))\widetilde e
               +N(\widetilde e)-\mathcal R_\rho(\rho+\cdot)\big).
\end{align}
Indeed, at fixed $x$ the additional source in the equation for $e$ is $-(\rho'-V)\partial_\rho Y_\rho$, and evaluating at $\rho+y$ adds $\rho'\widetilde e'$. By interpolation $\|\widetilde e'\|_\infty=O(\sqrt{\E(\rho)})$. Since $\rho^{-2\nu}=O(\E(\rho))$, the first term on the right of \eqref{phase-eq} is $O(\E(\rho))$. In the second line of \eqref{phase-eq} the Jacobian difference is bounded, $\|\widetilde e\|_\infty=O(\E(\rho))$ by \eqref{e0}, and $\|N(\widetilde e)\|_\infty=O(\E(\rho)^2)$. By \eqref{res}, $\|\mathcal R_\rho\|_\infty=O(\E(\rho))$ as well. The factor of $\rho'-V$ tends to one by \eqref{yder} and \eqref{tight}. This proves \eqref{rho}.

Finally the coefficient in the linear difference $F(S)-F(Y_\rho)$ is the average of $J$ along the segment, with uniformly bounded spatial derivatives through order two. The source $-\mathcal R_\rho-(\rho'-V)\partial_\rho Y_\rho$ is $O(\E(\rho))$ in $X^2$. Applying \eqref{smoothing} on $[t-1,t]$ gives \eqref{Seven}, since $\rho(t)\sim ct$. The bound on $L$ from Lemma~\ref{lem:flow} and the equation for $S$ give \eqref{St}.
\end{proof}

\subsection{The next term in the velocity of the even solution}
In this subsection $0<\nu\le1/2$. For $q\ge1$ set
\[
 \Lambda(q)=
 \begin{cases}
 1&\text{if }0<\nu<1/2,\\
 1+\log q&\text{if }\nu=1/2 .
 \end{cases}
\]
To find the term of order $l^{-2\nu}$ in $\rho'(t)$, we evaluate $\ell(\mathcal R_\rho(\rho+\cdot))$ in \eqref{phase-eq}. At $x=\rho+y$ the left front contributes through $L(a_lQ)(-l-y)$, even for $y$ near zero where $a_l(-l-y)=0$.

Set $B=B_-$, $\Delta B=B_- -B_+$ and
\[
 C_\pm^*=J_\pm^{-1}\big(DM_\pm-N(B_\pm)\big).
\]
\begin{lemma}\label{lem:secondtail}
As $q\to\infty$,
\begin{align}
 Z(-q)&=\beta-Bq^{-\nu}+C_-^*q^{-2\nu}
            +O(q^{-3\nu}\Lambda(q)),\label{back2}\\
 Z(q)&=B_+q^{-\nu}+C_+^*q^{-2\nu}
            +O(q^{-3\nu}\Lambda(q)).\notag
\end{align}
Moreover, for some $C_{39}>0$,
\begin{equation}\label{Qtail}
 |Q(y)-\Delta B\,{\bf1}_{\{y>0\}}|\le C_{39}\br y^{-\nu}
 \quad\text{for }y\in\R .
\end{equation}
\end{lemma}
\begin{proof}
Choose a smooth $\widehat Z$ in the square equal to the three explicit terms of \eqref{back2} on the left and the two explicit terms on the right, outside a sufficiently large interval. This is possible because $B_\pm\gg0$. In calculating $L\widehat Z$ at $\pm q$ split off $\beta{\bf1}_{\{y<0\}}+H_\nu(y)$. For this calculation we use \eqref{op} at points of local smoothness for locally integrable functions with integrable tails against $(1+|y|)^{-1-\nu}$. The integrals at $\pm q$ are absolutely convergent since $\nu<1$. By scaling, $LH_\nu(\pm q)=q^{-2\nu}M_\pm$. Put $g(y)=\widehat Z(y)-\beta{\bf1}_{\{y<0\}}-H_\nu(y)$. Then $g(y)=O(|y|^{-\nu})$ near zero and $|g(y)|+|y||g'(y)|=O(|y|^{-2\nu})$ on both tails. Thus the integral for $Lg(\pm q)$ over increments below $q/2$ is bounded in absolute value by
\[
 C_{40}q^{-1-2\nu}\int_0^{q/2}h^{-\nu}\dd h=O(q^{-3\nu}).
\]
On the complement, split at $|y|=2q$ in the integration variable in \eqref{op}. This gives a bound
\[
 C_{41}\left(q^{-3\nu}+q^{-1-\nu}
                  \left(1+\int_1^{2q}r^{-2\nu}\dd r\right)\right)
 =O(q^{-3\nu}\Lambda(q)).
\]
Since $1+\nu\ge3\nu$, we have $c\widehat Z'(\pm q)=O(q^{-1-\nu})=O(q^{-3\nu})$. The coefficients of $q^{-\nu}$ and $q^{-2\nu}$ in $DL\widehat Z-F(\widehat Z)$ cancel by the definitions of $B_\pm$ and $C_\pm^*$. It follows that the residual of \eqref{wave} at $\widehat Z$ is $O(q^{-3\nu}\Lambda(q))$.

For the comparison, put $w(y)=\br y^{-\alpha}(1+\log\br y)^j$ with $0<\alpha\le1+\nu$ and $j=0$ or $1$. The split just used gives
\[
 |L(p_0 w)(y)|\le C_{42}\left(q^{-\nu}w(q)+q^{-1-\nu}
              \int_0^{2q}w(h)\dd h\right)\le C_{43}w(y)
 \quad\text{for }q=|y|\ge4 .
\]
For the local part one uses $|w'(y)|\le C_{44}w(y)/q$. For the last inequality, the integral is bounded for $\alpha>1$, is $O((1+\log q)^{j+1})$ for $\alpha=1$, and is $O(q^{1-\alpha}(1+\log q)^j)$ for $\alpha<1$. The same estimate on a bounded interval follows by smoothness. The operator acting on $Z-\widehat Z$ has the averaged Jacobian between $Z$ and $\widehat Z$, cooperative and converging to $J_\pm$ on the two ends. Dilation of $p_0w$ and $p_0$ by a large fixed factor therefore gives strict exterior inequalities as in Lemma~\ref{lem:tails}. With $\alpha=3\nu$ and $j={\bf1}_{\{\nu=1/2\}}$, a large multiple of the dilated $p_0w$ absorbs the residual and dominates both signs of the difference on the middle interval. Both signs tend to zero at infinity. Division by the dilated $p_0$ and the maximum argument in Lemma~\ref{lem:tails} prove \eqref{back2} and its right-hand counterpart.

For \eqref{Qtail} choose a smooth function $U$ equal to zero on the left tail and to $\Delta B$ on the right tail. By \eqref{psiends}, $Q-U$ vanishes at both ends. Since $J_+\Delta B=(J_+-J_-)B$, \eqref{corr}, \eqref{tails} and the bound $LU(y)=O(|y|^{-\nu})$ give $\Lop(Q-U)=O(|y|^{-\nu})$. Applying the exterior comparison to $\pm(Q-U)$ with $\alpha=\nu$ and $j=0$ gives $|Q(y)-U(y)|=O(|y|^{-\nu})$ as $|y|\to\infty$, which proves \eqref{Qtail}.
\end{proof}

\begin{lemma}\label{lem:ell2}
For $q\ge2$ and $f\in X$,
\begin{align}
 |\ell(f)|&\le C_{45}\left(\sup_{|y|\le q}|f(y)|+
                 q^{-\nu}\|f\|_\infty\right),\label{elltail}\\
 \ell\big(\beta\min\{1,(|\cdot|/q)^{1-\nu}\}\big)
 &\le C_{46}q^{-\nu}\Lambda(q).\label{ellmom}
\end{align}
\end{lemma}
\begin{proof}
Take a smooth $0\le\vartheta\le1$ vanishing on $[-1/2,1/2]$ and equal to one for $|y|\ge1$. The function $p_q^\circ(y)=p_0(y)\vartheta(y/q)$ equals $p_2^\circ(2y/q)$ for $q\ge2$. Thus $\|Lp_q^\circ\|_\infty+\|(p_q^\circ)'\|_\infty=O(q^{-\nu})$. By \eqref{ends} we have $\Lop p_q^\circ\le-2\lambda_0p_q^\circ+C_{47}q^{-\nu}\beta$ for $q$ large. Applying \eqref{normal} and using positivity and $\inf_{y,i}p_{0,i}(y)>0$ gives $\ell(\beta\vartheta(\cdot/q))=O(q^{-\nu})$. For $y\in\R$ we have $\pm f(y)\le\beta\sup_{|w|\le q}|f(w)|+\norm f\beta\vartheta(y/q)$. Applying $\ell$ to both inequalities proves \eqref{elltail}. For $2^n\le q<2^{n+1}$, the scalar weight in \eqref{ellmom} is at most
\[
 q^{\nu-1}+\sum_{j=0}^n (2^{j+1}/q)^{1-\nu}\vartheta(\cdot/2^j).
\]
After applying $\ell$ the sum is bounded by $C_{48}q^{\nu-1}\sum_{j=0}^n2^{j(1-2\nu)}$, proving \eqref{ellmom}.
\end{proof}

\begin{lemma}\label{lem:comm2}
As $l\to\infty$, uniformly for $|y|\le l/3$,
\begin{align}
 &l^{2\nu}\big([L,a_l]Q(y)+[L,a_l]Q(-l-y)\big)\notag\\
 &\qquad=I_\nu\Delta B+
 O\big(l^{-\nu}\Lambda(l)+(|y|/l)^{1-\nu}\big).\label{comm2}
\end{align}
\end{lemma}
\begin{proof}
Set $a_1$ equal to the multiplier $a_l$ at $l=1$. For $v,z'\in\R$ with $z'\ne v$ put
$K_v(z')=(a_1(v)-a_1(z'))|v-z'|^{-1-\nu}$. Since $\nu<1$, the commutator has the absolutely convergent representation
\[
 l^{2\nu}[L,a_l]Q(lv)
 =c_{1,s}\int_\R K_v(z')Q(lz')\dd z' .
\]
For $|v|\le2$ replacing $Q(lz')$ by $\Delta B\,{\bf1}_{\{z'>0\}}$ costs at most $C_{49}l^{-\nu}\Lambda(l)$. Indeed $|K_v(z')|\le C_{50}\min\{|v-z'|,1\}|v-z'|^{-1-\nu}$. The intervals $|z'|\le1/l$ and $|z'-v|\le1/l$ contribute $O(l^{\nu-1})$. On the rest of $|z'|\le4$, \eqref{Qtail} bounds the error integrand by a constant times
\[
 l^{-\nu}|z'|^{-\nu}|z'-v|^{-\nu}
 \le \tfrac12 l^{-\nu}(|z'|^{-2\nu}+|z'-v|^{-2\nu}).
\]
Integration gives the asserted bound. On $|z'|>4$ the integrable kernel tail suffices.

For $\delta=|v-v_0|\le1/3$ the $L^1$ norm of $K_v-K_{v_0}$ is $O(\delta^{1-\nu})$. On $|z'-v_0|\le2\delta$ integrate the two bounds by the respective distances to power $-\nu$. Outside this interval the mean value theorem gives $C_{51}\delta|z'-v_0|^{-1-\nu}$, using the bounded first derivative of $a_1$. We can therefore use $v_0=0$ and $v_0=-1$ for the two terms in \eqref{comm2}. Their integrals over $z'>0$ are, respectively,
\[
 \int_0^\infty[1-(1+z')^{-\nu}](z')^{-1-\nu}\dd z',
 \qquad -\int_0^\infty(1+z')^{-1-2\nu}\dd z'=-\frac1{2\nu}.
\]
Their sum, multiplied by $c_{1,s}$, is exactly \eqref{Iv}.
\end{proof}

\begin{lemma}\label{lem:secondvelocity}
For the radius $\rho$ of Lemma~\ref{lem:even},
\begin{equation}\label{secondv}
 \rho'=c-\mu(2\rho)^{-\nu}-A_\nu(2\rho)^{-2\nu}
         +O(\rho^{-3\nu}\Lambda(\rho))\quad\text{as }t\to\infty .
\end{equation}
\end{lemma}
\begin{proof}
We first compute the projection of the residual in \eqref{res}. Write $l=2\rho$, $\epsilon=l^{-\nu}$, $y=x-\rho$, $y'=-l-y$ and $w=\beta-Z(y')$. For $|y|\le l/3$ set $a_*=a_l(y)=(l+y)^{-\nu}$. By Lemma~\ref{lem:secondtail},
\begin{equation}\label{w2}
 w=a_*B-a_*^2 C_-^*+O(l^{-3\nu}\Lambda(l)).
\end{equation}
For $|y|\le l/3$ we have $y'\le-2l/3$, so $a_l(y')$ and all its derivatives vanish. At these points $L(a_lQ)(y')=[L,a_l]Q(y')$. In fact, expanding as in Lemma~\ref{lem:res}, with $V=V(\rho)$, gives the exact identity
\begin{align}
 \mathcal R_\rho(\rho+y)
 &= (J(Z(y))-J_-)(w-a_*B)
       +\mu(a_*-\epsilon)G(y)-\mu\epsilon G(y')\notag\\
 &\quad+D\big([L,a_l]Q(y)+[L,a_l]Q(y')\big)\notag\\
 &\quad+V(2\partial_l a_l-\partial_y a_l)(y)Q(y)
             +\mu\epsilon a_*Q'(y)\notag\\
 &\quad+D^2F[w,a_*Q(y)]-a_*^2N(Q(y)).\label{expanded}
\end{align}
For the sign of the last line, $M_\rho=Z(y)-w$ gives
$(J(Z(y))-J(M_\rho))a_*Q(y)=D^2F[w,a_*Q(y)]$.

By \eqref{dertail} the two terms containing $G$ are $O(l^{-1-\nu})$, as is the term containing derivatives of $a_l$. Since $1+\nu\ge3\nu$, all three terms contribute $O(l^{-3\nu})$. Replacing $a_*^2$ and $\epsilon a_*$ by $\epsilon^2$ in the remaining bounded coefficients costs $O(\epsilon^2|y|/l)$. Define the bounded function
\[
 B_0^{\,*}(y)=-(J(Z(y))-J_-)C_-^*+\mu Q'(y)
 +D^2F[B,Q(y)]-N(Q(y))+I_\nu D\Delta B .
\]
By \eqref{comm2}, \eqref{w2} and \eqref{expanded},
\[
 |l^{2\nu}\mathcal R_\rho(\rho+y)-B_0^{\,*}(y)|
 \le C_{52}\big(l^{-\nu}\Lambda(l)+\min\{1,(|y|/l)^{1-\nu}\}\big)
 \quad\text{for }y\in\R .
\]
For $|y|>l/3$, \eqref{res} and boundedness of $B_0^{\,*}$ bound the left hand side uniformly, and $\min\{1,(|y|/l)^{1-\nu}\}\ge3^{\nu-1}$. Apply \eqref{ellmom}. Since $\ell(J(Z)C_-^*)=\ell(\Lop C_-^*)=0$, the first term in $B_0^{\,*}$ contributes $\ell(DM_- -N(B))$. The identity
\[
 D^2F[B,Q]-N(Q)=N(B)-N(\Psi)
\]
then yields
\begin{equation}\label{projectres}
 \ell(\mathcal R_\rho(\rho+\cdot))
 =A_\nu l^{-2\nu}+O(l^{-3\nu}\Lambda(l)).
\end{equation}

Return to \eqref{phase-eq}. We now have the full bound $\|\widetilde e\|_2=O(l^{-2\nu})$ by \eqref{Seven}. The term $(V-c)\ell(\widetilde e')$ is therefore $O(l^{-3\nu})$. On $|y|\le l/3$, $J(Y_\rho(\rho+y))-J(Z(y))=O(l^{-\nu})$ by \eqref{Y} and \eqref{tails}, and the difference is bounded globally. The product of this matrix difference with $\widetilde e$ is $O(l^{-3\nu})$ for $|y|\le l/3$ and $O(l^{-2\nu})$ on $\R$. Taking $q=l/3$ in \eqref{elltail} therefore bounds the projection of the product by $O(l^{-3\nu})$. Likewise $\ell(G(-l-\cdot))=O(l^{-\nu})$, so the factor multiplying $\rho'-V$ in \eqref{phase-eq} equals $1+O(l^{-\nu})$ by \eqref{yder}. Combining these estimates with \eqref{projectres} gives \eqref{secondv}.
\end{proof}

\subsection{Estimates at the ends of the wave and on the scale of the separation}
In the rest of this section $0<\nu\le1/3$, and $m$, $\lambda_m$ and $\delta_m$ are as in \eqref{orders}. We retain all powers $(2\rho)^{-j\nu}$ with $j\nu\le1$. When $m\nu=1$, integration of a tail proportional to $|y|^{-1}$ accounts for the factor $\lambda_m$ in the error.

Put $X^\infty=\bigcap_{k\ge1}X^k$. For $U\in X^\infty$ and vectors $u_{h,\pm}$ put
\[
 T_h[U](y)=u_{h,\pm}|y|^{-h\nu}\quad\text{for }\ \pm y>0,\quad 0\le h\le m .
\]
We write $U\in\mathcal A_m$ if such vectors exist and
\begin{align}
 U(y)&=\sum_{h=0}^m T_h[U](y)+O(\delta_m(|y|))
              \quad\text{as }|y|\to\infty,\label{algtail}\\
 |U^{(i)}(y)|&\le C_{60}(i)\br y^{-1-\nu}
              \quad\text{for }i\ge1,\ y\in\R .\label{algder}
\end{align}
The same notation applies to scalar functions. The coefficients are unique since $\delta_m(q)=o(q^{-m\nu})$. The class $\mathcal A_m$ is closed under addition, componentwise multiplication and differentiation. Indeed, every omitted product has exponent at least $(m+1)\nu$. For each positive derivative the coefficients in \eqref{algtail} are all zero by \eqref{algder} and $(m+1)\nu\le1+\nu$. The product rule preserves \eqref{algder}.

\begin{lemma}\label{lem:algtail}
We have $Z\in\mathcal A_m$. If $f\in\mathcal A_m$ and $\ell(f)=0$, the problem
\begin{equation}\label{algpin}
 \Lop U=f\quad\text{on }\R,\qquad (U(0))_1=0
\end{equation}
has a unique solution in $X^2$, and $U\in\mathcal A_m$.
\end{lemma}
\begin{proof}
Take any smooth bounded $\widehat U$ equal to a prescribed sum of the powers in \eqref{algtail} outside a bounded interval. By scaling,
\begin{equation}\label{calcL}
 L\widehat U(\pm q)=
 \sum_{h=0}^{m-1}q^{-(h+1)\nu}\big(LT_h[\widehat U]\big)(\pm1)
 +O(\delta_m(q))\quad\text{as }q\to\infty .
\end{equation}
Since $h\nu<1$ for $0\le h<m$, the difference $\widehat U-\sum_{h=0}^{m-1}T_h[\widehat U]$ is locally integrable and agrees with $T_m[\widehat U]$ on both tails. We estimate $L$ applied to this difference as a whole. In the integral at $\pm q$, increments up to $q/2$ contribute at most $C_{61}q^{-1-m\nu}\int_0^{q/2}h^{-\nu}\dd h$. For the larger increments, splitting the integration variable at modulus $2q$ gives the bound
\[
 C_{62}\left(q^{-(m+1)\nu}
 +q^{-1-\nu}\left(1+\int_1^{2q}h^{-m\nu}\dd h\right)\right)
 =O(\delta_m(q)).
\]
This proves \eqref{calcL}, including the case $m\nu=1$.

Write $z_{h,\pm}$ for the coefficients sought for $Z$ and start with $z_{0,-}=\beta$ and $z_{0,+}=0$. In the recursion below, $T_i[Z]$ denotes the power with the two coefficients already chosen at index $i$. Choose the next pair by
\begin{equation}\label{zcoef}
 J_\pm z_{h,\pm}=D(LT_{h-1}[Z])(\pm1)
  -\sum_{i=1}^{h-1}\mathfrak b(z_{i,\pm},z_{h-i,\pm})
 \quad\text{for }1\le h\le m .
\end{equation}
Indeed, \eqref{ends} gives the invertibility of $J_\pm$. For $0\le i<m$ the two values $(LT_i[Z])(\pm1)$ are bounded linear functions of $(z_{i,-},z_{i,+})$. In \eqref{op} the numerator vanishes to first order at the evaluation point, is $O(1+|w|^{-i\nu})$ near $w=0$ and stays bounded at infinity. The integral thus converges absolutely since $i\nu<1$.

By \eqref{zcoef} the first pair is $(-B_-,B_+)$. Both expansions therefore lie in the open square for sufficiently large $|y|$. Join them smoothly through $[0,\beta]$ to obtain $\widehat Z$. Since $\widehat Z'=O(|y|^{-1-\nu})$, equations \eqref{calcL} and \eqref{zcoef} give
\[
 DL\widehat Z-c\widehat Z'-F(\widehat Z)=O(\delta_m(|y|))
 \quad\text{as }|y|\to\infty .
\]
The Jacobian averaged between $Z$ and $\widehat Z$ is cooperative and tends to $J_\pm$ at the respective ends. Apply the exterior comparison in the proof of Lemma~\ref{lem:secondtail} to $Z-\widehat Z$ with exponent $(m+1)\nu\le1+\nu$ and logarithmic exponent $\mathbf{1}_{\{m\nu=1\}}$. This proves \eqref{algtail} for $Z$, and \eqref{dertail} gives \eqref{algder}.

For \eqref{algpin}, the semigroup integral in the proof of Lemma~\ref{lem:psi} with $f$ in place of $f_0$ gives the unique normalised solution $U$. Let $f_{h,\pm}$ be the coefficients of $f$ in \eqref{algtail}. At each fixed time $t$, spatial translation and the integral equation give $(\mathcal T(t)f)(y)\to e^{tJ_\pm}f_{0,\pm}$ as $y\to\pm\infty$. Since $\ell(f)=0$, the majorant in \eqref{gap} is integrable in time. Passing to the limit in the integral and using $G(\pm\infty)=0$ gives $u_{0,\pm}=J_\pm^{-1}f_{0,\pm}$. Since $J(Z)-J_\pm=2\mathfrak b(Z-z_{0,\pm},\cdot)$, choose the powers for $U$ successively by
\begin{equation}\label{ucoef}
 \begin{aligned}
 J_\pm u_{h,\pm}
 &= f_{h,\pm}+D(LT_{h-1}[U])(\pm1)\\
 &\quad -2\sum_{i=1}^h\mathfrak b(z_{i,\pm},u_{h-i,\pm})
 \quad\text{for }1\le h\le m .
 \end{aligned}
\end{equation}
For a smooth extension $\widehat U$ of the two sums, \eqref{calcL} and \eqref{ucoef} give $\Lop\widehat U-f=O(\delta_m(|y|))$ at both ends. Apply the comparison in Lemma~\ref{lem:secondtail} to $\pm(U-\widehat U)$ with matrix $J(Z)$, exponent $(m+1)\nu$ and logarithmic exponent $\mathbf{1}_{\{m\nu=1\}}$. This gives \eqref{algtail} for $U$. All positive derivatives of $U$ vanish at infinity by interpolation. For $i\ge1$,
\[
 \Lop U^{(i)}=f^{(i)}-
 \sum_{h=1}^i\binom ih (J(Z))^{(h)}U^{(i-h)} .
\]
By \eqref{dertail} and boundedness of all derivatives, the right hand side is $O(\br y^{-1-\nu})$. Comparison with the weight used for \eqref{dertail} proves \eqref{algder}.
\end{proof}

We next consider a variable $\xi$ measured in units of the separation. For $0<\alpha\le1$ let $\mathcal H^\alpha$ consist of bounded functions $H$ on $\R$ with finite norm
\begin{equation}\label{Hnorm}
 \norm H+
 \sup_{0<|h|\le1}\frac{\|H(\cdot+h)-H\|_\infty}{|h|^\alpha}
 +\sup_{0<|h|\le1/2}\frac{\|H((1+h)\cdot)-H\|_\infty}{|h|^\alpha}.
\end{equation}
For $\alpha>\nu$ we also use \eqref{op} for bounded $\alpha$-H\"older functions, since the integral converges absolutely. The last term of \eqref{Hnorm} controls changes in the separation even at points far from both fronts. For $\xi\in\R$ put $\xi^\dagger=-1-\xi$. Since $((1+h)\xi)^\dagger=(1+h)\xi^\dagger+h$, the two difference bounds in \eqref{Hnorm} imply that $H(\xi^\dagger)$ belongs to $\mathcal H^\alpha$ whenever $H$ does. It is closed under products by the difference formula for a product. Set
\begin{equation}\label{alphalist}
 \gamma_j=1-(j-1)\nu\quad\text{for }1\le j\le m .
\end{equation}
In particular $\gamma_m\ge\nu$, and $\gamma_j+j\nu=1+\nu$.

\begin{lemma}\label{lem:HolderL}
If $\nu<\alpha\le1$, then $L$ maps $\mathcal H^\alpha$ boundedly into $\mathcal H^{\alpha-\nu}$. If $H\in\mathcal H^\alpha$, $H(0)=0$ and $0\le\gamma<\alpha$, then
\begin{equation}\label{powerprod}
 H(\xi)b_\pm|\xi|^{-\gamma}\quad\text{for }\ \pm\xi>0
\end{equation}
extended by zero at $0$, belongs to $\mathcal H^{\alpha-\gamma}$ for fixed constants $b_\pm$.
\end{lemma}
\begin{proof}
For bounded $g$ with translation seminorm $[g]_\alpha$ from \eqref{Hnorm}, splitting \eqref{op} at $0<r\le1$ gives
\[
 \norm{Lg}\le C_{63}\big([g]_\alpha r^{\alpha-\nu}
                              +\norm g r^{-\nu}\big).
\]
Take $g=H$ and $r=1$ to bound $\|LH\|_\infty$. Next take $r=|h|$ and let $g$ be either $H(\cdot+h)-H$ or $H((1+h)\cdot)-H$. By \eqref{Hnorm}, $\|g\|_\infty=O(|h|^\alpha)$ and $[g]_\alpha=O(1)$, so $\|Lg\|_\infty=O(|h|^{\alpha-\nu})$. Translation invariance and the identity $L[H((1+h)\cdot)]=(1+h)^\nu(LH)((1+h)\cdot)$ give the two required bounds for $LH$.

For \eqref{powerprod} use $|H(\xi)|\le C_{64}\min\{1,|\xi|^\alpha\}$. At distances at most $2|h|$ from zero this bound controls the translated difference by $C_{65}|h|^{\alpha-\gamma}$. Farther out, the difference of $H$ costs $O(|h|^\alpha|\xi|^{-\gamma})$ after multiplication. The difference of the powers costs $O(|h||\xi|^{\alpha-\gamma-1})$. Since $|\xi|>2|h|$ and $\alpha-\gamma\le1$, both contributions are $O(|h|^{\alpha-\gamma})$. For a dilation, on $|\xi|\le1$ use the translation estimate just proved with increment $h\xi$. On $|\xi|>1$, use \eqref{Hnorm} and $|(1+h)^{-\gamma}-1|=O(|h|)$.
\end{proof}

Fix a nonnegative smooth $\varphi$ supported in $(-1,1)^2$ with integral one. For $q\ge2$ and $x\in\R$ put
\[
 l=2q,\qquad \varepsilon=l^{-\nu},\qquad
 y=x-q,\qquad y^\dagger=-x-q,\qquad \xi=y/l .
\]
Thus $y^\dagger/l=\xi^\dagger$. For $H(\xi^\dagger)=H(\xi)$ define
\begin{equation}\label{moll}
 \begin{aligned}
 B_H(y,l)&=\int_{\R^2}\varphi(h,k)H\left(\frac{y-h}{l-k}\right)\dd h\dd k,\\
 \mathcal M_q H(x)&=\tfrac12\big(B_H(y,l)+B_H(y^\dagger,l)\big).
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:moll}
For symmetric $H\in\mathcal H^\alpha$ with $\nu\le\alpha\le1$, uniformly in $x$ as $l\to\infty$,
\begin{align}
 \mathcal M_qH(x)&=H(\xi)+O(l^{-\alpha}),\notag\\
 \partial_q^i\partial_x^k\mathcal M_qH(x)&=O_{i,k}(l^{-\alpha})
                \quad\text{for }i+k\ge1,\label{mollnorm}\\
 L_x\mathcal M_qH(x)&=
 \begin{cases}
 l^{-\nu}(LH)(\xi)+O(l^{-\alpha})&\text{if }\alpha>\nu,\\
 O(l^{-\nu}\log l)&\text{if }\alpha=\nu .
 \end{cases}\label{mollL}
 \end{align}
Here $L_x$ denotes the operator \eqref{op} acting in $x$.
\end{lemma}
\begin{proof}
On the support of $\varphi$ the argument of $H$ differs from $\xi$ by a dilation of factor $1+O(l^{-1})$ followed by a translation of size $O(l^{-1})$. Thus \eqref{Hnorm} bounds the change of $H$ by $O(l^{-\alpha})$. Extend $(y,l)\mapsto H(y/l)$ by zero for $l\le0$. Then $B_H$ is a convolution in $(y,l)$, and all derivatives fall on the smooth kernel. Every derivative of $\varphi$ of positive order has integral zero. In the differentiated integral we may therefore subtract $H(\xi)$ from $H((y-h)/(l-k))$, obtaining the bound $O(l^{-\alpha})$ for every such derivative of $B_H$. Reflection gives \eqref{mollnorm}.

If $\alpha>\nu$, Fubini's theorem and scaling in \eqref{op} replace $H$ in the integral by $(l-k)^{-\nu}LH$. Absolute integrability follows from the bound by a multiple of $|h'|^{\alpha-1-\nu}$ at small spatial increments $h'$. By Lemma~\ref{lem:HolderL} the resulting difference from $l^{-\nu}(LH)(\xi)$ is $O(l^{-\alpha})$. If $\alpha=\nu$, for increments of size below one use \eqref{mollnorm} with $k=1$. Between one and $l$ the numerator is bounded by $C_{66}l^{-\nu}|h'|^\nu$ by \eqref{Hnorm}. Beyond $l$ use boundedness. The three bounds are $O(l^{-\nu})$, $O(l^{-\nu}\log l)$ and $O(l^{-\nu})$, respectively, proving the last line of \eqref{mollL}.
\end{proof}

For $U\in\mathcal A_m$ and $0\le h<m$ set
\begin{equation}\label{comcoeff}
 \mathcal C_h[U](\xi)=c_{1,s}\int_{\R}
 \frac{\chi(\xi)-\chi(w)}{|\xi-w|^{1+\nu}}\,T_h[U](w)\dd w
 \quad\text{for }\xi\in\R .
\end{equation}
We write $\chi_l(y)=\chi(y/l)$.

\begin{lemma}\label{lem:commall}
The functions $\mathcal C_h[U]$ belong to $\mathcal H^1$. Uniformly in $y\in\R$,
\begin{equation}\label{commall}
 [L,\chi_l]U(y)=\sum_{h=0}^{m-1}\varepsilon^{h+1}\mathcal C_h[U](y/l)
             +O(\delta_m(l))\quad\text{as }l\to\infty .
\end{equation}
\end{lemma}
\begin{proof}
Since $h\nu<1$, the singularity of $T_h[U]$ at zero is integrable. To check the Lipschitz bound, split off the part of $T_h[U]$ supported near zero with a smooth cutoff equal to one on $[-1/12,1/12]$ and zero outside $[-1/6,1/6]$. This part contributes zero for $|\xi|<1/3$, and has bounded derivative elsewhere by separation of the supports. For the remaining smooth bounded function with bounded first derivative, change variables to $w=\xi+z$ and differentiate at fixed $z$. The numerator and its derivative are $O(\min\{|z|,1\})$. This proves the translation estimate in \eqref{Hnorm}. For $|\xi|>2$ the integrand in \eqref{comcoeff} vanishes for $|w-\xi|<|\xi|/2$. Differentiating the kernel at fixed $w$ on the remaining region gives a bound $C_{67}|\xi|^{-1-\nu}$ for the derivative, using local integrability near zero and boundedness for $|w|\ge1$. This proves the dilation estimate.

By scaling, the exact commutator is given by \eqref{comcoeff} with $T_h[U](w)$ replaced by $\varepsilon U(lw)$. On $|w|\ge1/6$, replacing $U(lw)$ by $\sum_{h<m}\varepsilon^hT_h[U](w)$ costs $O(l^{-m\nu})$ uniformly by \eqref{algtail}. The absolute integral of the kernel with the cutoff difference is uniformly bounded. On $|w|<1/6$ the same kernel is uniformly bounded pointwise since $\chi$ is constant on $[-1/3,1/3]$. There the $L^1$ error in this replacement is at most
\[
 C_{68} l^{-1}\left(1+\int_1^l r^{-m\nu}\dd r\right)
 \le C_{69}l^{-m\nu}\lambda_m(l).
\]
Indeed, the range $|w|\le1/l$ costs $O(l^{-1})$ since $h\nu<1$ for every retained power. On $1/l<|w|<1/6$, \eqref{algtail} bounds the error by a constant times $|lw|^{-m\nu}$, which gives the integral above. Multiplication by $\varepsilon$ proves \eqref{commall}.
\end{proof}

\subsection{Successive corrections to the speed and the profile}
For a function $f$ of $y,\xi$ write
\[
 \mathfrak S f=f(y,\xi)+f(y^\dagger,\xi^\dagger).
\]
The same convention applies to functions of either variable alone. Put $U_0=Z$ and $H_0(\xi)=\beta\mathbf{1}_{(-1,0)}(\xi)$. For $1\le j\le m$ we construct a number $\eta_j$, a profile $U_j\in\mathcal A_m$ and a function $H_j\in\mathcal H^{\gamma_j}$ with
\begin{equation}\label{pins}
 (U_j)_1(0)=0,\qquad H_j(\xi^\dagger)=H_j(\xi),\qquad H_j(0)=H_j(-1)=0 .
\end{equation}
The function $H_j$ accounts for the variation of the interaction over distances comparable to $l$. For $1\le j<m$, the value $(LH_j)(0)$ enters the equation of order $j+1$ at the right front.

Suppose the terms of index less than $j$ have been constructed. For $0\le i<j$ define, off $\{0,-1\}$,
\begin{equation}\label{TT}
 T_i^*(\xi)=\sum_{k=0}^i T_{i-k}[U_k](\xi),\quad
 \mathcal W_i(\xi)=\mathfrak S\big(\chi(\xi)T_i^*(\xi)\big),\quad
 D_i^*(\xi)=T_i^*(\xi)-T_i^*(\xi^\dagger).
\end{equation}
Thus $\mathcal W_0=H_0$ away from the two endpoints and $D_0^*=0$ wherever $\chi(\xi)\chi(\xi^\dagger)>0$. Set $\mathcal J_1=0$ and $\mathcal J_j=LH_{j-1}$ for $2\le j\le m$. Define
\begin{align}
 A_j(\xi)={}&D\sum_{k=0}^{j-1}\mathfrak S\big(\mathcal C_{j-1-k}[U_k](\xi)\big)
                   +D\,\mathcal J_j(\xi)\notag\\
 &+\chi(\xi)\chi(\xi^\dagger)
       \sum_{i=1}^{j-1}\mathfrak b(D_i^*,D_{j-i}^*)\notag\\
 &-\sum_{i=1}^{j-1}
       \big(2\mathfrak b(\mathcal W_i,H_{j-i})+\mathfrak b(H_i,H_{j-i})\big).
       \label{Ajrec}
\end{align}
Empty sums are zero. Products in \eqref{Ajrec} are evaluated at $\xi$ and extended by continuity at the two endpoints.

By reflection invariance of $L$ and the symmetry in \eqref{pins}, $A_j$ is symmetric under $\xi\mapsto\xi^\dagger$. We check that $A_j\in\mathcal H^{\gamma_j}$. The commutator coefficients belong to $\mathcal H^1$ by Lemma~\ref{lem:commall}. For $j\ge2$, $\gamma_{j-1}=\gamma_j+\nu>\nu$, so Lemma~\ref{lem:HolderL} gives $LH_{j-1}\in\mathcal H^{\gamma_j}$. The second line of \eqref{Ajrec} is smooth with compact support inside $(-1,0)$. In the last line each singular power in $\mathcal W_i$ has exponent $h\nu\le i\nu<\gamma_{j-i}$. By \eqref{pins} and \eqref{powerprod}, its product with $H_{j-i}$ has exponent at least $\gamma_{j-i}-i\nu=\gamma_j$ and vanishes at the corresponding endpoint. In particular $A_j(-1)=A_j(0)$. Define
\begin{equation}\label{HHrec}
 H_j(\xi)=J(H_0(\xi))^{-1}\big(A_j(\xi)-A_j(0)\big)
 \quad\text{for }\xi\in\R .
\end{equation}
By \eqref{ends} the inverse takes only the two values $J_\pm^{-1}$. The factor $A_j(\xi)-A_j(0)$ vanishes at $\xi=0,-1$. Hence multiplying it by $J(H_0(\xi))^{-1}$ preserves the translation bound in \eqref{Hnorm} and gives the two zeros in \eqref{pins}. For $|h|\le1/2$, dilation preserves the sign of $\xi$. If $\xi$ and $(1+h)\xi$ lie on opposite sides of $-1$, then $|\xi|\le2$, so each point lies within $2|h|$ of $-1$. The zero at $-1$ gives the dilation bound across the jump. Thus $H_j\in\mathcal H^{\gamma_j}$.

For the equation on the scale of a single wave, put
\begin{align}
 f_j(y)&=A_j(0)+\sum_{i=1}^{j-1}
       \big(\eta_i U_{j-i}'(y)-\mathfrak b(U_i(y),U_{j-i}(y))\big),
              \quad\text{for }y\in\R ,\label{fjrec}\\
 \eta_j&=\ell(f_j),\qquad
 \Lop U_j=f_j-\eta_jG\quad\text{on }\R,\qquad (U_j)_1(0)=0 .
 \label{ujrec}
\end{align}
By \eqref{normal}, the right hand side of the equation for $U_j$ is annihilated by $\ell$. Lemma~\ref{lem:algtail} and the product rule for $\mathcal A_m$ complete the induction. In particular
\begin{equation}\label{etaone}
 A_1(0)=b_sD\beta,\qquad \eta_1=\mu,\qquad U_1=\Psi .
\end{equation}
To see the first equality, $T_0[Z](w)=\beta\mathbf{1}_{\{w<0\}}$ in \eqref{comcoeff}. In the commutator at $-1$ change variables from $w$ to $-1-w$. In the sum with the commutator at $0$ the integrands cancel on $(-1,0)$ by the partition identity. The remaining integral is $c_{1,s}\beta\int_{-\infty}^{-1}|w|^{-1-\nu}\dd w=b_s\beta$. The other equalities follow from \eqref{coeff} and \eqref{psi}.

We verify the second coefficient explicitly. For $\xi\notin\{-1,0\}$,
\begin{equation}\label{Wone}
 \mathcal W_1(\xi)+H_1(\xi)=J(H_0(\xi))^{-1}D L H_0(\xi).
\end{equation}
Indeed $H_0=\mathfrak S(\chi T_0[Z])$ off the endpoints. Where $\chi>0$, the matrix $J(H_0)$ equals $J(T_0[Z])$, and by \eqref{tails} and \eqref{psiends},
\[
 J(H_0)T_1[Z]=DLT_0[Z],\qquad J(H_0)T_0[\Psi]=b_sD\beta .
\]
Applying $DL$ to $H_0=\mathfrak S(\chi T_0[Z])$ gives the commutator contribution $A_1$ and the term $D\mathfrak S(\chi LT_0[Z])$. The two identities above and $\chi(\xi)+\chi(\xi^\dagger)=1$ therefore give $J(H_0)\mathcal W_1=DLH_0-A_1+b_sD\beta$. Adding $J(H_0)H_1=A_1-A_1(0)$ from \eqref{HHrec} and using \eqref{etaone} proves \eqref{Wone}. By \eqref{Ajrec} at $\xi=0$, with the change of variables $w\mapsto-1-w$ in the reflected integral,
\[
 A_2(0)=-c_{1,s}D\int_\R
 \frac{\mathcal W_1(w)+H_1(w)-T_1[Z](w)-T_0[\Psi](w)}{|w|^{1+\nu}}\dd w .
\]
The three intervals separated by $-1$ and $0$ give a convenient evaluation. By \eqref{Wone} and direct integration of $LH_0$, the numerator is
\[
 H_\nu(-1-w)+B_-+(B_- - B_+)
 \begin{cases}
 |w|^{-\nu}&\text{for }w<-1,\\
 0&\text{for }-1<w<0,\\
 (1+w)^{-\nu}-1&\text{for }w>0 .
 \end{cases}
\]
Indeed $\mathcal W_1+H_1$ equals $-B_-(|w|^{-\nu}+(1+w)^{-\nu})$ inside the interval and $B_+(w^{-\nu}-(1+w)^{-\nu})$ on the right, with the reflected value on the left. The first two terms in the numerator give $DM_-$ since $H_\nu(-1)=-B_-$. The remaining integral is $I_\nu D(B_- -B_+)$ by \eqref{Iv}. Therefore \eqref{fjrec} gives $\eta_2=A_\nu$ as specified in \eqref{K2}. At the next order the same recursion gives
\begin{equation}\label{etathree}
 \begin{aligned}
 A_3(0)&=D(LH_2)(0)+D\sum_{k=0}^2
       \big(\mathcal C_{2-k}[U_k](0)+\mathcal C_{2-k}[U_k](-1)\big),\\
 \eta_3&=\ell\big(A_3(0)+\mu U_2'+A_\nu\Psi'
                                      -2\mathfrak b(\Psi,U_2)\big).
 \end{aligned}
\end{equation}
Thus \eqref{etathree} uses only the equations for $\Psi$ and $U_2$ once the single wave and $\ell$ are known.

With $l=2q$ and $\varepsilon=l^{-\nu}$ as above, define
\begin{gather}
 U^\varepsilon(y)=\sum_{j=0}^m\varepsilon^j U_j(y),\qquad
 \mathcal V_m(q)=c-\sum_{j=1}^m\eta_j\varepsilon^j,\label{Velm}\\
 Y^{[m]}_q(x)=\mathfrak S\big(\chi(\xi)U^\varepsilon(y)\big)
             +\sum_{j=1}^m\varepsilon^j\mathcal M_qH_j(x)
             \quad\text{for }q\ge2,\ x\in\R .\label{Yall}
\end{gather}

\begin{lemma}\label{lem:highres}
The functions $Y_q^{[m]}$ are even and uniformly bounded in $X^2$ for $q\ge2$. As $q\to\infty$,
\begin{align}
 &\|Y_q^{[m]}-Z(|\cdot|-q)\|_\infty
 +\|\partial_qY_q^{[m]}-\mathfrak S G(y)\|_\infty=O(q^{-\nu}),\label{highclose}\\
 &\|\mathcal V_m(q)\partial_qY_q^{[m]}+DL Y_q^{[m]}-F(Y_q^{[m]})\|_\infty
        =O(\delta_m(q)).\label{highres}
\end{align}
For fixed $A>0$ we have
\begin{equation}\label{highlocal}
 Y_q^{[m]}(q+y)=U^\varepsilon(y)+O_A(q^{-1-\nu})
        \quad\text{for }|y|\le A .
\end{equation}
\end{lemma}
\begin{proof}
Evenness follows from \eqref{moll} and \eqref{Yall}. The derivative bounds follow from \eqref{mollnorm} and \eqref{algder}. Where both cutoffs are positive, $y,y^\dagger\le-l/3$, so both leading profiles are within $O(l^{-\nu})$ of $\beta$. Where a copy of $G$ is multiplied by $1-\chi(\xi)$, its argument satisfies $y\le-l/3$. These observations and their reflections give \eqref{highclose}. For $|y|\le A$ we have $\chi(\xi)=1$ for all large $q$. By \eqref{pins}, \eqref{mollnorm} and \eqref{alphalist},
$\varepsilon^j\mathcal M_qH_j(q+y)=O_A(l^{-j\nu-\gamma_j})=O_A(l^{-1-\nu})$. This proves \eqref{highlocal}.

We prove \eqref{highres} by collecting the coefficients of $\varepsilon^j$ in the residual. All errors in the rest of this proof are uniform on $\R$. Write
\[
 P=\mathfrak S\big(\chi(\xi)U^\varepsilon(y)\big),\qquad
 H^\varepsilon(\xi)=\sum_{j=1}^m\varepsilon^j H_j(\xi),\qquad
 B_q=Y_q^{[m]}-P .
\]
By \eqref{mollnorm}, $B_q-H^\varepsilon(\xi)$ and $\partial_q B_q$ are $O(l^{-1-\nu})$. In $\partial_q P$ we use $\partial_q(\varepsilon^j)=-2j\nu l^{-1-j\nu}=O(l^{-1-\nu})$ for $j\ge1$. The differentiated cutoff contributes $\partial_q(\chi(\xi))(U^\varepsilon(y)-U^\varepsilon(y^\dagger))$, which is $O(l^{-1-\nu})$ by \eqref{algtail} on its support. Consequently the residual in \eqref{highres} equals, up to $O(l^{-1-\nu})$,
\begin{align}
 &\mathfrak S\big(\chi(\xi)\big(DLU^\varepsilon(y)
       -\mathcal V_m(q)(U^\varepsilon)'(y)-F(U^\varepsilon(y))\big)\big)
       \notag\\
 &\quad +D\mathfrak S\big([L,\chi_l]U^\varepsilon(y)\big)+DL B_q
       \notag\\
 &\quad +\chi(\xi)\chi(\xi^\dagger)
       N\big(U^\varepsilon(y)-U^\varepsilon(y^\dagger)\big)
       -J(P)H^\varepsilon(\xi)-N(H^\varepsilon(\xi)).
       \label{five}
\end{align}
The sign of the quadratic term in the last line follows from
\[
 \theta F(v)+(1-\theta)F(w)-F(\theta v+(1-\theta)w)
   =\theta(1-\theta)N(v-w)\quad\text{for }0\le\theta\le1 .
\]

By \eqref{commall}, the coefficient of order $j$ from the commutators in \eqref{five} is the first sum in \eqref{Ajrec}. For $j<m$ we have $\gamma_j>\nu$, so \eqref{mollL} gives
\[
 L B_q=\sum_{j=2}^m \varepsilon^j L H_{j-1}(\xi)+O(\delta_m(l)).
\]
Indeed the last smoothed term costs $O(l^{-(m+1)\nu})$ if $\gamma_m>\nu$, and $O(l^{-(m+1)\nu}\log l)$ if $\gamma_m=\nu$. The other smoothing errors are $O(l^{-1-\nu})$. In the transition interval $-2/3\le\xi\le-1/3$, \eqref{algtail} gives
\[
 U^\varepsilon(y)-U^\varepsilon(y^\dagger)
     =\sum_{i=1}^{m-1}\varepsilon^iD_i^*(\xi)+O(\varepsilon^m).
\]
Here the constant term vanishes since $D_0^*=0$ on the overlap. Hence the quadratic term with the two cutoffs gives precisely the second line of \eqref{Ajrec} through order $m$.

We give the uniform estimate for $J(P)H^\varepsilon$ since each $T_i^*$ may be singular at a front. For $1\le j\le m$ put $n=m-j$. At $|y|\ge1$, \eqref{algtail} yields
\begin{equation}\label{weightedtrunc}
 \left|U^\varepsilon(y)-\sum_{i=0}^n\varepsilon^iT_i^*(\xi)\right|
 \le C_{70}\left(\varepsilon^{n+1}
       +\sum_{k=0}^n\varepsilon^k |y|^{-(n-k+1)\nu}\right).
\end{equation}
In fact, each $U_k$ for $k\le n$ is expanded through index $n-k<m$. By \eqref{pins},
$|H_j(\xi)|\le C_{71}\min\{|\xi|^{\gamma_j},1\}$. For $0\le k\le n$ put $\sigma_k=(n-k+1)\nu$. Since $\gamma_j-(n+1)\nu=1-m\nu\ge0$, we have
\[
 \varepsilon^k |y|^{-\sigma_k}\min\{1,|\xi|^{\gamma_j}\}
 =\varepsilon^{n+1}|\xi|^{-\sigma_k}\min\{1,|\xi|^{\gamma_j}\}
 \le\varepsilon^{n+1}\quad\text{for }|y|\ge1 .
\]
Thus the left side of \eqref{weightedtrunc} times $|H_j(\xi)|$ is $O(\varepsilon^{n+1})$, also when $m\nu=1$. For $0<|y|<1$ use boundedness of $U^\varepsilon$ and the bound
\[
 \varepsilon^{k+h}|T_h[U_k](\xi)|\,|H_j(\xi)|
 \le C_{72}\varepsilon^k l^{-\gamma_j}|y|^{\gamma_j-h\nu}
 \quad\text{for }k+h\le n .
\]
Since $\gamma_j-h\nu\ge\nu$ and $l^{-\gamma_j}\le\varepsilon^{n+1}$, the same estimate holds up to $y=0$ by continuity. Reflection gives the corresponding bound at $\xi=-1$. Using $J(P)-J(H_0)=2\mathfrak b(P-H_0,\cdot)$, we obtain
\begin{equation}\label{weightedfinal}
 J(P)H^\varepsilon
 =\sum_{j=1}^m\varepsilon^j\left(J(H_0)H_j+
       2\sum_{i=1}^{j-1}\mathfrak b(\mathcal W_i,H_{j-i})\right)
       +O(\varepsilon^{m+1}) .
\end{equation}
All the functions on the right are evaluated at $\xi$.

By \eqref{Ajrec}, \eqref{HHrec} and \eqref{weightedfinal}, the coefficient of $\varepsilon^j$ in the last two lines of \eqref{five} is
\[
 A_j(\xi)-J(H_0(\xi))H_j(\xi)=A_j(0)
 \quad\text{for }1\le j\le m .
\]
In the first line the coefficient of order zero vanishes by \eqref{wave}. At order $j\ge1$ the expression inside the cutoff is
\[
 -\Lop U_j-\eta_j G+
 \sum_{i=1}^{j-1}\big(\eta_i U'_{j-i}-\mathfrak b(U_i,U_{j-i})\big)
 =-A_j(0)
\]
by \eqref{fjrec} and \eqref{ujrec}. At each $1\le j\le m$, the two copies of the local equation contribute $-[\chi(\xi)+\chi(\xi^\dagger)]A_j(0)=-A_j(0)$. This cancels the contribution $A_j(0)$ from the other terms of \eqref{five}. Since $(m+1)\nu\le1+\nu$, the errors $O(l^{-1-\nu})$ and $O(\varepsilon^{m+1})$ are both $O(\delta_m(l))$. This proves \eqref{highres}.
\end{proof}

\section{Asymmetric initial values and the position of the fronts}\label{sec:global}
We pass from local invasion to comparison with the even solution of Lemma~\ref{lem:even}. We also complete the proof of Proposition~\ref{prop:wave}.

\subsection{Comparison by time translation}
For $q>2$ set $P_q(x)=p_0(|x|-q)$. This is smooth since $p_0$ is constant near $-q$. Uniformly in $q>2$, $LP_q(x)$ tends to zero as $\big||x|-q\big|\to\infty$. Indeed $P_q$ is constant for increments of size below $\big||x|-q\big|-1$ when this number is positive. The remainder of the integral is bounded by a constant times $(\big||x|-q\big|-1)^{-\nu}$. The same estimate applies to $p_0(x-q)$ with distance $|x-q|$.

Let $\overline z$ be a strict supersolution, possibly taking values outside $[0,\beta]$, and put $g=\overline z-z$. At a first contact $(t,x)$ in component $i$ we have $g_i(t,x)=0$, $g(t,\cdot)\ge0$, $\partial_tg_i(t,x)\le0$ and $Lg_i(t,x)\le0$. Since $\overline z_i(t,x)=z_i(t,x)\in[0,1]$, the coefficient of the other component in $F_i$ is nonnegative by \eqref{F}. Thus $F_i(\overline z)-F_i(z)\ge0$ at contact, in contradiction with the strict supersolution inequality. For a strict subsolution $\underline z$, apply the same argument to $z-\underline z$. In the applications the initial inequalities are strict and the differences have a positive margin at infinity on every bounded time interval. Hence any first contact occurs at a finite point. For a solution starting in $X_0$ the uniform vanishing at infinity on such intervals follows from continuity in $X_0$.

\begin{lemma}\label{lem:trap}
Suppose $c>0$ and let $S,\rho$ be as in Lemma~\ref{lem:even}. There exist $L_0>0$, $\lambda>0$, $q_0>0$ and $\widehat A_1>0$ with the following property. For $0<q_b\le q_0$, $\sigma\in\{1,-1\}$ and $a_0\ge \widehat A_1$ put
\[
 q(t)=q_b e^{-\lambda t},\qquad
 a_\sigma(t)=a_0+t+\sigma L_0\int_0^t q(h)\dd h
 \quad\text{for }t\ge0 .
\]
Then
\begin{equation}\label{bar}
 S(a_\sigma(t),x)+\sigma q(t)P_{\rho(a_\sigma(t))}(x)
\end{equation}
is a strict supersolution for $\sigma=1$ and a strict subsolution for $\sigma=-1$. For each fixed $q_b\in(0,q_0]$ and any solution satisfying \eqref{data} and \eqref{inv}, there is a time $t_0$ such that $z(t_0+t,\cdot)$ lies between the two functions in \eqref{bar} for $t\ge0$, with possibly different initial ages $a_0$.
\end{lemma}
\begin{proof}
By \eqref{Seven}, \eqref{St} and \eqref{yder}, as $a_0\to\infty$,
\begin{equation}\label{near}
 \begin{aligned}
 S(a_0,x)&=Z(|x|-\rho(a_0))+o(1),\\
 S_t(a_0,x)&=cG(|x|-\rho(a_0))+o(1)
 \end{aligned}
 \quad\text{uniformly for }x\in\R .
\end{equation}
Fix $0<\lambda<\lambda_0$. Write $\alpha=a_\sigma(t)$ and $P_*=P_{\rho(\alpha)}$. The residual of \eqref{bar}, divided by $\sigma q(t)$, is
\begin{equation}\label{barres}
 L_0 S_t(\alpha,\cdot)-\lambda P_*+\partial_tP_*+DLP_*
 -J(S(\alpha,\cdot))P_*+O(q(t)).
\end{equation}
Write $B_*=-\lambda P_*+\partial_tP_*+DLP_*-J(S(\alpha,\cdot))P_*$. By \eqref{ends}, \eqref{near} and the bound for $LP_q$, choose $\widehat A_2>1$ so that $B_*\ge2\lambda_0P_*$ for $\big||x|-\rho(\alpha)\big|\ge\widehat A_2$ and all large $\alpha$. In this region $\partial_tP_*=0$. On $\big||x|-\rho(\alpha)\big|\le\widehat A_2$, \eqref{rho} gives $|B_*|\le C_{85}$ independently of $L_0$ provided $L_0q_0\le1/2$. On the same strip \eqref{near} gives $S_t\ge\frac12 c\min_{i,|y|\le\widehat A_2}G_i(y)\,\beta$ for large $\alpha$. Choose $L_0$ so that $L_0S_t\ge(C_{85}+1)\beta$ there. Since $S_t\ge-o(1)\beta$ globally, we can then increase $\widehat A_1$ to absorb the possible negative part of $L_0S_t$ on the two ends. Finally choose $q_0$ small so that $L_0q_0\le1/2$ and the remainder in \eqref{barres} is absorbed. This proves the strict inequalities.

Fix $0<q_b\le q_0$. For $\sigma=-1$ and $a_0=\widehat A_1$ the initial value $S(a_0,\cdot)-q_bP_{\rho(a_0)}$ in \eqref{bar} is negative outside a compact interval and uniformly below $\beta$ on that interval. By \eqref{inv} we may choose $t_0$ so that $z(t_0,\cdot)\gg S(a_0,\cdot)-q_bP_{\rho(a_0)}$ on $\R$. With $t_0$ fixed, use $z(t_0,\cdot)\in X_0$ and $S(a_0,\cdot)\to\beta$ locally to place the upper comparison strictly above $z(t_0,\cdot)$ by taking a sufficiently large initial age. The comparison just proved applies for all later times.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:wave}]
Existence and uniqueness follow from Lemmas~\ref{lem:exist} and \ref{lem:unique}. Suppose $c\le0$. For a small $q_b>0$ put $q(t)=q_b e^{-\lambda t}$ with $0<\lambda<\lambda_0$ and
\[
 h(t)=h_0+ct+L_1\int_0^t q(\sigma)\dd\sigma,\qquad
 U(t,x)=Z(x-h(t))+q(t)p_0(x-h(t)).
\]
At $y=x-h(t)$ the residual divided by $q(t)$ is
\[
 L_1G(y)-\lambda p_0(y)-\Lop p_0(y)-L_1q(t)p_0'(y)+O(q(t)).
\]
By \eqref{weight} the sum of the first three terms is at least $(L_1-C_{11})G+(2\lambda_0-\lambda)p_0$. Fix $L_1>C_{11}$. Since $p_0$ is bounded below componentwise and $q(t)\le q_b$, the residual is strictly positive for small $q_b$. For large $h_0$, \eqref{data} gives $z_0\ll U(0,\cdot)$, since $p_0$ is bounded below and $Z(x-h_0)\to\beta$ locally. Thus $z\le U$. Since $h(t)\le h_0+L_1q_b/\lambda$, the upper limit at $x=0$ is strictly below $\beta$, contradicting \eqref{inv}.

For $c>0$ take the strict subsolution in \eqref{bar} with $a_0=\widehat A_1$. Its initial value is strictly below $\beta$ and negative outside a compact interval. A continuous cutoff of $\beta$ equal to $\beta$ on that interval and zero outside a larger one dominates the subsolution at time zero. Since $a_-(t)\ge a_0+t/2$ and $q(t)\to0$, the subsolution tends to $\beta$ locally uniformly by \eqref{near}. Comparison therefore gives \eqref{inv} for these compactly supported data.

If $d=r=1$ and $a=b$, interchange of the two species followed by reflection gives a wave of speed $-c$. Hence $c=0$, and by Lemma~\ref{lem:unique} we have $c>0$ for $b>a$. Consider now the homogeneous solution with $(u,v)(0)=(1,1)$. Then
\[
 (\log(v/u))'=(a-1)v-(b-1)u .
\]
At $v/u=1$ the derivative of $\log(v/u)$ is $-(b-a)u<0$. Since $v(0)/u(0)=1$, we have $v/u\le1$ and $(\log(v/u))'\le-(b-a)u$. Also $u'\ge u(1-(1+a)u)$, so $u\ge1/(1+a)$. Thus $v/u\le e^{-(b-a)t/(1+a)}$. As $u\le1$, this gives $v\to0$, and logistic comparison gives $u\to1$ as $t\to\infty$. Choose a finite time when the homogeneous $z$ strictly dominates the initial lower comparison with a uniform margin. By local continuity of the semiflow, data $v_0\equiv1$ with $u_0$ equal to one on a sufficiently large interval and cut off continuously to zero outside a larger interval give the same strict order on the compact interval where it is needed. Outside this interval the subsolution starts below zero. Comparing from the chosen time with the same subsolution gives \eqref{inv}.
\end{proof}

\subsection{Limits near the two fronts}
An entire solution in the moving frame is a function $W$ on $\R^2$ with values in $[0,\beta]$ satisfying the mild equation on every finite time interval with drift $c\partial_y$. In particular
\[
 W_t=-DLW+cW_y+F(W)\quad\text{for }t,y\in\R .
\]
\begin{lemma}\label{lem:rigid}
Let $h_1\le h_2$ be real numbers. If an entire solution satisfies
\begin{equation}\label{sandwich}
 Z(y-h_1)\le W(t,y)\le Z(y-h_2)\quad\text{for }t,y\in\R ,
\end{equation}
then $W(t,y)=Z(y-h)$ for some $h\in[h_1,h_2]$.
\end{lemma}
\begin{proof}
Fix $\tau\in\R$ and let $q_*$ be the least $q\ge0$ for which
\[
 W(t+\tau,y+q)\le W(t,y)\quad\text{for all }t,y\in\R .
\]
The admissible set is closed and contains $h_2-h_1$ by \eqref{sandwich}. Suppose $q_*>0$ and take $0\le q_j<q_*$ tending to $q_*$. Put $D_j(t,y)=W(t+\tau,y+q_j)-W(t,y)$. Then
\[
 \partial_tD_j+DL D_j=c\partial_yD_j+A_jD_j,\quad
 A_j(t,y)=\int_0^1J(W(t,y)+rD_j(t,y))\dd r
 \quad\text{for }(t,y)\in\R^2 .
\]
In the notation of \eqref{lin}, $A_j$ replaces $J(Z)$ and is cooperative. Since $0\le q_j<q_*$, \eqref{sandwich} gives $A_j(t,y)\to J_\pm$ as $y\to\pm\infty$ uniformly in $t,j$. By \eqref{ends} and $Lp_0(y)\to0$, there is $\widehat A_3$ independent of $t,j$ such that $(-DL+c\partial_y+A_j)p_0\ll0$ for $|y|\ge\widehat A_3$.

The supremum of the components of $D_j/p_0$ over all space and time is positive. For fixed $j$ take a sequence approaching this supremum. The spatial coordinates remain bounded by the uniform end limits in \eqref{sandwich}. Translating in time and taking a locally smooth limit by Lemma~\ref{lem:flow}, we obtain a solution for which the supremum is attained at time zero. At this maximum the time derivative vanishes. With $A$ the limiting averaged Jacobian, apply the argument of Lemma~\ref{lem:unique} to $-\partial_t-DL+c\partial_y+A$ and the difference minus its maximal ratio times $p_0$. The strict exterior inequality gives $|y|\le \widehat A_3$. Thus in the original solution we can choose $t_j,y_j$ and a component with $|y_j|\le \widehat A_3+1$ and $D_{j,i}(t_j,y_j)>0$.

Take a limit $W_\infty$ of $W(t_j+\cdot,\cdot)$, passing also to a fixed component and a limit of $y_j$. At shift $q_*$ the ordering holds everywhere and there is contact at time zero. On each compact set the two profiles have values in the interior by \eqref{sandwich}. The positive heat kernel and the strictly positive off-diagonal entries imply that any nonzero ordered difference at an earlier time would be strictly positive at contact, by the integral argument of Lemma~\ref{lem:gap}. Hence the two solutions coincide in the past, and by uniqueness in the future. Iterating this identity gives
\[
 Z(y-h_1)\le W_\infty(t,y)=W_\infty(t+j\tau,y+jq_*)
 \le Z(y+jq_*-h_2)\quad\text{for integers }j\ge1 ,
\]
contrary to $q_*>0$. We conclude that $q_*=0$. We have $W(t+\tau,y)\le W(t,y)$ for all $t,y$. Applying the inequality with $-\tau$ at $t+\tau$ gives equality. Since $\tau$ is arbitrary, $W$ is stationary. Now take the least $h\in[h_1,h_2]$ with $W\le Z(\cdot-h)$. At $h=h_1$ equality follows from \eqref{sandwich}. Otherwise the same maximum argument for nearby smaller shifts gives contact in a compact interval and then equality everywhere.
\end{proof}

\begin{lemma}\label{lem:nearby}
For $z$ satisfying \eqref{data} and \eqref{inv} there are $\tau,h\in\R$ and times $t_j\to\infty$ such that
\begin{equation}\label{subseq}
 \norm{z(t_j,\cdot)-S(t_j+\tau,\cdot-h)}\to0 .
\end{equation}
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:wave} we have $c>0$. Lemma~\ref{lem:trap}, \eqref{near} and $\rho'(t)\to c$ give constants $\underline h<\overline h$ and a scalar function $\varepsilon(t)\downarrow0$ such that
\begin{equation}\label{enclose}
 Z(|x|-\rho(t)-\underline h)-\varepsilon(t)\beta\le z(t,x)
 \le Z(|x|-\rho(t)-\overline h)+\varepsilon(t)\beta
\end{equation}
for large $t$ and all $x$. Indeed, for each initial age $a_0$ in \eqref{bar}, $|a_\sigma(t-t_0)-t|\le |a_0-t_0|+L_0q_b/\lambda$ for $t\ge t_0$. Since $\rho'(t)\to c$, the differences $\rho(a_\sigma(t-t_0))-\rho(t)$ are bounded for large $t$.

For any sequence $t_j\to\infty$ take a common subsequence along which
\[
 z\big(t_j+q,\sigma(\rho(t_j)+cq+y)\big)\to W^\sigma(q,y)
 \quad\text{locally uniformly for }(q,y)\in\R^2,\quad \sigma\in\{1,-1\}.
\]
By Lemma~\ref{lem:flow} and reflection invariance, both limits are entire solutions in the moving frame. Since $\rho(t_j+q)-\rho(t_j)-cq\to0$ locally uniformly in $q$, \eqref{enclose} gives \eqref{sandwich}. Lemma~\ref{lem:rigid} yields $W^\sigma(q,y)=Z(y-h_\sigma)$ with $h_\sigma\in[\underline h,\overline h]$. Writing $h_\pm=h_{\pm1}$, we solve $c\tau+\sigma h=h_\sigma$ for the two shifts to obtain
\[
 \tau=(h_++h_-)/(2c),\qquad h=(h_+-h_-)/2 .
\]
By \eqref{near}, $\rho(t_j+\tau)-\rho(t_j)\to c\tau$ gives \eqref{subseq} on every pair of strips $\big||x|-\rho(t_j)\big|\le A$ with $A$ fixed. For each $\epsilon>0$, take $A$ large and then $j$ large. By \eqref{enclose} and \eqref{near}, both $z(t_j,\cdot)$ and $S(t_j+\tau,\cdot-h)$ are within $\epsilon$ of $\beta$ for $|x|\le\rho(t_j)-A$ and within $\epsilon$ of zero for $|x|\ge\rho(t_j)+A$. This proves \eqref{subseq}.
\end{proof}

\subsection{Choice of the time and space translations}
For $\alpha>0$ and $h\in\R$, put $S_{\alpha,h}(x)=S(\alpha,x-h)$. To compare a function $U$ with $S_{\alpha,h}$, use the two quantities
\begin{equation}\label{measure}
 \mathcal F_U^\sigma(\alpha,h)=
 \Pi^\sigma_{\rho(\alpha),h}(U-S_{\alpha,h})
 \quad\text{for }\sigma\in\{1,-1\}
\end{equation}
when $\alpha$ is sufficiently large. Write $\mathcal F_U=(\mathcal F_U^+,\mathcal F_U^-)^{\mathsf T}$.

\begin{lemma}\label{lem:project2}
Fix a bound on $\|U\|_2$. There exist constants $\widehat A_4,\delta_0,C_{31}>0$ such that if $\alpha\ge \widehat A_4$ and $\delta=\|U-S_{\alpha,h}\|_\infty\le\delta_0$, there are $\alpha',h'$ with both quantities in \eqref{measure} zero at $(\alpha',h')$ and
\begin{equation}\label{adj}
 |\alpha'-\alpha|+|h'-h|+\|U-S_{\alpha',h'}\|_\infty\le C_{31}\delta .
\end{equation}
\end{lemma}
\begin{proof}
Write $e=U-S_{\alpha,h}$ and $x_\sigma(y)=h+\sigma(\rho(\alpha)+y)$. The two partial derivatives of \eqref{measure}, in the order $\alpha,h$, are obtained by applying $\ell$ to
\[
 \sigma\rho'(\alpha)e'(x_\sigma(y))-S_t(\alpha,x_\sigma(y)-h),
 \qquad e'(x_\sigma(y))+S_x(\alpha,x_\sigma(y)-h).
\]
By interpolation $\|e'\|_\infty\le C_{32}\sqrt{\delta}$. For $y$ in a fixed compact interval, \eqref{Seven}, \eqref{St}, \eqref{yder} and \eqref{localY} give
\[
 (S_t,S_x)(\alpha,\sigma(\rho(\alpha)+y))
 \to (cG(y),-\sigma G(y))\quad\text{as }\alpha\to\infty
\]
uniformly in $y$ on that interval. Both derivatives are bounded on the whole line. Hence by \eqref{tight} and $\ell(G)=1$, the Jacobian of $\mathcal F_U$ in row order $+,-$ tends to
\[
 A_*=\begin{pmatrix}-c&-1\\-c&1\end{pmatrix}
 \quad\text{as }\alpha\to\infty,\ \delta\to0 .
\]
Since $\det A_*=-2c\ne0$, we may use $A_*^{-1}$ to solve $\mathcal F_U=0$. For $|\alpha'-\alpha|+|h'-h|\le r_0$, the bounds on $S_t,S_x$ give $\|U-S_{\alpha',h'}\|_\infty\le\delta+C_{33}r_0$. Choose $r_0$ small, then $\widehat A_4$ large and $\delta_0$ small so that the map $p\mapsto p-A_*^{-1}\mathcal F_U(p)$ has derivative norm at most $1/2$ on this neighbourhood. Its displacement at the initial pair is at most $C_{34}\delta$. The closed ball of radius $2C_{34}\delta$ is therefore invariant for small $\delta_0$. The contraction theorem and the same derivative bounds for $S$ give \eqref{adj}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sync}]
Use Lemma~\ref{lem:project2} with the common derivative bound for $z(t,\cdot)$ at $t\ge1$. Take $\epsilon$ with $C_{31}\epsilon<1/4$ and choose $T$ as in Lemma~\ref{lem:block}. The matrix $J(S(\alpha+q,\cdot))$, $0\le q\le T$, satisfies \eqref{limitA} as $\alpha\to\infty$ with initial radius $\rho(\alpha)$, by \eqref{near} and \eqref{rho}. After a spatial translation by $h$, the same estimate holds with $\Pi^\sigma_{\rho(\alpha),h}$ in \eqref{projs}.

By Lemmas~\ref{lem:nearby} and \ref{lem:project2} we can start at an arbitrarily large time $s_0$ with a large age $\alpha_0$ and centre $b_0$ such that $\mathcal F^\sigma_{z(s_0,\cdot)}(\alpha_0,b_0)=0$ for both signs and $\|z(s_0,\cdot)-S_{\alpha_0,b_0}\|_\infty$ is arbitrarily small. At $s_j=s_0+jT$ let
\[
 \delta_j=\|z(s_j,\cdot)-S_{\alpha_j,b_j}\|_\infty .
\]
On $[s_j,s_j+T]$ compare $z$ with $S_{\alpha_j+q,b_j}$, $q=t-s_j$. The difference satisfies \eqref{wblock} with coefficient $J(S_{\alpha_j+q,b_j})$ and with zero residual, since both functions solve the same equation. By Gronwall's inequality, $\|z(s_j+q,\cdot)-S_{\alpha_j+q,b_j}\|_\infty\le C_{35}(T)\delta_j$ for $0\le q\le T$. At $q=0$ both functionals in \eqref{projs} annihilate the difference. Hence \eqref{blocksource} with centre $b_j$ and source $N(z-S_{\alpha_j+q,b_j})$ improves the bound at $q=T$ to $\epsilon\delta_j+C_{36}(T)\delta_j^2$. Using \eqref{adj} to choose the next pair yields
\begin{equation}\label{geometric}
 \delta_{j+1}+|\alpha_{j+1}-\alpha_j-T|+|b_{j+1}-b_j|
 \le \tfrac12\delta_j\quad\text{for }j\ge0 ,
\end{equation}
provided the initial error is small enough. The ages increase by at least $T/2$ and the smallness is preserved, so the estimates apply inductively.

The sums in \eqref{geometric} show that $\alpha_j-s_j\to\tau_*$ and $b_j\to x_*$ with errors $O(2^{-j})$. For $s_j\le t\le s_{j+1}$, the bound $C_{35}(T)\delta_j$ and the uniform bounds on $S_t,S_x$ give $\|z(t,\cdot)-S(t+\tau_*,\cdot-x_*)\|_\infty=O(2^{-j})$. Since $s_j=s_0+jT$, this is $O(e^{-\gamma t})$ with $\gamma=(\log 2)/T$. The difference of the two exact solutions solves a linear equation with coefficient $J$ averaged along the segment joining their values. Lemma~\ref{lem:flow} bounds this matrix uniformly in $X^2$ on $[t-1,t]$ for all large $t$. Applying \eqref{smoothing} gives the $X^2$ estimate. Subtracting the two equations and using $\|Lf\|_\infty\le C_7\|f\|_2$ and the Lipschitz bound for $F$ on $[0,\beta]$ gives the estimate for the time derivatives in \eqref{sync}. If another pair of translations had the same property, evaluation at $x=\pm(\rho(t)+y)$ and passage to the limit would give the same two translates $Z(y-c\tau_*\mp x_*)$. Strict decrease and $c>0$ determine both parameters uniquely.

For the radius assertion, \eqref{near} and \eqref{localY} give exactly one positive and one negative half-height point of $S_1$ at late times. Indeed all such points lie within bounded distance of the two fronts and the slopes there are bounded away from zero by \eqref{Seven}. The same holds for $z_1$ by \eqref{sync}. The mean value theorem at the two points where $z_1=1/2$ gives the first estimate in \eqref{age} and the bound $m_{1,1/2}(t)-x_*=O(e^{-\gamma t})$. By \eqref{localY}, \eqref{Seven} and $\Psi_1(0)=0$,
\begin{equation}\label{pin}
 R_S(t)=\rho(t)+O(\E(t))\quad\text{as }t\to\infty .
\end{equation}
Since $\rho'\to c$, this proves the second assertion of \eqref{age}.
\end{proof}

\subsection{Velocity and the limiting profile}
\begin{proof}[Proof of Theorem~\ref{th:motion} and of \eqref{shape}-\eqref{finelevels}]
For $t$ large put $\alpha=t+\tau_*$ and $q=\rho(\alpha)$. Equations \eqref{Seven}, \eqref{St} and \eqref{sync} give, uniformly in $x$,
\begin{align}
 z(t,x_*+x)&=Y_q(x)+O(\E(t)),\label{actual}\\
 z_t(t,x_*+x)&=V(q)\partial_qY_q(x)+O(\E(t)),\label{actualt}
\end{align}
where the first estimate holds in $X^2$. In particular $q\sim ct$ and $R(t)=q+O(\E(t))$ by \eqref{age} and \eqref{pin}. By evenness of $Y_q$, \eqref{localY} now gives \eqref{shape}. Replacing $q$ by $R(t)$ in the argument costs $O(\E(t))$ also for the derivatives because the profiles have uniformly bounded third derivatives.

Choose $A$ large so that both $Z_i(-A)$ exceed $\max I$ and both $Z_i(A)$ are below $\min I$. By \eqref{near} and \eqref{sync}, the two regions $|x-x_*|\le q-A$ and $|x-x_*|\ge q+A$ eventually lie strictly above and strictly below all the indicated levels, respectively. On each intervening interval the outward derivatives are strictly negative and bounded away from zero in magnitude by \eqref{actual}, \eqref{localY} and $\min_{i=1,2}\min_{|y|\le A}G_i(y)>0$. The level points are therefore simple and smooth in time. Comparing with the even solution in \eqref{sync} gives \eqref{middle} by the mean value theorem, uniformly for $\theta\in I$. Expanding \eqref{shape} about $\xi_{i,\theta}$ first gives \eqref{roughlevels}. A second application of Taylor's formula, using $Z_i'=-G_i$ and $t^{-2\nu}=O(\E(t))$, gives \eqref{finelevels}.

At either point, write $x=X^\sigma_{i,\theta}(t)$ with $\sigma=1$ for the right point and $\sigma=-1$ for the left. By \eqref{total}, \eqref{actual} and \eqref{actualt},
\[
 z_{i,t}(t,x)+\sigma V(q) z_{i,x}(t,x)=O_I(\E(t)).
\]
At $x=X^\sigma_{i,\theta}(t)$ the identity $z_i(t,x)=\theta$ gives $(X^\sigma_{i,\theta})'=-z_{i,t}/z_{i,x}$. The slope bound and $V(q)-V(R(t))=O(\E(t))$ therefore imply \eqref{velocity}. Taking half the difference of the two derivatives at $i=1$, $\theta=1/2$ yields $R'(t)=V(R(t))+O(\E(t))$.

Since $R(t)\sim ct$, the formula for $V$ in \eqref{coeff} gives $R'(t)-c=O(t^{-\nu})$. Integration yields $R(t)-ct=O(t^{1-\nu})$ for $\nu<1$, $O(\log t)$ for $\nu=1$, and $O(1)$ for $\nu>1$. The mean value theorem bounds $|(2R(t))^{-\nu}-(2ct)^{-\nu}|$ by $C_{37}t^{-1-\nu}|R(t)-ct|$, which in each case is $O(\E(t))$. Hence
\begin{equation}\label{speedtime}
 R'(t)-c=-Kt^{-\nu}+O(\E(t))\quad\text{as }t\to\infty .
\end{equation}
For $\nu\le1/2$ integration from a fixed time gives the first two lines of \eqref{radius}. For $\nu>1/2$ the error in \eqref{speedtime} is integrable. Subtract the primitive of $-Kt^{-\nu}$ and integrate the remaining derivative from $t$ to infinity. The resulting tails are of order $t^{1-2\nu}$ for $1/2<\nu<1$, $t^{-1}\log t$ for $\nu=1$ and $t^{-\nu}$ for $\nu>1$. In the last case the primitive is $Kt^{1-\nu}/(\nu-1)$. This proves \eqref{radius}.
\end{proof}

\begin{proof}[Proof of \eqref{optimal} in Theorem~\ref{th:shape}]
The distance in \eqref{fit} is translation invariant and $1$-Lipschitz in the supremum norm. By \eqref{actual}, $|\mathcal D(z(t,\cdot))-\mathcal D(Y_q)|=O(\E(t))$. Since $t^\nu\E(t)\to0$ and $q\sim ct$, it suffices to find the limit of $l^\nu\mathcal D(Y_q)$ as $q\to\infty$, where $l=2q$. For $x\ge0$ put $y=x-q\ge-q$. The other argument is $-l-y\le-q$. By \eqref{tails} and $Q(-\infty)=0$,
\begin{equation}\label{halfexp}
 l^\nu(Y_q(x)-Z(y))
 =(1+y/l)^{-\nu}\big(\chi(y/l)Q(y)-B_-\big)+o(1)
\end{equation}
uniformly on this half-line as $q\to\infty$. Indeed $l^\nu a_l(-l-y)$ is bounded and $l^\nu\E(q)\to0$.

Fix $k\in\R$ and take $h=0$ and radius $q+kl^{-\nu}$ in \eqref{fit}. After multiplication by $l^\nu$, changing the radius adds $kG(y)+o(1)$ to the approximating profile uniformly by Taylor's theorem. For bounded $y$, the resulting difference converges locally uniformly to $\Psi(y)-kG(y)$. Along $y\to-\infty$ with $y\ge-q$, the upper limit of its norm is at most $2^\nu|B_-|$ by \eqref{halfexp}. Along $y\to+\infty$, $\chi=1$ and the corresponding bound is $|B_+|$ by \eqref{psiends}, which is at most $\|\Psi-kG\|_\infty$. These alternatives exhaust any sequence of points approaching the supremum, by reflection and extraction. Minimisation in $k$ proves the upper bound. The minimum exists because the norm is continuous and tends to infinity as $|k|\to\infty$.

For the lower bound, take a sequence $q\to\infty$ attaining the lower limit and choose centres $h$ and radii $a_0$ within $o(l^{-\nu})$ of the infimum in error. By the upper bound, evaluation at $x=\pm q$ gives $Z_1(|\pm q-h|-a_0)=1/2+O(l^{-\nu})$. Since $Z_1$ decreases strictly, both arguments tend to zero. The mean value theorem and $G_1(0)>0$ then give
\[
 \big||q-h|-a_0\big|+\big||-q-h|-a_0\big|=O(l^{-\nu}).
\]
Since $\big||q-h|-|-q-h|\big|=2\min\{q,|h|\}$, we have $|h|+|a_0-q|=O(l^{-\nu})$. Take a subsequence such that $l^\nu(a_0-q+h)\to k$. For every fixed $y$, evaluation at $x=q+y$ gives a lower bound $|\Psi(y)-kG(y)|$ for the scaled limiting error. At $x=0$, the change in the argument of $Z(-q)$ is $O(l^{-\nu})$, whose effect is $o(l^{-\nu})$ by \eqref{dertail}. Formula \eqref{halfexp} there gives the additional lower bound $2^\nu|B_-|$. Taking the supremum over $y$ completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:second}]
By \eqref{pin} and \eqref{radius} applied to $S$,
\[
 \rho(t)=ct-\frac{K}{1-\nu}t^{1-\nu}
             +O(t^{1-2\nu}\Lambda(t))\quad\text{as }t\to\infty .
\]
Inserting this estimate into \eqref{secondv}, we use
\[
 (2\rho(t))^{-\nu}=(2ct)^{-\nu}
 \left(1+\frac{\nu K}{c(1-\nu)}t^{-\nu}
              +O(t^{-2\nu}\Lambda(t))\right).
\]
The term with exponent $-2\nu$ in \eqref{secondv} changes by $O(t^{-3\nu})$ if $\rho(t)$ is replaced by $ct$. It follows from \eqref{K2} that
\[
 \rho'(t)=c-Kt^{-\nu}-K_2t^{-2\nu}
                    +O(t^{-3\nu}\Lambda(t))\quad\text{as }t\to\infty .
\]
Since $P_\nu'(t)=Kt^{-\nu}+K_2t^{-2\nu}$, we have $(\rho(t)-ct+P_\nu(t))'=O(t^{-3\nu}\Lambda(t))$. For $3\nu\le1$ we have $\Lambda(t)=1$. Integration from a fixed time gives $O(t^{1-3\nu})$ if $3\nu<1$ and $O(\log t)$ if $3\nu=1$, as in \eqref{secondorder}. For $3\nu>1$, integration from $t$ to infinity gives a constant $h_0$ with error $O(t^{1-3\nu}\Lambda(t))$.

Finally \eqref{age} and \eqref{pin} give $R(t)=\rho(t+\tau_*)+O(t^{-2\nu})$. The difference $P_\nu(t+\tau_*)-P_\nu(t)$ is $O(t^{-\nu})$, which is $O(t^{1-3\nu})$ since $2\nu\le1$. This proves \eqref{secondorder}, with $h_*=h_0+c\tau_*$ when $3\nu>1$.
\end{proof}

\subsection{A strict bound on the centre}
\begin{proof}[Proof of Corollary~\ref{cor:centre}]
Translate the origin to $\lambda$ and suppose the larger initial values are on the right. Put
\[
 W(t,x)=z(t,x)-z(t,-x),\qquad
 A(t,x)=\int_0^1 J\big(z(t,-x)+qW(t,x)\big)\dd q .
\]
Then $W$ is odd, $A$ is even and cooperative, and $W_t+DLW=AW$. For $x,y>0$ the kernel acting on odd functions in either component is
\[
 p_{D_i t}(x-y)-p_{D_i t}(x+y)>0\quad\text{for }t>0,\qquad
 D_1=d,\quad D_2=1 .
\]
This follows from strict decrease of the kernel. Since $u_0$ and $v_0$ are both nonzero functions by \eqref{inv} and \eqref{data}, scalar comparison with the heat equations with bounded absorption gives $u,v>0$ at positive times. Thus both off-diagonal entries of $A$ are strictly positive. The integral formula on $x>0$, with a sufficiently large constant added to the diagonal, now gives $W(t,x)\gg0$ for $t,x>0$.

For fixed $y$, let $t\to\infty$ in $W(t,R(t)+y)\ge0$. By \eqref{shape}, $Z(y-x_*)\ge Z(y+x_*)$. Strict decrease of $Z_1$ gives $x_*\ge0$. If $x_*=0$, evenness of $S$ and \eqref{sync} imply $\|W(t,\cdot)\|_\infty=O(e^{-\gamma t})$. We derive a contradiction using an arbitrarily small exponential decay rate near the right front.

Choose $0<\epsilon<\min\{\gamma,\lambda_0\}$. For small $\delta>0$ set $\phi=(G-\delta p_0)_+$, the componentwise positive part. It has compact support since $G(\pm\infty)=0$. At points where $\phi_i>0$ we evaluate $(\Lop\phi)_i$ by the pointwise integral \eqref{op} for this locally smooth component. On this set we have
\begin{equation}\label{active}
 ((\Lop+\epsilon)\phi)_i
 \ge \epsilon G_i-\delta((\Lop+\epsilon)p_0)_i
 \ge \eta
\end{equation}
for some $\eta>0$. At $y$ with $\phi_i(y)>0$, $\phi_i(y)=G_i(y)-\delta p_{0,i}(y)$ and $\phi\ge G-\delta p_0$ on $\R$. Thus $L\phi_i(y)\le L(G_i-\delta p_{0,i})(y)$ by \eqref{op}, while the off-diagonal entry of $J(Z(y))$ is nonnegative. This gives the first inequality. For the second, use \eqref{weight} outside $[-A_0,A_0]$ and choose $\delta$ small using $\min_{|y|\le A_0,i}G_i(y)>0$ inside. We also require $\phi_1(0)>0$.

For $x>0$ set $\Phi(t,x)=\phi(x-R(t))$ and extend it oddly across zero, for $t$ so large that the support of the right copy lies in $x>0$. At points where $\Phi_i(t,x)>0$ on the right, the reflected copy adds at most $C_{38} R(t)^{-1-\nu}$ to $L\Phi_i$, since its support has fixed length and lies at distance at least $R(t)$ for large $t$. By \eqref{shape}, under $x_*=0$ we have $A(t,R(t)+y)\to J(Z(y))$ uniformly on the fixed support of $\phi$. Also $R'(t)\to c$. Thus \eqref{active} implies
\[
 \big((\partial_t+DL-A)(e^{-\epsilon t}\Phi)\big)_i<0
 \quad\text{for }t\ge T_2,\ x>0,\ \Phi_i(t,x)>0
\]
for some $T_2$.

Strict positivity of $W(T_2,\cdot)$ on the compact support on the right allows a small positive multiple of $e^{-\epsilon T_2}\Phi(T_2,\cdot)$ to be placed strictly below it there. The order persists. Indeed on each bounded time interval a first contact can occur only where the contacting entry of $\Phi$ is positive, by compactness of the moving support and positivity of $W$. For an odd difference $g$ nonnegative on the right and zero at a contact $x>0$, we have
\[
 Lg(x)=-c_{1,s}\int_0^\infty
 \big(|x-y|^{-1-\nu}-(x+y)^{-1-\nu}\big)g(y)\dd y\le0 .
\]
The integral converges by smoothness at the minimum. The strict differential inequality and cooperativity exclude this contact. Consequently $W_1(t,R(t))$ is bounded below by a positive multiple of $e^{-\epsilon t}$, contradicting $\epsilon<\gamma$. We have proved $x_*>0$ in the translated coordinates. Reflection gives the reverse assertion. For the final claim apply the two inequalities at the left and right endpoints of $\supp u_0$.
\end{proof}

\subsection{The sign of the second coefficient near equal competition}
\begin{proof}[Proof of Corollary~\ref{cor:sign}]
Write $\delta=b-a>0$. By Proposition~\ref{prop:wave} and symmetry, $c^{(b)}>0$ and $c^{(a)}=0$. We first prove
\begin{equation}\label{linearspeed}
 c^{(b)}\le C_{53}\delta\quad\text{for small }\delta>0 .
\end{equation}
Use $p_0$ and \eqref{weight} for $b=a$. For constants $M_1,L_2>0$ let $y=x-h-L_2\delta t$ and take
\[
 U(t,x)=Z^{(a)}(y)+M_1\delta p_0(y).
\]
Since $F^{(b)}=F^{(a)}+\delta\mathcal B$, the residual for $F^{(b)}$ divided by $\delta$ equals
\[
 L_2 G^{(a)}-M_1\Lop^{(a)}p_0-\mathcal B(Z^{(a)})+O_{M_1,L_2}(\delta)
 \quad\text{uniformly in }y .
\]
Indeed, the remaining terms are
\[
 -M_1L_2\delta p_0'-M_1^2\delta N^{(a)}(p_0)
 -\big(\mathcal B(Z^{(a)}+M_1\delta p_0)-\mathcal B(Z^{(a)})\big).
\]
All functions in this expression are evaluated at $y$. The bound follows from the boundedness of $p_0,p_0'$ and the polynomial form of $\mathcal B$.

Choose $M_1$ so that $2M_1\lambda_0p_0$ exceeds $\mathcal B(Z^{(a)})$ with a uniform positive margin. Then take $L_2>M_1 C_{11}$ in \eqref{weight}. For small $\delta$ this is a strict supersolution. A sufficiently large $h$ ensures $Z^{(b)}(x)\ll U(0,x)$ everywhere, by first using the small right tail of $Z^{(b)}$ and then the left limit of $Z^{(a)}$. The comparison at the beginning of Section~\ref{sec:global} applies, since the two end margins are positive on every finite time interval. Evaluating at $x=c^{(b)}t$ would give $1/2\le M_1\delta p_{+,1}$ if $c^{(b)}>L_2\delta$, a contradiction for small $\delta$. This proves \eqref{linearspeed}.

The bounds from Lemma~\ref{lem:flow} for the profiles are uniform for $a\le b\le a+1$, since the derivatives of the reactions on the square are uniformly bounded. Given $b_n\downarrow a$, the derivative bounds and \eqref{linearspeed} yield a subsequence along which $Z^{(b_n)}\to Z_*$ in $C^k_{\rm loc}(\R)$ for every fixed $k$. Since $c^{(b_n)}\to0$, the limit $Z_*$ is stationary and nonincreasing in both components. Its end limits are equilibria, by translating to either end and passing to the limit in the equation. The first coordinate at zero is $1/2$, and the first coordinates of the two intermediate equilibria are $0$ and $1/(1+a)<1/2$. Hence the left limit is $\beta$.

Suppose the right limit is an intermediate equilibrium $\alpha$. Then $W_*(x)=Z_*(-x)-\alpha$ solves the stationary equation on the upper interval in the proof of Lemma~\ref{lem:exist}. It is nonnegative and tends to $\beta-\alpha$ as $x\to+\infty$. For $\alpha=\alpha_{\rm b}$ its second component is identically zero by monotonicity. In the varying components choose $\varepsilon$ as in \eqref{halfline}, with $\varepsilon e\ll\beta-\alpha$. Taking $h_0$ large gives $W_*(x)\ge\varepsilon e\vartheta(x-h_0)$ on the whole line. The nonlinear comparison following \eqref{halfline} gives convergence to $\beta-\alpha$ on $x\ge-t/(2T)$. Since $W_*$ is stationary, $W_*(x)=\beta-\alpha$ for every fixed $x$, contrary to $Z_{*,1}(0)=1/2$.

Hence the right end value is zero and uniqueness gives $Z_*=Z^{(a)}$. On either tail, monotonicity bounds the distance to the common end value by the distance at the finite endpoint of that tail. Thus local convergence implies uniform convergence on $\R$. The limit is independent of the subsequence, and interpolation gives convergence of every fixed derivative.

For any $f\in X^2$ with $f_1(0)=0$, the estimate
\begin{equation}\label{pininverse}
 \norm f\le C_{54}\norm{\Lop^{(a)} f}
\end{equation}
follows from \eqref{gap} at the fixed parameter $b=a$. Indeed, $\ell^{(a)}(\Lop^{(a)} f)=0$ by \eqref{normal}. Integrating the derivative of $\mathcal T^{(a)}(t)f$ gives
\[
 f-\ell^{(a)}(f)G^{(a)}
 =-\int_0^\infty \mathcal T^{(a)}(t)\Lop^{(a)}f\dd t .
\]
By \eqref{gap}, the norm of the integral is at most $(C_{12}/\omega)\|\Lop^{(a)}f\|_\infty$, with $C_{12},\omega$ evaluated at $b=a$. Taking the first component at zero and using $f_1(0)=0$ gives
\[
 |\ell^{(a)}(f)|\,G_1^{(a)}(0)\le (C_{12}/\omega)\|\Lop^{(a)}f\|_\infty .
\]
Since $G_1^{(a)}(0)>0$, the integral identity now gives \eqref{pininverse}.

Put $W=Z^{(b)}-Z^{(a)}$. Subtraction of the two wave equations gives
\begin{equation}\label{diffwaves}
 \Lop^{(a)}W=c^{(b)}G^{(b)}
       -N^{(a)}(W)-\delta\mathcal B(Z^{(b)}).
\end{equation}
Equations \eqref{linearspeed} and \eqref{pininverse} imply
$\norm W\le C_{55}(\delta+\norm W^2)$. Since $\norm W\to0$, we obtain $\norm W=O(\delta)$. Applying $\ell^{(a)}$ to \eqref{diffwaves} gives
\[
 c^{(b)}\ell^{(a)}(G^{(b)})=
 \ell^{(a)}(N^{(a)}(W))+\delta\ell^{(a)}(\mathcal B(Z^{(b)})).
\]
Since $\|W\|_\infty=O(\delta)$, the term $\ell^{(a)}(N^{(a)}(W))$ is $O(\delta^2)$. Also $\ell^{(a)}(G^{(b)})\to1$. Dividing by $\delta$ and letting $b\downarrow a$ gives the first limit in \eqref{small}. The limit $\ell^{(a)}(\mathcal B(Z^{(a)}))$ is positive by Proposition~\ref{prop:projection}, since $Z_1^{(a)}(1-Z_2^{(a)})>0$ on $\R$.

We next prove that $A_\nu^{(b)}$ in \eqref{K2} remains bounded as $b\downarrow a$. For small $\delta$, the same $p_0$ as at $b=a$ satisfies
\[
 \Lop^{(b)}p_0\le-\lambda_0p_0+C_{56}G^{(b)}\quad\text{on }\R .
\]
Indeed the strict exterior bound in \eqref{weight} persists by uniform convergence of the coefficients, and $G^{(b)}$ has a uniform positive lower bound on the remaining compact interval. Applying $\ell^{(b)}$ proves $\ell^{(b)}(p_0)\le C_{56}/\lambda_0$. By positivity and the maximum norm,
\begin{equation}\label{dualbound}
 \|\ell^{(b)}\|=\ell^{(b)}(\beta)
 \le\frac{\ell^{(b)}(p_0)}{\inf_{i,y}p_{0,i}(y)}
 \le\frac{C_{56}}{\lambda_0\inf_{i,y}p_{0,i}(y)} .
\end{equation}
Since $D$ is the identity here,
\[
 \mu^{(b)}=b_s\ell^{(b)}(\beta)\ge b_s/\norm{G^{(b)}} .
\]
Thus $\mu^{(b)}$ is bounded above and away from zero.

Apply \eqref{smoothing} to the stationary equation \eqref{psi} with drift $c^{(b)}$. This gives $\|(\Psi^{(b)})'\|_\infty\le C_{57}(1+\|\Psi^{(b)}\|_\infty)$ uniformly. By \eqref{linearspeed} and $\norm W=O(\delta)$, the difference of the two linearised operators acting on $\Psi^{(b)}$ has norm at most $C_{58}\delta(1+\|\Psi^{(b)}\|_\infty)$. The normalisation in \eqref{psi} allows us to use \eqref{pininverse}, giving
$\|\Psi^{(b)}\|_\infty\le C_{59}(1+\delta\|\Psi^{(b)}\|_\infty)$. For $C_{59}\delta\le1/2$ we obtain $\|\Psi^{(b)}\|_\infty\le2C_{59}$ and hence $\|(\Psi^{(b)})'\|_\infty\le C_{57}(1+2C_{59})$. The endpoint matrices have uniformly bounded inverses near $b=a$, so $B_\pm^{(b)}$ and $M_\pm^{(b)}$ are bounded as well. Thus $A_\nu^{(b)}=O(1)$. The sign of $K_2^{(b)}$ for small $\delta$ now follows from \eqref{coeff}, \eqref{K2} and the positive limit
\[
 \frac{c^{(b)}K_2^{(b)}}{(K^{(b)})^2}
 =\frac{\nu}{1-\nu}+\frac{c^{(b)}A_\nu^{(b)}}{(\mu^{(b)})^2}
 \to\frac{\nu}{1-\nu}\quad\text{as }b\downarrow a .\qedhere
\]
\end{proof}

\subsection{Convergence after subtraction of the growing terms}
Suppose $c>0$ and $0<\nu\le1/3$. Fix $q_0\ge2$ so large that $\mathcal V_m(q)\ge c/2$ for $q\ge q_0$. Increase $q_0$ if necessary so that $\mathcal V_m(q)\le2c$ on the same interval. Define
\begin{equation}\label{prim}
 \mathcal P(q)=\int_{q_0}^q\frac{\dd r}{\mathcal V_m(r)}
        \quad\text{for }q\ge q_0 .
\end{equation}
Thus $\mathcal P'(q)=c^{-1}+O(q^{-\nu})$. Along $r^\prime(h)=\mathcal V_m(r(h))$ we have $\mathcal P(r(h))-\mathcal P(r(0))=h$ for $r(0)\ge q_0$ and $h\ge0$. We compare $R_S$ with $r$ on intervals of fixed length, using the supremum norm of the residual in \eqref{highres}.

\begin{lemma}\label{lem:timeall}
For the solution $S$ of Lemma~\ref{lem:even} there is a constant $\Gamma_S\in\R$ such that
\begin{align}
 \mathcal P(R_S(t))&=t+\Gamma_S+O(t\delta_m(t)),\label{timeall}\\
 \|S(t,\cdot)-Y^{[m]}_{R_S(t)}\|_\infty&=O(\delta_m(t))
                   \quad\text{as }t\to\infty .\label{stateall}
\end{align}
\end{lemma}
\begin{proof}
For large $t$ and $q$ close to $\rho(t)$ put
\[
 E_t(q)=S(t,\cdot)-Y_q^{[m]},\qquad D_t(q)=\Pi^+_{q,0}E_t(q) .
\]
Evenness gives $\Pi^-_{q,0}E_t(q)=D_t(q)$. By \eqref{near} and \eqref{highclose}, $\|E_t(\rho(t))\|_\infty=o(1)$. Differentiating \eqref{projs} gives
\[
 D_t'(q)=\ell\big((\partial_x E_t(q))(q+\cdot)\big)
       -\ell\big((\partial_qY_q^{[m]})(q+\cdot)\big).
\]
By \eqref{highclose}, $(\partial_qY_q^{[m]})(q+y)=G(y)+G(-2q-y)+O(q^{-\nu})$ uniformly in $y$. Since $G(-2q-y)\to0$ locally uniformly as $q\to\infty$, \eqref{tight} gives $\ell((\partial_qY_q^{[m]})(q+\cdot))\to1$. The absolute value of $\ell((\partial_x E_t(q))(q+\cdot))$ is at most
\[
 C_{82}\big(\|E_t(\rho(t))\|_\infty+|q-\rho(t)|\big)^{1/2}
\]
by interpolation, the uniform $X^2$ bounds and the bound on $\partial_qY_q^{[m]}$. First choose $r_*>0$ small and then $t$ large. We obtain $D_t'(q)\le-1/2$ on $|q-\rho(t)|\le r_*$. Since $D_t(\rho(t))=o(1)$, we obtain $D_t(\rho(t)-r_*)>0>D_t(\rho(t)+r_*)$ for all sufficiently large $t$. Denote the unique zero in this interval by $q(t)$. For any trial radius $q$ in the same interval the mean value theorem gives $|q-q(t)|\le2|D_t(q)|$. Using \eqref{highclose} once more, we obtain
\begin{equation}\label{inverseq}
 |q-q(t)|+\|E_t(q(t))\|_\infty\le C_{73}\|E_t(q)\|_\infty
 \quad\text{for }|q-\rho(t)|\le r_* .
\end{equation}
In particular,
\[
 q(t)-\rho(t)=o(1),\qquad
 \|S(t,\cdot)-Y^{[m]}_{q(t)}\|_\infty=o(1).
\]

Choose $\epsilon>0$ with $C_{73}\epsilon<1/4$, and take $T$ as in Lemma~\ref{lem:block}. Let $t_j=t_0+jT$ with $t_0$ large, put $q_j=q(t_j)$ and set
\[
 e_j=\|S(t_j,\cdot)-Y^{[m]}_{q_j}\|_\infty,\qquad
 r_j'(h)=\mathcal V_m(r_j(h)),\qquad r_j(0)=q_j
          \quad\text{for }0\le h\le T .
\]
We have $q_j\sim ct_j$ and $r_j(h)=q_j+ch+O_T(q_j^{-\nu})$ by \eqref{Velm}. Since $\rho'\to c$, $r_j(h)-\rho(t_j+h)=o(1)$ uniformly for $0\le h\le T$. By \eqref{highclose} the matrices $J(Y^{[m]}_{r_j(h)})$ satisfy \eqref{limitA} with initial radius $q_j$.

Put $w(h,\cdot)=S(t_j+h,\cdot)-Y^{[m]}_{r_j(h)}$. For $q\ge q_0$ let $\mathcal R^{[m]}_q=\mathcal V_m(q)\partial_qY^{[m]}_q+DL Y^{[m]}_q-F(Y^{[m]}_q)$. Subtracting the equation for $Y^{[m]}_{r_j(h)}$ from that for $S$, as in \eqref{wblock}, gives
\[
 w_h+DLw=J(Y^{[m]}_{r_j(h)})w+N(w)-\mathcal R^{[m]}_{r_j(h)}
 \quad\text{for }0<h\le T .
\]
By \eqref{highres}, $\|\mathcal R^{[m]}_{r_j(h)}\|_\infty=O_T(\delta_m(q_j))$. Gronwall's inequality and then \eqref{blocksource} yield
\begin{align}
 \sup_{0\le h\le T}\norm{w(h,\cdot)}
 &\le C_{74}(T)(e_j+\delta_m(q_j)),\label{pass1}\\
 \norm{w(T,\cdot)}&\le\epsilon e_j+C_{75}(T)(e_j^2+\delta_m(q_j)).
 \label{pass2}
\end{align}
Indeed, the initial conditions in \eqref{block} hold since $\Pi^\pm_{q_j,0}w(0,\cdot)=D_{t_j}(q_j)=0$ by evenness and the definition of $q_j$. Since $N$ is quadratic, \eqref{pass1} bounds its contribution to \eqref{blocksource} by $O_T((e_j+\delta_m(q_j))^2)$. Since $r_j(T)-\rho(t_{j+1})=o(1)$, we can use $r_j(T)$ in \eqref{inverseq} at $t_{j+1}$. In view of \eqref{pass2} and $C_{73}\epsilon<1/4$, we obtain
\begin{equation}\label{stepm}
 e_{j+1}+|q_{j+1}-r_j(T)|
 \le\tfrac12 e_j+C_{76}(T)\delta_m(q_j)
\end{equation}
for all large $j$, since $e_j\to0$. Iterating \eqref{stepm} as in \eqref{iteration} gives $e_j=O(\delta_m(t_j))$. In fact the terms with indices below $j/2$ are exponentially small, and $\delta_m(q_k)=O(\delta_m(t_j))$ for $j/2\le k\le j$.

By \eqref{pins} and \eqref{highlocal} the first component of $Y^{[m]}_{r_j(h)}$ at $x=r_j(h)$ is $1/2+O(t_j^{-1-\nu})$. Thus \eqref{pass1} gives
\[
 \left|S_1(t_j+h,r_j(h))-\tfrac12\right|
 \le C_{83}(T)\big(\delta_m(t_j)+t_j^{-1-\nu}\big)
 \quad\text{for }0\le h\le T .
\]
Both $r_j(h)$ and $R_S(t_j+h)$ are within $o(1)$ of $\rho(t_j+h)$ uniformly in $h$, by $q_j-\rho(t_j)=o(1)$, $\rho'\to c$, \eqref{Velm} and \eqref{pin}. On the intervening segment, \eqref{Seven} and \eqref{localY} therefore give $-\partial_x S_1\ge G_1(0)/2$ for large $j$. Since $(m+1)\nu\le1+\nu$, the mean value theorem yields
\begin{equation}\label{radiusstep}
 R_S(t_j+h)=r_j(h)+O(\delta_m(t_j))
          \quad\text{uniformly for }0\le h\le T .
\end{equation}
Estimate \eqref{stateall} follows from \eqref{pass1}, \eqref{radiusstep} and the uniform bound for $\partial_qY^{[m]}_q$.

By \eqref{prim}, $\mathcal P(r_j(h))=\mathcal P(q_j)+h$. Thus \eqref{radiusstep} at $h$ and at zero gives
\[
 \mathcal P(R_S(t_j+h))-\mathcal P(R_S(t_j))-h=O(\delta_m(t_j))
                  \quad\text{for }0\le h\le T .
\]
Since $(m+1)\nu>1$, integral comparison gives
\[
 \sum_{k=j}^{\infty}\delta_m(t_k)
 \le\delta_m(t_j)+\frac1T\int_{t_j}^\infty
    r^{-(m+1)\nu}\lambda_m(r)\dd r
 =O(t_j\delta_m(t_j))
\]
for all large $j$. Put $a_j=\mathcal P(R_S(t_j))-t_j$. Taking $h=T$ gives $|a_{j+1}-a_j|=O(\delta_m(t_j))$, so the series of increments converges absolutely. With $\Gamma_S=\lim_{j\to\infty}a_j$, the tail bound gives $a_j-\Gamma_S=O(t_j\delta_m(t_j))$. For $0\le h\le T$ we have $\mathcal P(R_S(t_j+h))-(t_j+h)=a_j+O(\delta_m(t_j))$ uniformly in $h$. This proves \eqref{timeall}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:all}]
From \eqref{age}, \eqref{prim} and \eqref{timeall} we obtain
\begin{equation}\label{foralltime}
 \mathcal P(R(t))=t+\tau_*+\Gamma_S+O(t\delta_m(t))
                 \quad\text{as }t\to\infty .
\end{equation}
In \eqref{stateall} at time $t+\tau_*$ we may replace $R_S(t+\tau_*)$ by $R(t)$ at an exponentially small cost by \eqref{age} and \eqref{highclose}. Hence \eqref{sync} gives
\begin{equation}\label{wholeall}
 \|z(t,x_*+\cdot)-Y^{[m]}_{R(t)}\|_\infty=O(\delta_m(t)).
\end{equation}
Since $1+\nu\ge(m+1)\nu$, \eqref{highlocal} proves \eqref{allshape}.

For $t\ge2$ set $Q_m(t)=ct-\sum_{j=1}^m K_j\pi_j(t)$. We claim that
\begin{equation}\label{trial}
 Q_m'(t)=\mathcal V_m(Q_m(t))+O(\delta_m(t))
                   \quad\text{as }t\to\infty .
\end{equation}
Indeed $Q_m(t)\sim ct$ and, for $w=t^{-\nu}$,
\[
 \frac{Q_m(t)}{ct}
 =1-\sum_{k\nu<1,\ 1\le k\le m}
       \frac{K_k w^k}{c(1-k\nu)}
       -\mathbf{1}_{\{m\nu=1\}}\frac{K_m\log t}{ct}.
\]
In the term of index $i$ in \eqref{Velm} at $q=Q_m(t)$, omitting $-K_m\log t/(ct)$ from $Q_m(t)/(ct)$ changes $(2Q_m(t))^{-i\nu}$ by $O(t^{-1-i\nu}\log t)$ when $m\nu=1$. In both cases the ratio with the logarithmic term omitted is a polynomial in $w$ with constant term one. Raising this polynomial to the power $-i\nu$ gives a function analytic near $w=0$. After multiplication by $(2c)^{-i\nu}w^i$, only terms of the ratio with $k\le j-i$ can enter the coefficient of $w^j$. Hence the Taylor remainder through degree $m$ is $O(t^{-(m+1)\nu})$. Thus \eqref{Krec} gives
$\mathcal V_m(Q_m)=c-\sum_{j=1}^m K_j t^{-j\nu}+O(\delta_m(t))$, proving \eqref{trial}.

By \eqref{prim} and \eqref{trial}, $(\mathcal P(Q_m(t)))'=1+O(\delta_m(t))$. Since $\int_t^\infty\delta_m(r)\dd r=O(t\delta_m(t))$, the limit $\Gamma_m=\lim_{t\to\infty}(\mathcal P(Q_m(t))-t)$ exists and
\[
 \mathcal P(Q_m(t))=t+\Gamma_m+O(t\delta_m(t)).
\]
Subtracting the expansion for $\mathcal P(Q_m(t))$ from \eqref{foralltime} gives
\[
 \mathcal P(R(t))-\mathcal P(Q_m(t))
 =\tau_*+\Gamma_S-\Gamma_m+O(t\delta_m(t)) .
\]
Since $Q_m(t)\sim R(t)\sim ct$, the reciprocal $1/\mathcal P'(q)$ equals $c+O(t^{-\nu})$ uniformly for $q$ between $Q_m(t)$ and $R(t)$. Applying the mean value theorem and using $t^{-\nu}=O(t\delta_m(t))$ by $m\nu\le1$, we obtain \eqref{allpos} with $h_*=c(\tau_*+\Gamma_S-\Gamma_m)$.

To prove \eqref{allspeed}, fix $1<p<(m+1)\nu$ and choose an integer $k>1$ such that $(1-1/k)(m+1)\nu>p$. By \eqref{algder}, \eqref{mollnorm} and \eqref{Yall}, the $X^k$ norms of $Y^{[m]}_q$ are uniformly bounded for $q\ge2$. By Lemma~\ref{lem:flow}, $\sup_{t\ge1}\|z(t,\cdot)\|_k<\infty$. Interpolating between the $O(\delta_m(t))$ bound in \eqref{wholeall} and the uniform $X^k$ bound for the same difference gives
\[
 \|z(t,x_*+\cdot)-Y^{[m]}_{R(t)}\|_1
     =O(\delta_m(t)^{1-1/k})=O(t^{-p}).
\]
For $\nu<1$ the first difference in \eqref{op} yields $\|Lf\|_\infty\le C_{81}\|f\|_1$. The evolution equation and \eqref{highres} therefore give, at $q=R(t)$,
\[
 \|z_t(t,x_*+\cdot)-\mathcal V_m(q)\partial_qY^{[m]}_q\|_\infty
        =O(t^{-p}).
\]
For $\sigma\in\{1,-1\}$ and $x=\sigma(q+y)$ with $|y|\le A$, we have
\[
 (\partial_q+\sigma\partial_x)Y^{[m]}_q(x)=O_A(q^{-1-\nu})
 \quad\text{as }q\to\infty .
\]
Indeed, $(\partial_q+\sigma\partial_x)(\sigma x-q)=0$, and the cutoff of the wave with argument $\sigma x-q$ equals one. Differentiating $(2q)^{-j\nu}$ costs $O(q^{-1-j\nu})$. By \eqref{mollnorm} and \eqref{alphalist}, the derivatives of $\mathcal M_qH_j$ multiplied by $(2q)^{-j\nu}$ are $O(q^{-j\nu-\gamma_j})=O(q^{-1-\nu})$. By \eqref{roughlevels} we may fix $A$ so that $X^\sigma_{i,\theta}(t)-x_*$ lies in the strip $x=\sigma(q+y)$, $|y|\le A$, for all $\theta\in I$ and large $t$. Write $\zeta=X^\sigma_{i,\theta}(t)$. Substituting the approximations for $z_t$ and $z_x$ and using $p<(m+1)\nu\le1+\nu$ gives
\[
 z_{i,t}(t,\zeta)+\sigma\mathcal V_m(R(t))z_{i,x}(t,\zeta)
 =O_{I,p}(t^{-p})\quad\text{for }i=1,2,\ \theta\in I .
\]
The slopes are bounded away from zero in magnitude by the proof of \eqref{velocity}. Implicit differentiation of the level equation yields
\[
 \sigma (X^\sigma_{i,\theta})'(t)
 =-\sigma\frac{z_{i,t}(t,\zeta)}{z_{i,x}(t,\zeta)}
 =\mathcal V_m(R(t))+O_{I,p}(t^{-p}) .
\]
Since $R(t)-Q_m(t)=O(1)$ and $\mathcal V_m'(q)=O(q^{-1-\nu})$, \eqref{trial} proves \eqref{allspeed}.

Each $\pi_j$ tends to infinity and $\pi_{j+1}=o(\pi_j)$ for $j<m$. Applying \eqref{allpos} to $S$ therefore determines every $K_j$ uniquely, by subtracting two candidate expansions and dividing by the first power or logarithm with different coefficients. The dependence of $K_j$ on $\eta_j$ in \eqref{Krec} is affine with slope $(2c)^{-j\nu}$. This proves uniqueness of every $\eta_j$, including independence of the chosen cutoff. At each fixed $y$, subtract $Z(y)$ and the terms with $1\le i<j$ from \eqref{allshape} and multiply by $(2R(t))^{j\nu}$. Since $\delta_m(t)=o(t^{-m\nu})$ and $R(t)\sim ct$, the limit is $U_j(y)$. Induction gives uniqueness for $1\le j\le m$.
\end{proof}

The coefficient of $\log t$ when $m\nu=1$ can also be read from the reciprocal of the speed. Define $d_0=1$ and
\begin{equation}\label{reciprocal}
 d_j=c^{-1}\sum_{i=1}^j\eta_i d_{j-i}
 \quad\text{for }1\le j\le m .
\end{equation}
By \eqref{Velm}, $1/\mathcal V_m(q)=c^{-1}\sum_{j=0}^m d_j(2q)^{-j\nu}+O(q^{-(m+1)\nu})$ as $q\to\infty$. Integration in \eqref{prim} gives
\begin{equation}\label{resonant}
 c\mathcal P(q)=q+\sum_{j=1}^{m-1}\frac{d_j 2^{-j\nu}}{1-j\nu}q^{1-j\nu}
                    +\tfrac12 d_m\log q+O(1)\quad\text{if }m\nu=1
\end{equation}
as $q\to\infty$. Substitute $q=Q_m(t)$. In every power of exponent $1-j\nu$ with $j\ge1$, the logarithm in $Q_m$ contributes $O(t^{-j\nu}\log t)=o(1)$. The remaining expansion of each such power, up to $O(1)$, is a finite sum of powers of $t$ by Taylor's formula in $t^{-\nu}$. Since $c\mathcal P(Q_m(t))=ct+O(1)$, the coefficient $-K_m+d_m/2$ of $\log t$ in \eqref{resonant} must vanish. Hence
\begin{equation}\label{logd}
 K_m=\tfrac12 d_m\quad\text{when }m\nu=1 .
\end{equation}
In particular, at $\nu=1/3$, \eqref{reciprocal} gives
\[
 d_3=\frac{\eta_1^3}{c^3}+\frac{2\eta_1\eta_2}{c^2}+\frac{\eta_3}{c}.
\]
Using $\eta_1=\mu$ and $\eta_2=A_{1/3}$ in \eqref{logd} gives \eqref{thirdK}.

For the proof of Corollary~\ref{cor:allsign} fix $d=r=1$, $a>1$ and $0<\nu\le1/3$. The next estimate concerns the limit $b\downarrow a$. For $f\in X^\infty$ consider
\begin{equation}\label{uniformproblem}
 \Lop^{(b)}U=f-\ell^{(b)}(f)G^{(b)}\quad\text{on }\R,
 \qquad (U(0))_1=0 .
\end{equation}

\begin{lemma}\label{lem:uniform}
There is $\delta_*>0$ such that for $0<b-a\le\delta_*$ the unique solution of \eqref{uniformproblem} in $X^2$ belongs to $X^\infty$ and satisfies
\begin{equation}\label{uniforminverse}
 \|U\|_k\le C_{80}(k)\|f\|_k
 \quad\text{for every integer }k\ge1 .
\end{equation}
For each $k$ the constant is independent of $b$ and $f$.
\end{lemma}
\begin{proof}
For fixed $b$ the right hand side in \eqref{uniformproblem} belongs to $\ker\ell^{(b)}$ by \eqref{normal}. The integral in the proof of Lemma~\ref{lem:psi} and the condition at zero give existence and uniqueness. To check uniformity, use \eqref{linearspeed} and the bound $\|Z^{(b)}-Z^{(a)}\|_\infty=O(b-a)$ obtained from \eqref{diffwaves}. The drift and multiplication terms satisfy
\[
 \|(\Lop^{(a)}-\Lop^{(b)})U\|_\infty\le C_{77}(b-a)\|U\|_1
                         \quad\text{for }U\in X^2 .
\]
Put $g=f-\ell^{(b)}(f)G^{(b)}$ and $w(t,x)=U(x-c^{(b)}t)$ for $0\le t\le1$ and $x\in\R$. By \eqref{uniformproblem},
\[
 w_t+DLw=J^{(b)}(Z^{(b)}(x-c^{(b)}t))w-g(x-c^{(b)}t)
 \quad\text{for }0<t\le1,\ x\in\R .
\]
The derivatives of $Z^{(b)}$ are uniformly bounded at each fixed order. Since $G^{(b)}=-(Z^{(b)})'$, \eqref{dualbound} gives $\|g\|_k\le C_{86}(k)\|f\|_k$ for the source in \eqref{uniformproblem} independently of $b$ near $a$. Translations preserve these norms, so \eqref{smoothing} yields, for each $k\ge1$,
\[
 \|U\|_k\le C_{78}(k)(\norm U+\|f\|_k).
\]
By \eqref{uniformproblem}, $\Lop^{(a)}U=g+(\Lop^{(a)}-\Lop^{(b)})U$. Since $(U(0))_1=0$, \eqref{pininverse} and the bound on $(\Lop^{(a)}-\Lop^{(b)})U$ give
\[
 \norm U\le C_{79}\big(\norm f+(b-a)\|U\|_1\big).
\]
Inserting this bound for $\norm U$ into $\|U\|_1\le C_{78}(1)(\norm U+\|f\|_1)$ gives
\[
 \|U\|_1\le C_{84}\big(\|f\|_1+(b-a)\|U\|_1\big).
\]
Choose $\delta_*>0$ small enough that $C_{84}\delta_*\le1/2$. Absorbing the last term bounds $\|U\|_1$ by $2C_{84}\|f\|_1$. Substitution into the smoothing estimate at order $k$ proves \eqref{uniforminverse} on this same interval of parameters.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:allsign}]
We suppress the superscript $(b)$ and take $0<b-a\le\delta_*$. We first prove that each $\eta_j$ in \eqref{ujrec} stays bounded as $b\downarrow a$.

The inverses $J_\pm^{-1}$ are uniformly bounded by \eqref{ends}, and the bilinear maps $\mathfrak b$ are uniformly bounded by the polynomial formula \eqref{F} for $a\le b\le a+\delta_*$. For every $h<m$ the maps from a pair of coefficients to the two values of $LT_h$ at $\pm1$ are bounded independently of $b$, by the integral estimate following \eqref{zcoef}. Starting from $z_{0,-}=\beta$ and $z_{0,+}=0$, induction on $h$ in \eqref{zcoef} therefore bounds all coefficients of $Z$. Likewise, for a source in \eqref{algpin} with bounded coefficients, first use $u_{0,\pm}=J_\pm^{-1}f_{0,\pm}$ and then \eqref{ucoef} to bound the coefficients of its solution. Both arguments involve only the finitely many coefficients in \eqref{algtail}.

We next induct on $j$, starting with $U_0=Z$. Suppose that for $1\le i<j$ the numbers $\eta_i$, the norms of $H_i$ in $\mathcal H^{\gamma_i}$ and the coefficients of $U_i$ in \eqref{algtail} are uniformly bounded. Suppose also that $\|U_i\|_k$ is bounded for each fixed $k$. In \eqref{Ajrec} the maps $\mathcal C_h$ use only the two coefficients at index $h<m$, by \eqref{comcoeff}. Lemmas~\ref{lem:HolderL} and \ref{lem:commall}, together with \eqref{powerprod}, now bound $A_j$ in $\mathcal H^{\gamma_j}$. Since $A_j(-1)=A_j(0)$ and the two inverses $J_\pm^{-1}$ are uniformly bounded, \eqref{HHrec} gives a bound on $\|H_j\|_{\mathcal H^{\gamma_j}}$ independent of $b$ for $0<b-a\le\delta_*$.

It follows from \eqref{fjrec} that $\|f_j\|_k$ is bounded for each fixed $k$, using the preceding profiles through derivative order $k+1$. Hence \eqref{dualbound} bounds $\eta_j=\ell(f_j)$, and Lemma~\ref{lem:uniform} bounds $\|U_j\|_k$. By \eqref{algder}, $G$ and all $U_i'$ have zero coefficients through index $m$ since $m\nu\le1<1+\nu$. The coefficients of $f_j-\eta_jG$ are finite sums of products of bounded coefficients by \eqref{fjrec}. Taking $f=f_j-\eta_jG$ and $U=U_j$ in \eqref{ucoef} bounds the coefficients of $U_j$ through index $m$. This closes the induction on $j$.

Set $x_j=c^{j-1}\eta_j/\mu^j$ and $v_j=c^{j-1}K_j/K^j$ for $1\le j\le m$. By \eqref{etaone}, $x_1=1$. Since $\mu$ is bounded away from zero and $c\to0$ by \eqref{small}, the bounds on $\eta_j$ imply $x_j\to0$ for $2\le j\le m$ as $b\downarrow a$. Replacing $w$ by $cw/K$ in \eqref{Krec} yields
\[
 v_j=[w^j]\sum_{i=1}^j x_i w^i
 \left(1-\sum_{k<j,\ k\ge1}\frac{v_k w^k}{1-k\nu}\right)^{-i\nu}.
\]
For $k<j\le m$ we have $1-k\nu>0$. The coefficient on the right is a polynomial in $x_1,\ldots,x_j$ and $v_1,\ldots,v_{j-1}$. Starting with $v_1=1$, suppose $v_k\to\kappa_k$ for $k<j$. Since $x_1=1$ and $x_i\to0$ for $i\ge2$, only the summand with $i=1$ survives as $b\downarrow a$. In the limit its coefficient of $w^j$ is $\kappa_j$ in \eqref{kapparec}. Thus $v_j\to\kappa_j$. In this recurrence the linear term in the binomial expansion of $(1-w)^{-\nu}$ contributes $\nu\kappa_{j-1}/(1-(j-1)\nu)>0$ at step $j\ge2$, and every other contribution is nonnegative by induction. Thus $\kappa_j>0$ for each $j$. Since there are only $m$ indices and $K,c>0$ for $b>a$, all the $K_j$ are positive on one interval $0<b-a<\delta_{**}$ for some $\delta_{**}>0$.

Finally suppose $m\nu=1$. Put $r_j=(c/\mu)^j d_j$ for $0\le j\le m$. By \eqref{coeff}, \eqref{logd} and \eqref{reciprocal},
\[
 v_m=r_m,\qquad r_0=1,\qquad r_j=\sum_{i=1}^j x_i r_{j-i}
 \quad\text{for }1\le j\le m .
\]
Since $x_1=1$ and $x_i\to0$ for $i\ge2$, induction gives $r_j\to1$ at each index. In particular $\kappa_m=1$.
\end{proof}

\end{document}